\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb}
\usepackage[a4paper]{geometry}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfglyphtounicode
  \begingroup
  \def\mapdelimiter#1#2{\pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
    \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
  \mapdelimiter{parenleft}{0028}\mapdelimiter{parenright}{0029}
  \mapdelimiter{bracketleft}{005B}\mapdelimiter{bracketright}{005D}
  \mapdelimiter{braceleft}{007B}\mapdelimiter{braceright}{007D}
  \mapdelimiter{radical}{221A}\mapdelimiter{slash}{002F}
  \def\mapoperator#1#2{\pdfglyphtounicode{#1text}{#2}\pdfglyphtounicode{#1display}{#2}}
  \mapoperator{integral}{222B}\mapoperator{contintegral}{222E}
  \mapoperator{summation}{2211}\mapoperator{product}{220F}\mapoperator{union}{22C3}
  \pdfglyphtounicode{vextendsingle}{23D0}
  \pdfglyphtounicode{parenlefttp}{239B}\pdfglyphtounicode{parenleftbt}{239D}
  \pdfglyphtounicode{parenrighttp}{239E}\pdfglyphtounicode{parenrightbt}{23A0}
  \endgroup
\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\hypersetup{bookmarksdepth=2,pdftitle={Prescribed bifurcations of resonant corner layers with fixed interface jets of the reaction roots},
  pdfauthor={Haibo Lu},pdfsubject={Neumann problems, singular perturbations and bifurcation}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{construction}[theorem]{Construction}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\e}{\varepsilon}
\newcommand{\la}{\lambda}
\newcommand{\dd}{\partial}
\newcommand{\dif}{\,d}
\newcommand{\D}{\mathcal D}
\newcommand{\F}{\mathcal F}
\newcommand{\Sclass}{\mathcal S}
\newcommand{\Hil}{\mathcal H}

\newcommand{\br}[1]{\langle #1\rangle}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ind}{\operatorname{ind}}
\newcommand{\nul}{\operatorname{nul}}
\newcommand{\spec}{\operatorname{spec}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Ran}{\operatorname{ran}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\one}{\mathbf 1}
\newcommand{\app}{u^{\rm a}}
\newcommand{\vap}{v^{\rm a}}
\newcommand{\fl}{O(h^\infty)}
\newcommand{\Fl}{O(H^\infty)}
\newcommand{\sect}[1]{\par\noindent\textbf{#1.}\enspace}
\definecolor{sea}{RGB}{0,104,139}
\definecolor{rust}{RGB}{173,63,23}
\definecolor{slate}{RGB}{66,78,96}
\title[Prescribed gaps and crossings of corner layers]{Prescribed bifurcations of resonant corner layers with fixed interface jets of the reaction roots}
\author{Haibo Lu}
\address{Shanghai Institute of Technology}
\date{}
\begin{document}

\begin{abstract}
We study a Neumann equation with diffusion coefficient $h^3$
and two roots exchanging stability across an interior hypersurface.
On spherical shells in dimensions $N\ge3$, we prescribe any
sequence of crossings, disjoint graphs and gaps of unstable
corner layers in common shrinking windows as $h\downarrow0$.
Each sequence is realized by one smooth pair of roots whose
interface jets are independent of the sequence.
We count all such layers satisfying tangential derivative and
outer bounds and compute their Morse indices.
In a smaller interval within each window we prescribe both folds
bounding a gap, however close. On disjoint graphs, for each $h$
we take the eigenvalue nearest zero from each Neumann linearization
and divide it by $h$. We prescribe the minimum absolute difference
and its location. A strictly stable upper layer persists throughout.
On closed plane curves and almost every torus in specified
families, unstable layers exist for every sufficiently small $h$.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}
When two roots of a reaction term cross, their maximum has a corner.
Two different solutions can smooth that corner \cite{ball,plane}.
One is stable. For the other, oscillations along the crossing
surface give increasingly many unstable directions as diffusion
decreases. What happens when one of these directions becomes
neutral? We show that even the entire Taylor series of both
roots along the surface can leave the answer undetermined.

Let $\Omega\subset\R^N$ be smooth, bounded and connected, $N\ge2$.
For real $p,q\in C^\infty(\overline\Omega)$ consider
\begin{equation}\label{eq:pde}
 \F_h(u)=-h^3\Delta u+(u-p)^2-q^2=0\quad\text{in }\Omega,
 \qquad \dd_\nu u=0\quad\text{on }\dd\Omega .
\end{equation}
Here $\nu$ points outwards and $h=\e^{2/3}>0$ in the usual diffusion
notation $\e^2$. The roots are $p+q,p-q$, their mean is $p$
and their maximum is
$m=p+|q|$. We assume throughout that
\begin{equation}\label{eq:geometry}
 \Sigma=\{x\in\overline\Omega:q(x)=0\}\ne\varnothing,\qquad
 \Sigma\Subset\Omega,\qquad \kappa=|\nabla q|>0\quad\text{on }\Sigma .
\end{equation}
Write $d=N-1$. In a fixed tubular neighborhood use the foot point
$y\in\Sigma$ and signed distance $r$, positive where $q>0$.

\subsection{Which layers are counted?}
The normal length and the size of the departure from $m$ are both
of order $h$. We allow tangential variation on larger length scales.
The definition uses only the solution at the parameter in question.

\begin{definition}\label{def:class}
Fix a tube $|r|<r_0$ whose closure lies in a larger such tube
in $\Omega$. Take $B>0$, an integer $M\ge2$ and $0\le\theta<1$.
Let $\Sclass_h(B,M,\theta)$ be the classical solutions of \eqref{eq:pde}
satisfying
\begin{equation}\label{eq:class}
 \begin{aligned}
 |\nabla_y^j(u-m)|&\le Bh^{1-\theta j}
          &&(0\le j\le M,\ |r|<r_0),\\
 |u-m|&\le |q|/2 &&\text{off the tube}.
 \end{aligned}
\end{equation}
We take covariant derivatives in the metric of $\Sigma$ at fixed $r$.
For a union $D$ of components of $\Sigma$, a solution has
\emph{lower layer on $D$} if $u-p<0$ on $D$ and $u-p>0$ on
$\Sigma\setminus D$. The all-upper choice is $D=\varnothing$.
\end{definition}

Every member has one such $D$ for small $h$. The sign at $r=0$
then determines the whole leading profile on that component.
In particular, a lower layer still approaches the \emph{larger}
root on both sides. We count negative eigenvalues of the full
Neumann operator
\[
                 \mathcal L_u=-h^3\Delta+2(u-p)
\]
with multiplicity. This is the Morse index $\ind(u)$. The nullity
$\nul(u)$ is the dimension of the kernel. A solution is regular
if $\nul(u)=0$, semistable if the first eigenvalue is nonnegative,
and strictly stable if it is positive. The index depends on the constant
\[
       -a_*=\la_1(-\dd_s^2+2V_-)\quad\text{on }\R ,
\]
where $V_-$ solves $-V''+V^2=s^2$ with $V-|s|$ bounded and
$V(0)<0$. Lemma~\ref{lem:profiles} proves uniqueness and $a_*>0$.

\subsection{Prescribing the two ends of a gap}
Let $q$ be the signed half-difference of the two roots. We take
\begin{equation}\label{eq:shell}
 \Omega=\{x:1/2<|x|<3/2\},\qquad q=|x|-1,\qquad r_0=1/5 .
\end{equation}
Here a lower layer means $D=\mathbb S^d$. We prescribe its solution
set in coordinates $(t,X)$ where $t=\log(h/H)$ and $X$ is a smooth
amplitude coordinate. More precisely, we use a smooth embedding
$(t,X)\mapsto(He^t,u(t,X))$ with a smooth inverse on its image.
The solutions in the indicated class are exactly the images of
the zeros of a scalar equation. This change of amplitude preserves
the physical parameter.

\begin{theorem}\label{th:main}
For every $N\ge3$ and every neighborhood of zero in
$C^\infty(\overline\Omega)$ there exist an integer $M\ge2$, numbers $B,P_*>0$,
strictly increasing positive even integers
$\ell_j$, numbers $H_j\downarrow0$ with $H_j\asymp\ell_j^{-1}$,
and $\delta_j>0$ with $\delta_j=O(H_j^K)$ for every $K>0$,
with the following property.
There is a continuous injection
\[
       (c_j,\eta_j)_{j\ge1}\in\prod_{j\ge1}[-1,1]^2
               \longmapsto p\in C^\infty(\overline\Omega)
\]
from the product topology into that neighborhood.
All these means vanish near the boundary,
agree on $|x|\le1$ and have identical infinite jets on $\Sigma$.
For each sequence a single $p$ gives, on each of the pairwise
disjoint windows $|t|\le H_j^{P_*}$, $t=\log(h/H_j)$,
the following equation for
\emph{all} lower layers in $\Sclass_h(B,M,0)$.
\begin{equation}\label{eq:exact}
               X^2=(t-c_j\delta_j)^2-\eta_j\delta_j^2 .
\end{equation}
Every real root occurs once. The regular roots with $X>0$ and $X<0$
have indices $n_j$ and $n_j+1$, respectively, where
\begin{equation}\label{eq:nj}
     n_j=\binom{\ell_j+d-1}{d}+\binom{\ell_j+d-2}{d}.
\end{equation}
At $X=0$ the index is $n_j$ and the nullity is one.
The eigenvalue $\mu$ of $\mathcal L_u/h$ nearest zero is simple
and equals $(2a_*+o(1))X$ uniformly. At fixed $t$ we can take
$X$ affine in $\mu$ on the solutions. When $\eta_j<0$ write
$\mu_+(t),\mu_-(t)$ for the levels at the positive and negative
roots, respectively. Then
\begin{equation}\label{eq:minsplit}
     \min_t\big(\mu_+(t)-\mu_-(t)\big)=4a_*\delta_j\sqrt{-\eta_j},
      \qquad\text{attained only at }t=c_j\delta_j.
\end{equation}
The upper solution exists and is strictly stable for every
sufficiently small $h$ and is the only other member in these windows.
The pair $(p,q)$ and each counted solution can be taken to have
trivial orthogonal stabilizer. The solutions are then nonradial
about every center. No symmetry restriction enters the count.
\end{theorem}

When $\eta_j>0$ the two folds occur precisely at
\begin{equation}\label{eq:endpoints}
        h_j^\pm=H_j\exp\big(\delta_j(c_j\pm\sqrt{\eta_j})\big).
\end{equation}
There are two lower layers outside $[h_j^-,h_j^+]$ in the window,
one at either endpoint and none in the open gap. Any two different
logarithmic positions in $[-\delta_j,\delta_j]$ are allowed.
When $\eta_j=0$ two smooth branches cross transversely in
the $(t,X)$ plane at $h=H_j e^{c_j\delta_j}$, with distinct
tangents also in parameter--solution space. When $\eta_j<0$
there are two disjoint regular graphs.

The small eigenvalue gives a way to distinguish these diagrams
without choosing an amplitude coordinate. The crossing slopes
$d\mu/dt$ are $\pm(2a_*+o(1))$. At the folds $h_j^\pm$ one has
$\delta_j\sqrt{\eta_j}\,d^2t/d\mu^2=\pm(1/(4a_*^2)+o(1))$,
even for arbitrarily close folds. We derive both formulas from
\eqref{eq:eigencoordinate}. On disjoint graphs \eqref{eq:minsplit}
concerns the scaled linearizations. Indeed, if $s(t)=\mu_+(t)-\mu_-(t)$
and $t_0=c_j\delta_j$, then $s'(t_0)=0$, whereas the separation
for $\mathcal L_u$ satisfies
\[
          (H_j e^t s(t))'\big|_{t=t_0}=H_j e^{t_0}s(t_0)>0 .
\]

In particular, at $H_j$ itself we can independently prescribe
a crossing, a fold of either orientation, an interior point of a
gap or two regular solutions. The sequence of windows is chosen
before any of these decisions. The smaller scale $\delta_j$
specifies the range of control within each window.

A gap excludes only the indicated lower layers.
In fact, for $3\le N\le5$ there is also a solution of index one
outside \eqref{eq:class} at every sufficiently small $h$
(Corollary~\ref{cor:outside}). Corollary~\ref{cor:inner} extends
the gap exclusion to every fixed
$B,M,\theta$ with $(1-\theta)M$ sufficiently large.

The construction starts from a matched approximation to the
lower solution. Its linearization must have a sequence of simple
levels near zero, with lower bounds by powers of $h$ on their
spectral separation and on the absolute cubic integral of the
mode (Theorem~\ref{th:control}). The ordered low spectra of
these linearizations agree to all algebraic orders for the
different prescriptions. One perturbation controls the constant
term of the reduced equation. A second moves the parameter at
which the minimum in the amplitude is largest.
We relate that minimum to the separation of the true eigenvalues
and solve for both perturbations at all scales at once. The spherical calculation
verifies the two spectral bounds locally, so the boundary can
have arbitrary shape (Corollary~\ref{cor:extensions}).

There is also a distinction between prescribed and generic
behavior. Fix the jet used in the spherical construction and
allow smooth changes of the mean only in a given one-sided
collar of the sphere. For a residual set of such means,
infinitely many centers lie in gaps and infinitely many windows
have two separate regular graphs. Exact crossings are absent
in all sufficiently late windows (Theorem~\ref{th:typical}).

\subsection{Persistence through resonance}
For the isolated mode on the shell the projection of its square
onto that mode has a lower bound in absolute value by a power of $h$.
On a closed plane curve the near-zero modes occur in pairs of
opposite frequencies. The square of a real combination has
constant and doubled frequencies to leading order. Its projection
back onto the pair is smaller than every power of $h$.
On a torus, where two pairs may be present, the quadratic
projection is again negligible. In both cases the cubic terms
give existence through resonance.

In dimension three we use tori of revolution. Fix a smooth family
of simple closed generating curves in a half-plane off the axis,
with arclength $y$ and distance $a(y)>0$ to the axis. Use as
parameter, on an open interval in $(0,\infty)$,
\begin{equation}\label{eq:modulus}
                 \rho=2\pi\Big/\oint\frac{dy}{a(y)} .
\end{equation}
Every fixed generating curve gives such a family by translation
perpendicular to the axis. The integral strictly decreases with
nonzero derivative as the curve moves outwards. For a circle
of radius one the major radius is $\sqrt{1+\rho^2}$.

Fix also the normal Taylor coefficients of $q$ and $\Delta p$
along each torus, smooth in the meridian and $\rho$, independent
of the azimuth. With $r$ positive outwards require
\begin{equation}\label{eq:tordata}
          q|_\Sigma=0,\qquad \dd_r q|_\Sigma=a^{-3},
                      \qquad \Delta p|_\Sigma=0 .
\end{equation}
One example is the full set of jets of $q=r/a^3$ and $\Delta p=0$.

For given data and a choice of $D$, we fix an approximation
$\app_D=\app_D(p)$ before solving \eqref{eq:pde}.
We match the lower normal profile on $D$ and the upper one on
$\Sigma\setminus D$ to the larger root on both sides, order by
order, and add a correction at the outer boundary.
By Proposition~\ref{prop:reference} the resulting family satisfies
the Neumann condition exactly and has residual $O(h^K)$ for every
$K>0$ in each fixed spatial $C^l$ norm.

\begin{theorem}\label{th:persist}
In each of the following settings, every choice of $D$ occurs
at \emph{every} sufficiently small $h$ in \eqref{eq:class}, for
each fixed $M,\theta$ and sufficiently large $B$.
\begin{itemize}
\item In dimension two assume only \eqref{eq:geometry}.
\item In dimension three, for each such family and prescribed
coefficients there is a full measure set of $\rho$ for which
one may take the corresponding torus as $\Sigma$. Every domain
and smooth extension realizing these jets and satisfying
\eqref{eq:geometry} is allowed. The upper bound on $h$ may depend
on that realization.
\end{itemize}
One can choose solutions for which
$\|u-\app_D\|_{C^l(\overline\Omega)}=O(h^K)$ for every fixed
$l\ge0$ and $K>0$. For nonempty $D$ their indices are
\begin{equation}\label{eq:mainindex}
 \frac{\omega_d a_*^{d/2}}{(2\pi h)^d}
           \int_D \kappa^{d/3}\dif\sigma+O(h^{1-d}),
\end{equation}
where $\omega_d$ is the Euclidean unit ball volume. On the torus
this is $\pi a_*/(\rho h^2)+O(h^{-1})$.
\end{theorem}

Corollaries~\ref{cor:union} and~\ref{cor:lift} cover disjoint tori
and give invariant examples in higher dimensions, respectively.
Existence in Theorem~\ref{th:persist} is pointwise in $h$.
There are also many actual singular solutions. For a single
plane curve or one of the tori, let $S(H)$ count the distinct
$h\in[H,2H]$ at which a lower layer in \eqref{eq:class} has nonzero
nullity. We set $S(H)=+\infty$ if the set is infinite.
We prove in Theorem~\ref{th:many} that, for sufficiently large
$(1-\theta)M$ and then sufficiently large $B$,
\[
 \liminf_{H\downarrow0} H^d S(H)\ \ge\
 \begin{cases}
  (4\pi)^{-1}\int_\Sigma\sqrt{a_*}\,\kappa^{1/3}\dif\sigma
                                             & (N=2),\\
  3\pi a_*/(16\rho)                           & (N=3).
 \end{cases}
\]
For generic perturbations of $q$ in one ball off the interface
the singularities are ordinary folds. In dimension three we then
obtain the larger lower bound $5\pi a_*/(8\rho)$.

\subsection{Relation to earlier work}
Vasil'eva, Butuzov and Nefedov \cite{VBN} survey asymptotic methods
for internal layers. In the exchange of stabilities problem,
Butuzov, Nefedov and Schneider \cite{BNS,W496} construct barriers for
a composite stable root. The abstract of \cite{W496} describes
an interior Jordan curve and a Robin condition. When the explicit
parameter derivative of the reaction vanishes along this root
at $\e=0$, the same authors \cite[Remark~1]{W495} replace
(A$_4$) by (A$_5$).
The root must then be a lower solution in the interior off the
interface and on the boundary.
Nefedov \cite{Nef} treats a fast--slow system with
intersecting roots. For a bistable reaction, do Nascimento and
S\^onego \cite{NS} study stable equilibria when the roots touch
or cross along a Lipschitz hypersurface.

For a parameter-independent reaction in general dimension,
Karali and Sourdis \cite[\S1.3.2, (16)--(21)]{ball} attribute
an $O(\e^{2/3})$ estimate for a solution near the maximum to
\cite{BNS}. For radial data in a ball they prove existence of two
radial branches, the leading Morse index of the unstable branch
and bifurcation of nonradial solutions
\cite[Theorem~3.29, Corollaries~4.6 and~4.8, Theorem~5.2]{ball}.
Their Remark~4.7 identifies resonance as a difficulty for more
general data. Their planar paper \cite{plane} reports
unstable solutions away from critical parameters. For a single
plane curve, Theorem~\ref{th:persist} gives a lower layer at
every sufficiently small $h$, including resonant values.
Our comparison with \cite{BNS,plane} rests on abstracts and
later accounts.
We could not verify the full journal texts or the precise
exclusion in \cite{plane}.

For Dirichlet problems $-\Delta u=\lambda g(u)$ in dimensions
one and two, Chekroun \cite[Theorem~3.2, Fig.~1]{Chek} describes
the creation of a multiple point or a new fold by perturbing $g$.
Effects beyond algebraic orders also enter the pinning range for
Swift--Hohenberg fronts in the asymptotic analysis of Chapman
and Kozyreff \cite{CK}. Andrade et al.\ \cite[Theorem~4]{AC}
give conditions for Allen--Cahn branches to reconnect on closed
manifolds. Lam and Scheel
\cite[pp.~2, 5, 12, 24]{LS} study resonances at the trivial state
for Allen--Cahn on annuli and for Swift--Hohenberg on disks and annuli.
In their setting, distinct pairs of angular and radial indices
give the same eigenvalue at resonance.
In \eqref{eq:pde} we vary $p$ with its full interface jet fixed
to prescribe branches and gaps of nonconstant lower layers in \eqref{eq:class}.

\sect{Organization}
Sections~\ref{sec:profiles}--\ref{sec:reduction} identify the two
profiles, construct approximate solutions and reduce the full
Neumann problem to its near-zero modes. We derive the index formula
\eqref{eq:mainindex}.
For $d<L<(1-\theta)M$, large $B$ and small $h$,
Theorem~\ref{th:away} gives exactly one solution in \eqref{eq:class}
per choice of $D$ if $\dist(0,\spec(\mathcal L_{\app_D}/h))>h^L$
for every nonempty $D$.
In Section~\ref{sec:scalar} we minimize an exact scalar equation in
the amplitude. Its minimum is strictly concave in $\log h$.
In Section~\ref{sec:control} we solve a two-point interpolation
problem at each scale. When the points coincide, we prescribe
the value of the normalized minimum in \eqref{eq:observed}
and require its derivative to vanish.
Section~\ref{sec:shell} supplies the required isolated spherical
harmonic. Section~\ref{sec:generic} deduces recurrence of both
regular graphs and gaps by a Baire argument.
Sections~\ref{sec:waves}--\ref{sec:persistence} use the cubic interactions of pairs of waves to prove persistence
and locate singular solutions. Figure~\ref{fig:route} shows where
the two arguments separate.

\begin{figure}
\centering
\begin{tikzpicture}[
  font=\small, every node/.style={align=center},
  passage/.style={draw=slate, line width=.55pt, rounded corners=2pt,
                  text width=5.6cm, inner sep=5pt},
  implication/.style={-{Stealth[length=5pt]},line width=.75pt,draw=slate}]
 \node[passage] (normal) at (-3.35,0)
  {Normal profiles and matching\\$\F_h(\app)=O(h^\infty)$};
 \node[passage] (tangent) at (3.35,0)
  {Solutions satisfying \eqref{eq:class}\\$\|u-\app_D\|_\infty=O(h^{1+(1-\theta)M})$};
 \node[passage,text width=8.6cm] (reduce) at (0,-1.75)
  {Projection onto the near-zero modes\\Exact equations and full Morse index};
 \draw[implication] (normal.south) -- (normal.south |- reduce.north);
 \draw[implication] (tangent.south) -- (tangent.south |- reduce.north);
 \node[passage,draw=sea] (simple) at (-3.35,-3.5)
  {One isolated mode\\Nonzero quadratic term};
 \node[passage,draw=rust] (pair) at (3.35,-3.5)
  {Pairs of opposite waves\\Cubic field of Brouwer degree $+1$};
 \draw[implication,draw=sea] (simple.north |- reduce.south) -- (simple.north);
 \draw[implication,draw=rust] (pair.north |- reduce.south) -- (pair.north);
 \node[passage,draw=sea,fill=sea!5] (gap) at (-3.35,-5.25)
  {Two prescribed fold positions\\or a crossing or disjoint graphs};
 \node[passage,draw=rust,fill=rust!5] (exist) at (3.35,-5.25)
  {Existence through resonance\\and singular solutions};
 \draw[implication,draw=sea] (simple) -- (gap);
 \draw[implication,draw=rust] (pair) -- (exist);
\end{tikzpicture}
\caption{The two uses of the exact reduced equation.}\label{fig:route}
\end{figure}


\sect{Conventions and notation}
All asymptotics are for $h\downarrow0$. We write $\D=h\dd_h$ at
fixed physical position unless other coordinates are specified,
$\br{s}=(1+s^2)^{1/2}$, and $\fl$ for a bound $O(h^K)$ for every
fixed $K>0$. We call such a quantity flat in $h$.
Spatial flatness along $\Sigma$ means vanishing of all jets there.
We use surface measure $d\sigma$, volume measure $dx$, and Hermitian
inner products conjugate linear in the first entry. Eigenvalues are
ordered from below, starting at one and repeated with multiplicity.
We write $\T=\R/(2\pi\Z)$.


\section{The two normal profiles}\label{sec:profiles}
Write $v=u-p$. In the equation
\begin{equation}\label{eq:mean}
               -h^3\Delta v+v^2=q^2+h^3\Delta p
\end{equation}
the first three terms balance for $r=hs$ and $v$ of order $h$.
At a point of slope $\kappa$ the change of variables
$s\mapsto\kappa^{1/3}s$, $v\mapsto v/(h\kappa^{2/3})$
reduces the leading normal problem to unit slope.
For the two profiles see \cite[Propositions~3.2 and~3.6, Lemma~3.5]{ball}
and for positivity of the upper linearization see
\cite[Remark~3.4, (46)]{ball}. In \cite[Remark~B.5]{GP} Karali and
Sourdis credit \cite{plane} with the count of two. We start from
bounded matching as required by \eqref{eq:class}.

\begin{lemma}\label{lem:profiles}
There are exactly two solutions $V_-<V_+$ on $\R$ of
\begin{equation}\label{eq:profile}
             -V''+V^2=s^2,\qquad V-|s|=O(1).
\end{equation}
They are even, strictly increasing for $s>0$, and
$V_-(0)<0<V_+(0)$. On both tails $V_\pm-|s|$ and all derivatives
decay faster than any exponential. For $A_\pm=-\dd_s^2+2V_\pm$,
\begin{equation}\label{eq:gaps}
           \la_1(A_+)>0,\qquad
           \la_1(A_-)=-a_*<0<\la_2(A_-).
\end{equation}
\end{lemma}

\begin{proof}
On either tail $z=V-|s|$ solves $-z''+(V+|s|)z=0$.
Given $b>0$, the potential exceeds $b^2$ for $|s|>T_b$.
Comparison of both signs with multiples of
$e^{-b(|s|-T_b)}+e^{b(|s|-L)}$ up to $|s|=L$, followed by
$L\to\infty$, gives the decay. The equation gives the differentiated
bounds. All the operators in \eqref{eq:gaps} have compact resolvent
by confinement, and simple eigenvalues by the Wronskian identity.

\sect{The upper profile}
The function $|s|$ is a weak subsolution and $S=2\br{s}$ is a
strict supersolution. On $[-L,L]$ with end values $L$ one obtains
an even solution between them by iteration from $S$ with
$-\dd_s^2+2S$ on the left and $s^2+2SV-V^2$ on the right.
The right side is increasing for $V\le S$.
Local compactness gives an entire limit $U\ge|s|$.
The tail comparison works with a factor $1+L$ on the second
exponential, so $U$ is matched. We have $U(0)>0$ by smoothness
and $U\ge |s|$. For any other matched $V$, a positive maximum
of $V-U$ would have $V+U>0$, contrary to the difference equation.
Thus $U=V_+$ is maximal, with $A_+>0$. Since $A_+U'=2s$,
$U'(0)=0$ and $U'\to1$ at $+\infty$, we have $U'>0$ on $(0,\infty)$.

\sect{Existence below the maximum}
By uniqueness for initial data, the difference $w=U-V$ for any
other solution is positive. It solves
\begin{equation}\label{eq:w}
                  -w''+2Uw=w^2,\qquad w(\pm\infty)=0.
\end{equation}
Conversely, minimize the form of $A_+$ subject to
$\int_\R |w|^3=1$. The form controls $H^1$ and
$\int_\R |s|w^2$. These bounds give compactness in $L^3$ by
the one-dimensional sup estimate and truncation of the tails.
An absolute value of a minimizer is a minimizer. Its multiplier
is positive by testing with the minimizer itself. Rescaling and
initial-value uniqueness give a positive solution of \eqref{eq:w}.

\sect{Symmetry and uniqueness}
For $\lambda>0$, $s>\lambda$, write $w^\lambda(s)=w(2\lambda-s)$
and $z=w^\lambda-w$. Then
\[
 -z''+(2U-w^\lambda-w)z
       =2\big(U(s)-U(2\lambda-s)\big)w^\lambda>0.
\]
The coefficient on the left is positive beyond a fixed $S_0$,
uniformly in $\lambda$. Thus $z\ge0$ for $\lambda\ge S_0$ since
it vanishes at both ends. At a positive limiting plane,
$z>0$ in the interior and $z'(\lambda)>0$ by the equation at an
interior minimum and the boundary point lemma. The derivative
keeps this inequality near the plane for slightly smaller $\lambda$,
strict positivity persists on the remaining compact interval up
to $S_0+1$, and comparison applies beyond it. Hence the plane
moves to zero. Starting from the other side gives evenness,
and $z'(\lambda)=-2w'(\lambda)>0$ gives strict decrease.

Suppose $w_1(0)>w_2(0)$. Since
\[
 (w_1'w_2-w_1w_2')'=(w_2-w_1)w_1w_2
\]
and the Wronskian vanishes at zero and infinity, a first crossing
is necessary. There $w_1'<w_2'<0$. The difference of energies
$E(w_1)-E(w_2)$, where
\[
 E(w)=\tfrac12(w')^2-Uw^2+\tfrac13w^3,\qquad E'(w)=-U'w^2
\]
along a solution, is therefore positive at the crossing and
increases while $w_1<w_2$. At a second crossing it would be negative,
and without another crossing it would tend to zero. This proves
uniqueness, since equal values at zero give identical solutions.

\sect{The lower spectrum}
For $V_-=U-w$ we have $A_-w=-w^2$ and
$A_-(-w')=2U'w>0$ on $(0,\infty)$. The first identity gives
a negative direction. Testing the second with the first Dirichlet
eigenfunction on the half-line gives a positive first odd level.
By Sturm oscillation this is the second level. Since $V_-'=U'-w'>0$
on $(0,\infty)$, the negative direction implies $V_-(0)<0$.
\end{proof}

For later use let $\phi>0$ be the $L^2(\R)$-normalized ground state
of $A=A_-$. Tail comparison gives the same exponential estimates for
$\phi$ as for $V_--|s|$. For a choice of $D$ define
\begin{equation}\label{eq:dilate}
 \begin{aligned}
 W_0(y,s)&=\kappa^{2/3}V_\pm(\kappa^{1/3}s),\qquad
              A_y=-\dd_s^2+2W_0(y,s),\\
 \phi_y(s)&=\kappa^{1/6}\phi(\kappa^{1/3}s),\qquad
              \alpha(y)=a_*\kappa^{2/3}.
 \end{aligned}
\end{equation}
The minus sign is used on $D$, the plus sign elsewhere.
We use $\phi_y$ on $D$, where $A_y\phi_y=-\alpha\phi_y$.
The following inverse also applies to polynomial forcing terms
from Taylor expansion in $r$.

\begin{lemma}\label{lem:normalinverse}
If a smooth $f(y,s)$ has expansions at both ends in descending
integer powers of $|s|$, then $A_y Y=f$ has a unique polynomially
bounded solution. Its expansions are obtained by formal division.
The expansions here include estimates after fixed derivatives
in $y,s$, each $s$ derivative lowering the order by one.
For rapidly decreasing data the solution decreases rapidly.
This last assertion holds for $A_y+\tau$ on compact sets of
$(y,\tau)$ where zero is outside its spectrum. It also holds
for $A_y+\alpha$ on $\phi_y^\perp$ over $D$ with forcing
orthogonal to $\phi_y$. The bounds are uniform in smooth
parameters on compact sets.
\end{lemma}

\begin{proof}
On either tail division by $2\kappa |s|$ determines successive
coefficients, as the second derivative followed by division
lowers the order by three. Subtract a smooth cutoff of a sufficiently
long sum so that the remaining forcing is $O(\br{s}^{-2})$.
The spectral inverse exists by \eqref{eq:gaps}. Dilation in
\eqref{eq:dilate} gives smooth dependence in the graph norm on
the fixed line, also for the reduced inverse on the orthogonal
complement. For a shift one uses the resolvent identity.
An $L^2$ solution in the operator domain tends to zero on the
tails. If the forcing is $O(|s|^{-b})$, $b\ge2$, comparison
there with a multiple of $|s|^{-b-1}$ gives the corresponding
bound. The same proof applies to differentiated equations in
the dilated variable. Taking extra powers before using the
equation for two derivatives and interpolation for one gives
the stated differentiated estimates. A polynomially bounded
homogeneous solution decays by the exponential comparison in
Lemma~\ref{lem:profiles}, with a polynomial factor at the remote
end. Spectral invertibility thus gives uniqueness.
\end{proof}


\section{Approximate layers and the error forced by tangential regularity}
\label{sec:reference}
We next compare arbitrary members of \eqref{eq:class} with explicit
functions. These functions solve the boundary condition exactly.
Their residuals must be small even after division by arbitrarily
high powers of $h$, since we will use them at very small spectral
gaps.

\subsection{Matching to all orders}
In the tube let $g_r$ be the metric on the parallel surface,
$J$ the volume density relative to $d\sigma\,dr$ and
$H_r=\dd_r\log J$. Then $J(y,0)=1$ and
$\Delta=\dd_r^2+H_r\dd_r+\Delta_{g_r}$ at fixed $r$ for the last
term. In a disjoint boundary collar let $\rho$ denote inward
distance and $z$ the boundary foot point. Fix smooth cutoffs
$\chi,\chi_\partial$ supported in the respective neighborhoods
and equal to one near the corresponding surfaces.

\begin{proposition}\label{prop:reference}
For every $D$ there is a smooth Neumann family $\app=p+\vap$ on
all sufficiently small $h>0$. Its divided residual
$R=h^{-2}\F_h(\app)$ is $\fl$ in every fixed spatial norm, also
after fixed $\D$ derivatives. With $s=r/h$ and
$\gamma(z)=\sqrt{2|q(z)|}$ one has
\begin{equation}\label{eq:composite}
 \begin{split}
 \app={}&m+h\chi(r)(W_0(y,s)-\kappa |s|)\\
 &-\e\chi_\partial(\rho)
      \frac{\dd_\nu m(z)}{\gamma(z)}e^{-\gamma(z)\rho/\e}
       +O\left(\frac{h^3}{h+|q|}\right).
 \end{split}
\end{equation}
The estimate holds after fixed $\D$ derivatives and in the tube
after tangential derivatives. With $Z=2\vap/h$ and $b_h=1+|q|/h$,
\begin{align}
 c b_h-C\le Z,\qquad &|Z|+|\D Z|\le C b_h ,\label{eq:weight}\\
 Z=2\sum_{i=0}^l h^i W_i
     &+O\big(h^{l+1}\br{s}^{l+2}\big)
                          \qquad (|r|\le\sqrt h).\label{eq:jets}
\end{align}
In \eqref{eq:jets} $l$ is arbitrary and fixed. The bound holds with
fixed $y,s$ derivatives and $h\dd_h$ at fixed $s$.
The $W_i$ depend only on the jets of the data at the interface.
On compact smooth families the cutoffs can be taken independent
of the data. The estimates are then uniform, also for a first
variation of the mean in bounded smooth directions.
\end{proposition}

\begin{proof}
We construct the two expansions, compare their coefficients, and
then sum a sequence of finite approximations.

\sect{Normal and outer equations}
Substitution of $v=hW(y,s)$ in \eqref{eq:mean} gives
\begin{equation}\label{eq:inner}
 -W_{ss}+W^2=h^{-2}q(y,hs)^2+h\Delta p(y,hs)
              +hH_{hs}W_s+h^2\Delta_{g_{hs}}W .
\end{equation}
Starting with \eqref{eq:dilate}, solve at order $h^j$ for $W_j$
by applying Lemma~\ref{lem:normalinverse} to $A_y$. The forcing
has order at most $j+2$ in $\br{s}$ by induction. Hence $W_j$
has order at most $j+1$. In particular,
\begin{equation}\label{eq:first}
 A_y W_1=\kappa q_{rr}(y,0)s^3+\Delta p(y,0)+H_0 W_{0,s}.
\end{equation}
Off the interface the expansion $\sum_{i\ge0}h^{3i} w_i$ for $v$
is determined by
\begin{equation}\label{eq:outer}
 w_0=|q|,\qquad 2w_0w_i=\Delta w_{i-1}
       +\one_{\{i=1\}}\Delta p-\sum_{j=1}^{i-1}w_j w_{i-j}.
\end{equation}

On each side, with $R_0=|r|$, $S=|s|$, the function
$R_0^{3i-1}w_i$ is smooth up to zero by \eqref{eq:outer}.
Its Taylor coefficients $c_{ij}$ satisfy
\begin{equation}\label{eq:common}
    w_i\sim\sum_{j\ge0}c_{ij} R_0^{1+j-3i},\qquad
    W_j\sim\sum_{i\ge0}c_{ij} S^{1+j-3i}.
\end{equation}
Indeed $h^{3i} R_0^{1+j-3i}=h^{1+j}S^{1+j-3i}$.
For each $h$ degree and each lower bound on powers of $S$, only
finitely many terms enter the products and derivatives in
\eqref{eq:inner}. Thus the transformed outer coefficients solve
the normal equations formally at infinity. The leading term of
$W_0$ is $\kappa S$, and division by $2\kappa S$ gives uniqueness
of each subsequent coefficient on the two tails. In particular
$c_{i0}=0$ for $i\ge1$ by the decay of $W_0-\kappa S$.

\sect{Boundary and overlap}
Let $I\ge1$ and $v_o=\sum_{i=0}^I h^{3i} w_i$. Add in the collar
a series $b=\sum_{j=1}^{2I+1}\e^j B_j(z,\rho/\e)$.
In increasing powers of $\e$, set the coefficients through
$2I+1$ of $-\e^2\Delta b+2v_o b+b^2$ equal to zero.
At each step we invert $-\dd_t^2+\gamma^2$ on $t=\rho/\e>0$
with decay and
\[
 B_1'(0)=\dd_\nu m,\qquad B_{2i+1}'(0)=\dd_\nu w_i
           \ (1\le i\le I),\qquad B_{2i}'(0)=0 .
\]
Here $\dd_\nu=-\dd_\rho$. The Green kernel for zero derivative
is $(e^{-\gamma|t-v|}+e^{-\gamma(t+v)})/(2\gamma)$.
Adding $-B_j'(0)e^{-\gamma t}/\gamma$ supplies the derivative.
All forcings are exponentially decaying by induction, including
the polynomial factors from Taylor expansion.

For an even cutoff $\zeta=1$ on $[-1,1]$ supported in $(-2,2)$,
write $\zeta_h=\zeta(r/\sqrt h)$ and $L=3I$. The approximation
\begin{equation}\label{eq:finite}
 u^{[I]}=p+\zeta_h\sum_{j=0}^L h^{1+j} W_j
                 +(1-\zeta_h)v_o+\chi_\partial b
\end{equation}
has zero Neumann derivative. We record the truncation bound
needed when $I$ will vary. Use fixed numbers of derivatives
$\dd_y,h\dd_r$ in the tube, $\dd_z,\e\dd_\rho$ in the collar,
ordinary derivatives elsewhere, and $\D$ throughout.
In any such norm,
\begin{equation}\label{eq:truncation}
 \F_h(u^{[I]}),\quad u^{[I+1]}-u^{[I]}
                         =O_I\big(h^{(3I+2)/2}\big).
\end{equation}
To see the matching error on $\sqrt h\le R_0\le2\sqrt h$,
subtract the rectangle $i\le I$, $j\le L$ in \eqref{eq:common}.
The two bounds are
\[
 C_I\sum_{i=0}^I h^{3i} R_0^{L+2-3i},\qquad
 C_I\sum_{j=0}^L h^{1+j} S^{1+j-3(I+1)}.
\]
Each is $O_I(h^{(L+2)/2})$. The derivatives used here respect
these bounds, including those of $\zeta_h$.
The uncancelled terms in the inner residual before division are
$O_I((h\br{s})^{L+3})$ for $|r|\le2\sqrt h$. The corresponding
outer bound for $R_0\ge\sqrt h$ in the tube is
$O_I(R_0^2(h/R_0)^{3(I+1)})$. Away from the tube it is
$O_I(\e^{2I+2})$ including the collar. The terms differentiated
across the overlap cost at most the matching error since the
Laplacian has coefficient $h^3$. The first new terms of each
series in the successive truncation satisfy the same bound
\eqref{eq:truncation}. All finite estimates persist under
differentiation of smooth data in bounded directions on compact
smooth families, by the recursions and the normal inverse.

\sect{Summation}
Choose a smooth $\vartheta$ equal to one near zero and vanishing
on $[1,\infty)$. In
\[
 \app=u^{[1]}+\sum_{I\ge1}\vartheta(h/\epsilon_I)
                                   (u^{[I+1]}-u^{[I]})
\]
choose $\epsilon_I\downarrow0$ so the $I$th summand is bounded
by $2^{-I}h^I$ through $I$ derivatives of the indicated types.
This is possible by \eqref{eq:truncation}. The sum is locally
finite. Comparing with any fixed truncation, one first telescopes
through a longer fixed truncation and bounds the remaining series
by a geometric sum. The error relative to $u^{[I]}$ is therefore
$O_I(h^{(3I+2)/2})$ for each fixed $I$ in each fixed norm.
Conversion to ordinary derivatives costs at most $h^{-3/2}$
per derivative. This proves flatness of $R$. In choosing the
$\epsilon_I$ we can impose the same bounds for the first
variations on a given bounded set of directions, by the finite
estimates above. This gives the asserted uniformity.
Two choices of summation agree to flat order by comparison
with the same $u^{[I]}$ for arbitrarily large fixed $I$.
Changing the overlap cutoff in \eqref{eq:finite} costs at most
the matching error of order $h^{(3I+2)/2}$ there, and changes
of the boundary cutoff cost an exponentially small error.

For \eqref{eq:composite} the Taylor series of $|q|$ accounts for
$c_{0j}$ in \eqref{eq:common}. The remaining terms with $j\ge1$
are bounded by $C_j h^2\br{s}^{-1}(h\br{s})^{j-1}$ in the inner
sum. For $R_0\ge\sqrt h$ the outer terms with $i\ge1$ are
$O_i(h^3 R_0^{-1}(h/R_0)^{3(i-1)})$ since $c_{i0}=0$.
Taking a sufficiently long fixed truncation absorbs the Taylor
remainders and proves \eqref{eq:composite}, also with the stated
derivatives. The growth estimates on the inner terms yield
\eqref{eq:jets} by the same argument, and \eqref{eq:weight}
follows from \eqref{eq:composite}.
\end{proof}

\subsection{Recovering the profile from a solution}
There is no normal derivative bound in \eqref{eq:class}.
To recover the accuracy of the expansion we use compactness at
scale $h$ once, then estimate the error on individual normal lines.

\begin{proposition}\label{prop:auto}
Put $m_0=(1-\theta)M$. For fixed class constants and small $h$,
every member has a unique choice of $D$ and
\begin{equation}\label{eq:auto}
             w=(u-\app_D)/h,\qquad \|w\|_\infty\le C h^{m_0}.
\end{equation}
For $B$ sufficiently large the converse holds for solutions with
$\|w\|_\infty\le c_B h^{m_0}$, for some $c_B>0$. These assertions
are uniform on compact smooth families subject to \eqref{eq:geometry}
with a common tube and uniform transversality.
\end{proposition}

\begin{proof}
Suppose that $h\downarrow0$ and $y_h\in\Sigma$ tends to $y$.
Scaling all distances by $h$ at $(y_h,0)$ gives local bounds on
$v/h$ by \eqref{eq:class}. By \eqref{eq:mean}, interior elliptic
estimates and bootstrap give local $C^2$ compactness. The first
tangential derivative in the new coordinates is $O(h^{1-\theta})$
on each fixed ball. The limit depends only on $s$, with
$\big|V(s)-\kappa(y)|s|\big|\le B$ for all $s$ and
$-V''+V^2=\kappa(y)^2s^2$. By Lemma~\ref{lem:profiles} the two
possible central values stay uniformly away from zero on opposite
sides. Connectedness on each component fixes the sign throughout
it. The moving-point argument gives uniform convergence to $W_0$
on bounded $s$ intervals for that choice.

The error satisfies the exact equations
\begin{equation}\label{eq:error}
 P w+w^2+R=0,\qquad P=-h^2\Delta+Z,\qquad \dd_\nu w=0 .
\end{equation}
Outside $|r|\le C_0h$ the coefficient $Z+w=(v+\vap)/h$ is
bounded below by $c b_h\ge1$ for fixed large $C_0$, by
\eqref{eq:composite} and \eqref{eq:class}. At a maximum of
$|w|$ there, including the Neumann boundary, $X=\|w\|_\infty$
is at most $\|R\|_\infty$. Hence $X=o(1)$. We claim
\begin{equation}\label{eq:slice}
 X\le C\left(\|R\|_\infty+
       h^2\sup_{|r|<r_0}\big(|\nabla_y^2w|+|\nabla_y w|\big)\right).
\end{equation}
Otherwise divide by $X$ along a sequence on which the right side
without $C$ is $o(X)$. On the normal line through a point of
absolute maximum in the central strip, move the tangential terms
to the right. On bounded $s$ intervals the right side tends to zero,
the first derivative coefficient is $O(h)$, and the potential
converges to $2W_0$. Interior estimates for this ordinary differential
equation give a bounded limit of modulus one somewhere in
$[-C_0,C_0]$, in the kernel of $A_y$. This contradicts
Lemma~\ref{lem:normalinverse}.

On each parallel surface the $M$th derivatives of $w$ are
$O(h^{-\theta M})$. Interpolation in fixed charts bounds the
second term in \eqref{eq:slice} by
$C h^{2(1-\theta)} X^{1-2/M}$, with the direct bound for $M=2$.
If $X>2C\|R\|_\infty$, division by $X^{1-2/M}$ yields
\eqref{eq:auto}. Otherwise the claim follows by flatness.

For the converse, $\app_D$ satisfies both bounds in
\eqref{eq:class} strictly for large $B$ and small $h$ by
\eqref{eq:composite}. If $X=o(1)$, the same positive outer
coefficient gives for each $b>0$ in the tube
\begin{equation}\label{eq:wdecay}
                |w|\le C_b X\br{s}^{-b}+\fl .
\end{equation}
Indeed $\br{s}^{-b}$ is a supersolution of the homogeneous
difference equation beyond a sufficiently large fixed $|s|$.
It can be continued to a positive constant times $h^b$ by
smoothly flattening $|r|$ in a fixed outer part of the tube.
The positive potential dominates the derivatives there.
Comparison for both signs, adding a flat constant for $R$,
gives \eqref{eq:wdecay}. On $h$-balls in the tube the scaled
derivatives of $Z$ are polynomially bounded in $\br{s}$ by
\eqref{eq:finite}--\eqref{eq:truncation}. We can use a slightly
larger tube for these estimates. Interior estimates in
\eqref{eq:error}, starting with the bounded square and then
differentiating, cost only further powers of $\br{s}$ for each
fixed derivative. Taking $b$ sufficiently large gives
$|\nabla_y^j w|\le C_j h^{-j}(X+\fl)$ throughout the tube.
For $j\le M$ we have $m_0\ge (1-\theta)j$, so a sufficiently small
$c_B$ suffices. The off-tube condition and central signs follow
directly from \eqref{eq:composite}.
\end{proof}


\section{The low spectrum and the speed of a reference level}
\label{sec:spectral}
The normal gap yields a comparison on the whole low spectrum,
including multiplicities. This determines the leading index at
resonance. Later we need finer information to find a zero of the
linearization at a solution.

\subsection{Comparison on the interface}
Let $P=-h^2\Delta+Z$ be the reference operator in \eqref{eq:error}.
For $D\ne\varnothing$ define on $D$
\begin{equation}\label{eq:effective}
       S_h=-h^2\Delta_{g_0}-\alpha+h\beta,\qquad
       \beta(y)=2\int_\R W_1(y,s)\phi_y(s)^2\dif s .
\end{equation}
By parity in \eqref{eq:first}, only $\Delta p(y,0)$ in the
forcing contributes to $\beta$.

\begin{proposition}\label{prop:spectrum}
If $D=\varnothing$ then $P\ge c$ for some $c>0$.
Otherwise for some $c>0$,
\begin{equation}\label{eq:compare}
 |\la_i(P)-\la_i(S_h)|\le Ch^2
 \quad\text{if}\quad\min\{\la_i(P),\la_i(S_h)\}\le c .
\end{equation}
For a solution with $\|(u-\app)/h\|_\infty\le\delta=o(1)$, the
comparison for $\mathcal L_u/h$ has additional error $2\delta$
on a possibly smaller fixed window. When $\delta=O(h)$,
\eqref{eq:mainindex} holds with or without the zero eigenvalues.
For $\delta=o(1)$ the leading term still has relative error $o(1)$
when $D\ne\varnothing$.
\end{proposition}

\begin{proof}
Use the norms
\[
  \|v\|_{\mathcal X}^2=\int_\Omega(h^2|\nabla v|^2+b_h|v|^2)\dif x,
  \qquad \|f\|_{\mathcal Y}^2=\int_D(h^2|\nabla f|^2+|f|^2)\dif\sigma .
\]
In tube coordinates the unitary rescaling is
$v\mapsto h^{1/2}J(y,hs)^{1/2}v(y,hs)$. In the rescaled space
let $If=\chi(hs)n_h(y)\phi_y(s)f(y)$ on $D$, extended by zero.
Take a cosine cutoff with a smooth complementary sine and normalize
so that $I^*I=1$. Then $n_h=1+\fl$ in smooth norms.
For the upper choice let $I=0$. Both $I$ and $I^*$ are uniformly
bounded between the corresponding form spaces by differentiation
of the fiber integrals and the decay of $\phi_y$.

\sect{Form estimates}
With $\mathfrak p$ the form of $P$, for $I^*v=0$ we have
\begin{align}
 \mathfrak p(v,v)&\ge c_0\|v\|_{\mathcal X}^2,\label{eq:coercive}\\
 |\mathfrak p(If,v)|&\le Ch\|f\|_{\mathcal Y}\|v\|_{\mathcal X},
                                                     \label{eq:cross}\\
 |\mathfrak p(If,If)-\ip{f}{S_h f}|
                    &\le Ch^2\|f\|_{\mathcal Y}^2 .\label{eq:diagonal}
\end{align}
For \eqref{eq:coercive} partition with the cosine and sine.
The localization error is bounded by $Ch^2\|v\|_2^2$ by expanding
the two gradient squares. The outer potential controls $b_h$
by \eqref{eq:weight}. In the tube the rescaled cosine part is
orthogonal to $\phi_y$ on each fiber of $D$. Its normal kinetic
form is $\int |\dd_s v|^2$ up to an $O(h^2)$ potential after
conjugation, by integration by parts. The tangential square
uses $h(\nabla_y-\frac12\nabla_y\log J)$ and $g_{hs}$.
On $|r|\le r_1$,
\[
          |Z-2W_0|\le C(h+r_1)(1+|s|)
\]
by \eqref{eq:composite} and Taylor's formula. The normal form
controls the $L^2$ norm by \eqref{eq:gaps}, hence also the
normal derivative and the weight $1+|s|$ since $2W_0\ge c|s|-C$.
Taking the cutoff support in a sufficiently small $r_1$ and then
$h$ small proves \eqref{eq:coercive}.

For terms containing $\phi_y$ we use \eqref{eq:jets} on
$|r|\le\sqrt h$. Outside this strip the exponential tail absorbs
every power loss. In \eqref{eq:cross} the leading normal term
vanishes by orthogonality. In the tangential term at $g_0$,
\[
 \int \chi n_h\phi_y \nabla_y v\dif s
          =-\int \nabla_y(\chi n_h\phi_y)v\dif s
\]
in rescaled coordinates. This gives one factor $h$ of gain.
The coefficients $g_{hs}^{-1}-g_0^{-1}$ and $\nabla_y\log J$
are $O(h|s|)$. All resulting polynomial weights on the profile
are integrable, proving \eqref{eq:cross}. On the diagonal, the
linear variation of $g_{hs}^{-1}$ is odd in $s$, while the
derivative of the normalized profile integrates to zero against
itself. Thus all first order terms except the one from $2hW_1$
vanish. This proves \eqref{eq:diagonal}.

\sect{Comparison and counting}
For $\lambda<c_0/2$, minimize the form of $P-\lambda$ on
$If+v$, $I^*v=0$, for fixed $f$. The unique minimum differs
from $\ip{f}{(S_h-\lambda)f}$ by at most $Ch^2\|f\|_{\mathcal Y}^2$
by \eqref{eq:coercive}--\eqref{eq:diagonal}. Completion of the
square preserves its negative count and nullity, the remaining
block being positive. Since $\|f\|_{\mathcal Y}^2\le
\ip{f}{(S_h+C)f}$ for large $C$, the two bounding forms have
levels $\la_i(S_h)-\lambda\pm Ch^2(\la_i(S_h)+C)$ with adjusted
constants. Comparing at ordered levels gives \eqref{eq:compare}
for $c<c_0/2$. The perturbation from $P$ to $\mathcal L_u/h$
is multiplication by $2w$.

For $\delta=O(h)$ it remains to count $-h^2\Delta_{g_0}-\alpha$
below thresholds $\pm Ch$. In $L^2(D,\alpha\,d\sigma)$ this count
is bounded on both sides by those of $-\alpha^{-1}\Delta_{g_0}$
below $h^{-2}(1\pm C'h)$, since $\alpha$ has a positive minimum.
The principal metric is $\alpha g_0$. Changing unitarily to its
volume measure adds only a smooth bounded potential. Indeed the
weighted divergence form becomes the ordinary gradient form plus
a zeroth order term after integration of the cross term.
We use the sharp Weyl law \cite[Theorem~3.3.4]{Weyl} on a smooth
closed $d$-manifold. For the nonnegative Laplacian the count at
$R^2$ is $\omega_d(2\pi)^{-d} R^d$ times the Riemannian volume
plus $O(R^{d-1})$. The two thresholds give \eqref{eq:mainindex}
since $d\mathrm{vol}_{\alpha g_0}=\alpha^{d/2}d\sigma$.
The same bounds cover both counting conventions, by one-sided
limits. With $\delta=o(1)$ replace $C'h$ by $C'(h+\delta)$.
\end{proof}

\subsection{Passage through zero}
An $O(h^2)$ error in \eqref{eq:compare} allows both signs very
close to zero. To estimate the measure of small gaps we differentiate
the reference operator itself. Write
$g_D(h)=\dist(0,\spec P)$ for its gap at zero.

\begin{lemma}\label{lem:speed}
For $D\ne\varnothing$, every normalized eigenfunction $\psi$ of
$P$ with $|\lambda|\le c$ for a sufficiently small fixed $c>0$
satisfies, with $f=I^*\psi$,
\begin{equation}\label{eq:speed}
       \ip{\psi}{(\D P)\psi}
         =2\int_D(\alpha+\lambda)|f|^2\dif\sigma+O(h),
       \qquad \|f\|^2=1+O(h^2).
\end{equation}
Ordered levels in this strip have derivatives in $\log h$ bounded
above and bounded away from zero on the positive side almost
everywhere. For $0<\tau<c$,
\begin{equation}\label{eq:measure}
 |\{h\in[H,2H]:g_D(h)\le\tau\}|\le C H^{1-d}\tau .
\end{equation}
\end{lemma}

\begin{proof}
Write $\psi=If+v$. By \eqref{eq:weight}, $\|\psi\|_{\mathcal X}$
is bounded. Testing against $v$ and using
\eqref{eq:coercive}--\eqref{eq:cross} gives $\|v\|_{\mathcal X}=O(h)$.
Thus $\|f\|^2=1+O(h^2)$, and \eqref{eq:diagonal} gives
\[
          h^2\|\nabla f\|^2
            =\int_D(\alpha+\lambda)|f|^2\dif\sigma+O(h).
\]
In the differentiated form at fixed physical position
\eqref{eq:weight} allows replacement of $\psi$ by $If$ with
error $O(h)$. In the potential derivative the order zero
coefficient in the tube is $-2s W_{0,s}$ by \eqref{eq:jets}.
It cancels the normal kinetic contribution since
\[
      \|\phi_y'\|^2=\int_\R s W_{0,s}\phi_y^2\dif s .
\]
This identity follows by differentiating the Rayleigh quotient of
$A_y$ on $\xi^{1/2}\phi_y(\xi s)$ at $\xi=1$. The tangential
contribution proves \eqref{eq:speed}.

For a fixed small positive $h$, local form comparison gives
Lipschitz ordered eigenvalues. Even at a multiple level every
limiting difference quotient is a value of the derivative form on
a unit vector in that eigenspace. Indeed a subsequence of nearby
unit eigenvectors converges strongly in $L^2$ and weakly in $H^1$
to such a vector. Subtract the equations tested against the
opposite vectors and divide by the step and their inner product.
Taking $c<\min_D\alpha/2$ proves the speed bounds. Each level
therefore passes through $[-\tau,\tau]$ at most once, spending
$O(\tau)$ logarithmic time there. By \eqref{eq:compare} at $H$
only $O(H^{-d})$ levels can enter on $[H,2H]$. This proves
\eqref{eq:measure}.
\end{proof}

\subsection{What the Taylor coefficients determine}
A stronger comparison holds between data that agree to all orders
along the lower components. It will allow changes in the problem
away from these components, even changes of domain.

\begin{proposition}\label{prop:local}
Consider two problems satisfying \eqref{eq:geometry}, with the
same nonempty union $D$ of lower components in Euclidean space.
Suppose the jets of $q$ and $\Delta p$ agree along $D$.
For the corresponding reference operators $P_1,P_2$,
\begin{equation}\label{eq:local}
   |\la_i(P_1)-\la_i(P_2)|=\fl
   \qquad\text{if}\qquad \min_{\ell=1,2}\la_i(P_\ell)\le c
\end{equation}
for some $c>0$, uniformly in the index. One may replace either
operator by $\mathcal L_u/h$ at a solution with
$\|(u-\app)/h\|_\infty=\fl$ for the indicated choice.
At a simple level in \eqref{eq:local} separated from the rest by a fixed power of $h$,
the corresponding real unit eigenfunctions agree up to sign and
flat errors in each fixed spatial norm in a common smaller tube.
They are flat outside that tube. For the reference operators
the logarithmic derivatives of these simple levels also agree
up to flat errors.
\end{proposition}

\begin{proof}
Let $d_D$ be a bounded Lipschitz function equal to $|r|$ near
$D$, positive off $D$ and bounded below away from its tube.
By \eqref{eq:composite} and $V_+>0$, each potential exceeds
$4c$ outside $d_D\le C h$ for small $c>0$ and large $C$.
For an eigenfunction $v$ with eigenvalue $\lambda\le2c$,
testing against $e^{2\Phi}v$, $\Phi=\gamma d_D/h$, gives
\[
 \int_\Omega \left(h^2|\nabla(e^\Phi v)|^2+
       (Z-\lambda-h^2|\nabla\Phi|^2)|e^\Phi v|^2\right)\dif x=0 .
\]
For the perturbed operators replace $Z$ by $Z+2w$.
For small fixed $\gamma>0$ we obtain a uniform weighted $L^2$
and scaled gradient bound on each unit eigenfunction, since
$\Phi$ is bounded where $d_D\le C h$. Thus the tails outside
$d_D<\sqrt h/2$ are flat. Neumann estimates, with at most power
losses for fixed derivatives of the coefficients, give the same
conclusion in fixed smooth norms outside $d_D<\sqrt h$.
For the true solutions the derivative bounds on $w$ follow
by bootstrap in \eqref{eq:error}.

On $d_D\le\sqrt h$ the two potentials agree up to flat errors
by \eqref{eq:inner} and \eqref{eq:jets} with arbitrarily large $l$.
The same holds for the derivatives $\D Z$ of
the references, by $\D|_r=\D|_s-s\dd_s$.

Cutting off in a fixed common tube now preserves inner products
and quadratic forms up to flat errors on the span of the eigenvectors
below $2c$. Indeed there are $O(h^{-d})$ of them by
Proposition~\ref{prop:spectrum}. Applying min--max in both
directions, first at levels below $c$ and then below $2c$,
gives \eqref{eq:local}. At a separated level the cutoff vector
has flat residual, so its projection error is flat by the gap.
The equation gives the estimates on spatial derivatives,
and pairing the differentiated forms gives the derivative
assertion. All estimates are uniform under the compactness
and uniform geometry assumptions of Proposition~\ref{prop:auto}.
\end{proof}


\section{The exact finite-dimensional equation}\label{sec:reduction}
The estimate \eqref{eq:measure} gives a useful existence set.
At its omitted parameters we keep the near-zero modes as unknowns.
The complement can contain many negative directions, which must
be included in the index of a lifted solution.

\subsection{Solving when the gap suffices}
We first record an inverse estimate. Let $\Pi$ be the projection
onto any collection of eigenspaces of $P$ in a bounded energy
interval, allowing $\Pi=0$, and set $Q=1-\Pi$. If the spectrum on
$\Ran Q$ is separated from zero by $0<\gamma\le1$, then
\begin{equation}\label{eq:inverse}
 \|\Pi\|_{2\to\infty}\le C h^{-N/2},\qquad
 B_Q=(P|_{\Ran Q})^{-1}Q,\qquad
 \|B_Q\|_{\infty\to\infty}\le C h^{-N/2}\gamma^{-1}.
\end{equation}
Indeed the Neumann heat operator at time $s\le1$ has
$L^2\to L^\infty$ norm at most $C s^{-N/4}$.
To recall the estimate, extension in smooth boundary charts and
Fourier splitting at radius $R$ give
$\|v\|_2^2\le C R^N\|v\|_1^2+C R^{-2}\|v\|_{H^1}^2$.
Optimizing yields
$\|v\|_2^{2+4/N}\le C\|v\|_1^{4/N}\|v\|_{H^1}^2$.
For $v=e^{s(\Delta-1)}v_0$, use $L^1$ contraction and integrate
$(\|v\|_2^2)'=-2\|v\|_{H^1}^2$, then apply duality.
Since $Z\ge-C$, parabolic comparison bounds $|e^{-sP}f|$ by
$e^{Cs}e^{s h^2\Delta}|f|$. Factoring $e^{-P}$ out of $\Pi$
gives its estimate. For $w=B_Q f$ use
\[
     w=e^{-P}w+\int_0^1 e^{-sP}Q f\dif s .
\]
The first term uses $\|w\|_2\le\gamma^{-1}\|f\|_2$ and the second
uses $Q f=f-\Pi f$. This proves \eqref{eq:inverse}.

\begin{theorem}\label{th:away}
For each small $h$ the upper choice gives the unique semistable
solution of \eqref{eq:pde}, and it is strictly stable.
On one open set of $h$ whose complement in $(0,H)$ has length
$O(H^K)$ for every $K>0$, all choices of $D$ give nondegenerate
solutions with $u-\app_D=\fl$ in every fixed spatial norm.
For $d<L<m_0$, $m_0=(1-\theta)M$, and sufficiently large $B$,
the simultaneous inequalities $g_D(h)>h^L$ for all nonempty $D$
give exactly $2^{\#\pi_0(\Sigma)}$ members of \eqref{eq:class},
one for each choice. These inequalities exclude length
$O(H^{1+L-d})$ in $(0,H)$.
\end{theorem}

\begin{proof}
Let $r(h)=e^{-1/h}+\sum_D\|R_D\|_\infty$ and
$\tau(h)=\exp[-\sqrt{\log(1/h)\log(1/r(h))}]$ for small $h$.
Both are flat, and $r=o(h^a\tau^b)$ for all fixed $a,b>0$.
For $g_D>\tau$ use \eqref{eq:inverse} with $\Pi=0$ in
$w=-P^{-1}(R+w^2)$. The sup ball of radius
$2Ch^{-N/2}r/\tau$ is invariant with contraction ratio tending to
zero. The resulting $2\|w\|_\infty=o(\tau)$ gives invertibility,
and elliptic regularity gives flatness in all fixed norms.
The implicit function theorem gives smooth local dependence.
The upper choice has a uniform positive gap.
For any other solution $u$, its difference from the upper
solution $U$ satisfies
\[
                 \mathcal L_U(U-u)=(U-u)^2 .
\]
Testing with the negative part and then applying the strong
maximum principle gives $U-u>0$. Hence
$\mathcal L_u(U-u)=-(U-u)^2$ gives a negative direction.
This proves uniqueness of the semistable solution.

Sum \eqref{eq:measure} on dyadic intervals with the supremum of
$\tau$ there, then sum over $D$. The resulting common good set
is open with the stated complement. The same argument with
$h^L$ gives the power estimate. For this test any two class
members with the same choice satisfy
\[
       (P+w_1+w_2)(w_1-w_2)=0,\qquad
             \|w_1+w_2\|_\infty\le C h^{m_0}
\]
by Proposition~\ref{prop:auto}. The gap exceeds this bound.
For the upper choice use the uniform gap in the same argument.
The constructed solutions belong by the converse in that proposition.
\end{proof}

In subcritical dimensions there is a useful check on the scope
of this count. The full problem has a second solution of bounded
index even when every lower choice in \eqref{eq:class} is absent.

\begin{corollary}\label{cor:outside}
For $2\le N\le5$ and every sufficiently small $h$ there is a
solution of index one. It lies outside any fixed class
\eqref{eq:class} for all sufficiently small $h$.
\end{corollary}

\begin{proof}
At fixed $h$ the form of $\mathcal L_U$ controls $H^1$.
Minimize it subject to $\int_\Omega |z|^3=1$.
Compactness of $H^1\hookrightarrow L^3$ gives a nonnegative
minimizer. Scaling by its positive multiplier gives
$\mathcal L_U z=z^2$ with zero normal derivative. Elliptic
bootstrap gives smoothness. Indeed, from $z\in L^p$ one obtains
$W^{2,p/2}$, gaining integrability for $p>N/2$ until boundedness,
starting with a Sobolev exponent above $N/2$.
Then $u=U-z$ solves \eqref{eq:pde}.
The constrained second variation gives $\mathcal L_U-2z\ge0$
on $\int z^2 v=0$, while its value on $z$ is $-\int z^3<0$.
Thus the index is one. By Propositions~\ref{prop:auto} and
\ref{prop:spectrum} every nonempty $D$ in the class has index
tending uniformly to infinity, and the upper choice has index zero.
\end{proof}

\subsection{All parameters and bounded clusters}
We now give an exact test throughout the excluded set as well.
We use a global Lipschitz modification only to define the
complementary solution for arbitrary coordinates.

\begin{theorem}\label{th:reduce}
Fix $0<L<m_0$, $D\ne\varnothing$ and small $h$.
Take $\Pi=\one_{[-h^L,h^L]}(P)$ and let $f$ be the square
on $[-h^L/4,h^L/4]$ extended by its two tangent lines.
For $x\in\Ran\Pi$ define $w$ and $G$ by
\begin{equation}\label{eq:globalgraph}
      w=x-B_Q(R+f(w)),\qquad
      G(x)=P x+\Pi(R+f(w)).
\end{equation}
Keep precisely the zeros of $G$ with $\|w\|_\infty<h^L/4$
and $\app+h w$ satisfying \eqref{eq:class}.
They give all members for $D$, bijectively.
Near each retained zero $G$ is analytic and
\begin{equation}\label{eq:inertia}
 \ind(u)=\#\{\la_i(P)<-h^L\}+\ind G'(x),
           \qquad \nul(u)=\dim\ker G'(x).
\end{equation}
Here $\ind$ of a real symmetric matrix counts its strictly
negative eigenvalues. An invertible derivative gives a locally
unique branch of PDE solutions in the parameter.
\end{theorem}

\begin{proof}
Since $\|f'\|_\infty\le h^L/2$, the first equation of
\eqref{eq:globalgraph} is an $L^2$ contraction of ratio at most
$1/2$. Elliptic bootstrap for the Lipschitz nonlinearity gives
a continuous representative. At the retained points $f(w)=w^2$.
The two equations then coincide with the projections of
\eqref{eq:error}. The strict cutoff is automatic for members
by \eqref{eq:auto}. The complement of the linearization
$P+2w$ compressed to $\Ran Q$ stays invertible, with unchanged
index, along $P+2s w$, $0\le s\le1$, by the $L^2$ gap.
The same inverse acts between the corresponding Neumann $W^{2,p}$
and $L^p$ spaces for $p>N$ by regularity. The analytic implicit
function theorem there applies with the original square in
a neighborhood of the retained point. By uniqueness this local
graph agrees with \eqref{eq:globalgraph}.

Write $L_w=P+2w$ and $L_{w,Q}=QL_w|_{\Ran Q}$.
Differentiation gives
\[
 G'=\Pi L_w\Pi-\Pi L_w Q L_{w,Q}^{-1}Q L_w\Pi
                    \quad\text{on }\Ran\Pi .
\]
In the form of $L_w$ on $\xi+v$, $\xi\in\Ran\Pi$, $v\in\Ran Q$,
completion of the square replaces $v$ by $v+L_{w,Q}^{-1}Q L_w\xi$,
leaving $\ip{\xi}{G'\xi}$. This bijective change of variables
proves \eqref{eq:inertia} and identifies the kernel.
When $G'$ is invertible, the implicit function theorem for the
original equation gives a unique local branch in $h$.
\end{proof}

We will use smooth coordinates that vary with $h$ for an isolated
cluster. Over $h\asymp H\downarrow0$ we call a bound polynomial
if it is $O(H^{-C})$ for a fixed $C$, which may depend on the
derivative order.

In Section~\ref{sec:waves} we need the same leading normal
operator at every foot point and a constant coefficient for the
azimuthal energy on the torus. To allow for this normalization,
multiply \eqref{eq:error} by $b^2$ and use the measure
$c_h b^{-2}dx$. Here $b>0$ is a fixed smooth function on $\overline\Omega$,
and the positive scalar $c_h$ and its reciprocal have polynomial
bounds including fixed logarithmic derivatives. Write $T=b^2P$, $R_b=b^2R$, $N_b=b^2$,
or just use $b=c_h=1$. This operation preserves the inertia of the
linearization by equality of forms up to the positive factor $c_h$.

\begin{lemma}\label{lem:chart}
Suppose that a cluster of bounded rank of $T$ at $h=H$ lies in
$[-H^L/4,H^L/4]$, and that the other levels have modulus at least
$H^L$. On $|t|\le H^{P_0}$, $t=\log(h/H)$, for some $P_0$,
there is a smooth orthonormal frame $E$ for the cluster.
With $\Pi=EE^*$, $Q=1-\Pi$ and $B_Q=(T|_{\Ran Q})^{-1}Q$,
the equations
\begin{equation}\label{eq:chart}
 \begin{aligned}
 w&=Ex+z_\perp,\qquad z_\perp=-B_Q\big(R_b+N_b(Ex+z_\perp)^2\big),\\
 G(t,x)&=E^*\big(T w+R_b+N_b w^2\big)
 \end{aligned}
\end{equation}
define a smooth graph $z_\perp=z_\perp(t,x)\in\Ran Q$
and a reduced map $G$, both analytic in $x$ for
$|x|\le H^{T_0}$ with some fixed $T_0$. The graph contains every
solution with $\|w\|_\infty\le H^{T_0+C_0}$ for fixed sufficiently
large $C_0$. All fixed derivatives of $E,z_\perp,G$ have polynomial
bounds, including spatial derivatives where applicable.
At $x=0$, $z_\perp$ and $\dd_x z_\perp$ are flat with their fixed $t$ and spatial
derivatives. At a zero the index is the negative count off the
cluster plus $\ind G_x$, and the nullities agree.
The same assertions without $t$ derivatives hold at a single
parameter with any constant factors giving polynomial separation
of the cluster and a polynomial gap on its complement.
\end{lemma}

\begin{proof}
Cauchy integration of the resolvent on $|\lambda|=H^L/2$
gives the projection. The resolvent from $L^2$ to Neumann $H^2$
has polynomial norm by the spectral gap and the equation. In
fixed coordinates the derivatives of $T:H^2\to L^2$ are polynomial
by Proposition~\ref{prop:reference}. The resolvent identity thus
preserves the contour for $|t|\le H^{P_0}$ with $P_0$ large
and bounds each fixed derivative by a power of $H^{-1}$. Project an initial frame
and multiply by the inverse square root of its Gram matrix,
shortening the interval so that the Gram matrix stays close to
the identity. Elliptic estimates on $TE=E(E^*TE)$ and its
derivatives yield the spatial bounds. The same argument at fixed
$h$ uses contours in the separating gaps.

The complementary inverse has polynomial sup norm by
\eqref{eq:inverse} for $b=1$. In general start with the $L^2$
estimate, then apply the Neumann $W^{2,p}$ estimates and Sobolev
embedding successively up to the sup norm. The equation divided
by $h^2 b^2$ and the finite projection cost only powers of $H^{-1}$.
Differentiation of $TQ+\Pi$ and its inverse gives polynomial
derivative bounds as well, using $W^{2,p}$ with $p>N$ on bounded
data. These estimates apply to nonconstant smooth families of
coefficients whenever their differentiated bounds are polynomial.

The equation for $z_\perp$ is therefore a contraction on a sup ball of
radius $H^a$ for $a$ sufficiently large and then $T_0$ sufficiently
large compared with $a$. In fact its Lipschitz constant is bounded
by $2\|B_Q\|\|N_b\|_\infty(\|E\|H^{T_0}+H^a)$.
The same proof works on the complexified ball.
Containment follows by $x=E^*w$, $z_\perp=Qw$.
Differentiation of the contraction and elliptic bootstrap give
the asserted bounds. At $x=0$ the forcing is flat, and after
one $x$ derivative it still contains a flat factor.
Finally $G$ is the gradient in the real coordinates $x$ of
\begin{equation}\label{eq:energy}
 \tfrac12\ip{w}{T w}+\ip{R_b}{w}
                 +\tfrac13\int N_b w^3 c_h b^{-2}\dif x_{\rm phys}
\end{equation}
restricted to the graph, since the derivative in the complementary
variables vanishes. The argument of \eqref{eq:inertia} applies
on this small ball.
\end{proof}


\section{The solution set near one isolated mode}\label{sec:scalar}
Fix a nonempty $D$ and use $b=c_h=1$ in Lemma~\ref{lem:chart}.
When the first nonlinear coefficient is nonzero we can minimize
the scalar equation in the amplitude. The sign of this minimum
decides the count at a fixed parameter. Its curvature decides how
the count can change across a window.

\begin{theorem}\label{th:scalar}
Let $H\downarrow0$ along a sequence. At $h=H$ suppose $P$ has a simple
eigenvalue $\lambda(0)=\Fl$, the remaining spectrum has modulus at
least $H^L$, and a real unit eigenfunction $\psi(0)$ satisfies
\begin{equation}\label{eq:cubicmoment}
               \left|\int_\Omega\psi(0)^3\dif x\right|\ge H^A
\end{equation}
for fixed $L,A>0$. Write $t=\log(h/H)$, and continue the level
and the unit vector smoothly. Choose the sign so that the
cubic moment $M_3(t)=\int_\Omega\psi(t)^3\dif x$ is positive. For $m_0=(1-\theta)M$ sufficiently large,
then $B$ sufficiently large and then $P_*>0$ sufficiently large,
the following description is exact on $|t|\le H^{P_*}$.

Use $Ex=x\psi(t)$ in \eqref{eq:chart}. For some fixed $T<m_0$
the function $M_3(t)G(t,x)$ is strictly convex for $|x|\le H^T$
and has a unique interior minimum $m_H(t)$.
The roots in this rectangle correspond bijectively to all
members for $D$ in the window. In a smooth coordinate $Y$
increasing in $x$ the equation is
\begin{equation}\label{eq:minimal}
                 Y^2=-m_H(t),\qquad
                 m_H''(t)=-\tfrac12\lambda'(0)^2+o(1).
\end{equation}
Both $m_H(0)$ and $m_H'(0)$ are flat, and $m_H$ is negative
at the two endpoints. Let $\mathfrak d$ be its maximum.
If $\mathfrak d<0$ there are two separate regular graphs.
If $\mathfrak d=0$ there are two graphs with one transverse crossing.
If $\mathfrak d>0$ two ordinary folds bound an open gap with no member
for $D$. There is one solution at each fold and two elsewhere outside
the gap.

Let $n$ be the negative count off the simple level.
The index is $n+\one_{\{Y<0\}}$ and the nullity is
$\one_{\{Y=0\}}$. There is exactly one level $\mu$ of
$\mathcal L_u/h$ in $(-H^L/3,H^L/3)$. Uniformly at the roots,
\begin{equation}\label{eq:truelevel}
 \mu=(2+o(1))Y,\qquad
 \|u_+-u_-\|_2=\frac{(2+o(1))h}{M_3(0)}\sqrt{-m_H(t)}
                  \quad(m_H<0),
\end{equation}
where the two solutions are indexed by the sign of $Y$.
When $\mathfrak d>0$ and $t_c$ maximizes
$m_H$, the two folds have positions
\begin{equation}\label{eq:width}
             t_\pm=t_c\pm\frac{2\sqrt{\mathfrak d}}{\lambda'(0)}
                                           (1+o(1)).
\end{equation}
\end{theorem}

\begin{proof}
The order of choices matters because the chart must capture the
whole class, and all its small roots must return to the class.
Start on the interval of Lemma~\ref{lem:chart}. By
\eqref{eq:cubicmoment} and the polynomial derivative bounds
we may shorten it to have $M_3\ge H^A/2$. At $x=0$, $z_\perp,\dd_x z_\perp$
are flat, and $\ip{\psi}{Pz_\perp}=0$ identically. Hence
\begin{equation}\label{eq:scalar}
 G=\epsilon_0(t)+(\lambda(t)+\epsilon_1(t))x+
                       (M_3(t)+\epsilon_2(t))x^2+x^3 E_3(t,x),
\end{equation}
where the $\epsilon_i$ are flat with each fixed number of derivatives,
and the corresponding bounds on $E_3$ are polynomial.

Choose $T$ large enough for $G_{xx}\ge M_3$ and
$H^T\sup |E_3|=o(\inf M_3)$ on $|x|\le H^T$.
Then take $m_0$ large enough that \eqref{eq:auto} gives containment
in this interval and in the chart. Take $B$ as in
Proposition~\ref{prop:auto}. By Lemma~\ref{lem:speed},
$\lambda'=d\lambda/dt$ stays between two positive constants.
We now take $P_*$ large, so $|\lambda|\le C H^{P_*}+\Fl$,
$G(t,\pm H^T)>0$, and $G_x$ has opposite signs at the two ends.
The minimizer $x_c(t)$ and all roots satisfy
\begin{equation}\label{eq:rootsize}
               |x|\le C|\lambda|/M_3+\Fl
\end{equation}
by \eqref{eq:scalar} and the convexity bound. By increasing $P_*$
the corresponding $\|w\|_\infty$ is $o(h^{m_0})$ by
Lemma~\ref{lem:chart}. Thus every root returns to the class.

Write $F=M_3 G$. Implicit differentiation of $F_x(t,x_c)=0$ gives
\begin{equation}\label{eq:curvature}
     m_H'=F_t(t,x_c),\qquad
     m_H''=\left(F_{tt}-F_{tx}^2/F_{xx}\right)(t,x_c).
\end{equation}
At $t=0$, \eqref{eq:rootsize} gives $x_c(0)=\Fl$, hence
$m_H(0),m_H'(0)=\Fl$. On the window, \eqref{eq:scalar} gives
\[
 F_{tt}=o(1),\qquad F_{tx}=M_3\lambda'+o(M_3),\qquad
 F_{xx}=2M_3^2+o(M_3^2)
\]
at $x_c$. Indeed each omitted term contains a flat factor,
$x_c$ or $\lambda$, multiplied by a polynomially bounded
coefficient. The exponents in these bounds and in the bound
for $\lambda''$ are fixed before increasing $P_*$. Thus $\lambda'(t)=\lambda'(0)+o(1)$
and \eqref{eq:minimal} follows for the second derivative.
Integration from zero gives both endpoint signs, an interior
maximum and strict concavity.

Taylor's formula in $x$ gives $F=m_H+Y^2$ with
\begin{equation}\label{eq:square}
 Y=(x-x_c)\left[\int_0^1(1-s)
               F_{xx}(t,x_c+s(x-x_c))\dif s\right]^{1/2}.
\end{equation}
The derivative $Y_x$ is positive at $x_c$, and away from it
$2YY_x=F_x$ has the sign of $x-x_c$. Thus $G_x$ has the sign
of $Y$, giving the inertia statement. Negative $m_H$ gives two
roots. A double zero of $m_H$ has
$-m_H=(t-t_c)^2 a(t)$ with $a(t_c)>0$ and $a$ smooth, so
the two graphs cross with distinct slopes in $Y$.
A simple zero gives $dt/dY=0$ and
$d^2t/dY^2=-2/m_H'\ne0$ at $Y=0$.
The frame and \eqref{eq:chart} preserve these local descriptions
since $x=\ip{\psi}{w}$. Strict concavity exhausts the possibilities.

For the relative estimates in \eqref{eq:truelevel}, the bound
$F_{xx}=(2+o(1))M_3(0)^2$ holds also between the two roots,
by \eqref{eq:scalar}, \eqref{eq:rootsize} and a sufficiently large
$P_*$. Thus $Y_x=(1+o(1))M_3(0)$ by \eqref{eq:square} and
$2YY_x=F_x$. Also $\|\dd_x z_\perp\|_2=o(1)$ throughout that segment
by the bounds of Lemma~\ref{lem:chart} and \eqref{eq:rootsize}.
Integration gives the distance formula. For the eigenvalue, take
$P_*$ large enough that the complementary gap remains at least
$3H^L/4$ and $\|w\|_\infty=o(H^L)$. By min--max there is just
one level in the indicated interval. Put $L_{w,Q}=Q(P+2w)|_{\Ran Q}$
and $v=Q(2w\psi)$. The Schur complement of
$P+2w-\mu$ is zero. Subtracting it from the Schur complement
at spectral parameter zero gives
\begin{equation}\label{eq:schurslope}
     G_x=\mu\left(1+\ip{v}{(L_{w,Q}-\mu)^{-1}L_{w,Q}^{-1}v}\right).
\end{equation}
The correction in parentheses is $O(H^{-2L}\|w\|_\infty^2)=o(1)$
in excess of one. Since $G_x=2YY_x/M_3$ and $M_3(t)/M_3(0)=1+o(1)$,
the eigenvalue estimate follows without dividing by a small
separation between the roots. Finally, Taylor's integral formula
at $t_c$ and \eqref{eq:minimal} give \eqref{eq:width} uniformly
even for a flat positive maximum.
\end{proof}

\subsection{Separation of the two true levels}
When there is no fold, the location of the maximum of $m_H$
is defined using the chosen reduction. We will prescribe a
quantity intrinsic to the two solutions. Write
$\mu_+(t),\mu_-(t)$ for the simple eigenvalues in
\eqref{eq:truelevel} at the solutions $u_+,u_-$, respectively.

\begin{lemma}\label{lem:separation}
In Theorem~\ref{th:scalar}, increasing $P_*$ if necessary, there
is a smooth positive function $s_H(t)=1+o(1)$ on the window with
\begin{equation}\label{eq:observed}
 \widetilde m_H=m_H/s_H,\qquad
 \widetilde m_H''=-\tfrac12\lambda'(0)^2+o(1),\qquad
 (\mu_+-\mu_-)^2=-16\widetilde m_H\quad(m_H<0).
\end{equation}
All fixed derivatives of $s_H$ have polynomial bounds. These
bounds include one data derivative whenever the corresponding
bounds on the chart and the reference hold with that derivative.
In particular, on two disjoint graphs $\mu_+-\mu_-$ has a unique
minimum in the interior of the window.
\end{lemma}

\begin{proof}
Use the graph also off its zeros, and denote the small eigenvalue
of $P+2w(t,x(t,Y))$ by $\mu(t,Y)$. The map in $Y$ is analytic
on a complex disk of radius $H^{b_1}$ for some fixed $b_1>0$, with
polynomial bounds on all fixed derivatives on a smaller disk.
Indeed the contraction in Lemma~\ref{lem:chart} works for complex
$x$. At $x_c$ the radicand in \eqref{eq:square} is bounded below
by a power of $H$, and all its fixed derivatives have polynomial
bounds. On $|x-x_c|\le H^{b_2}$ with $b_2$ sufficiently large
it thus admits a holomorphic square root. Increasing $b_2$
again, we have $|Y_x-Y_x(t,x_c)|\le Y_x(t,x_c)/2$ there.
Solving for $x$ by contraction using the central derivative gives
a holomorphic inverse on $|Y|\le H^{b_2}Y_x(t,x_c)/2$.
This contains $|Y|\le H^{b_1}$ for large enough $b_1$ since
$Y_x(t,x_c)\ge c H^A$. By \eqref{eq:rootsize} at $x_c$ and
the polynomial derivative bounds we have $2\|w\|_\infty=o(H^L)$
on the latter disk for $b_1,P_*$ sufficiently large. The resolvent series on
$|\mu|=H^L/2$ gives a holomorphic projection of rank one and
a holomorphic eigenvalue. The bounds follow by differentiation
of these constructions and Cauchy's estimates, also with the
indicated data variation.

Identity \eqref{eq:schurslope} holds throughout the real graph
near $Y=0$, since the complementary equation holds there.
Thus $\mu(t,0)=0$. At $t=0$ the minimizer is flat,
$Y_x=M_3(0)+\Fl$ and the correction in \eqref{eq:schurslope}
is flat. Hence $\mu_Y(0,0)=2+\Fl$.
We split the holomorphic eigenvalue into even and odd parts.
For $v=Y^2$ define
\begin{equation*}
 \tag{\theequation a}\label{eq:parts}
 D_H(t,v)=\frac{\mu(t,Y)-\mu(t,-Y)}{4Y},\qquad
 E_H(t,v)=\frac{\mu(t,Y)+\mu(t,-Y)}{2Y^2}.
\end{equation*}
Both quotients extend across $Y=0$, the second because
$\mu(t,0)=0$. Their power series in $v$ converge for
$|v|<H^{2b_1}$ and are real on the real axis. All fixed
derivatives have polynomial bounds on $|v|\le H^{2b_1}/2$.
By \eqref{eq:minimal}, $m_H=O(H^{2P_*})+\Fl$ and
$m_H'=O(H^{P_*})+\Fl$. Thus $v=-m_H(t)$ lies in this smaller
disk for sufficiently large $P_*$. Since $D_H(0,0)=1+\Fl$,
the derivative bounds give, after increasing $P_*$,
\begin{equation*}
 \tag{\theequation b}\label{eq:scale}
           s_H(t)=D_H(t,-m_H(t))^{-2}=1+o(1).
\end{equation*}
For $m_H<0$, the two roots $Y=\pm\sqrt{-m_H}$ give
\[
    \mu_+-\mu_-=4\sqrt{-m_H}\,D_H(t,-m_H)
                   =4\sqrt{-\widetilde m_H}.
\]
The definition \eqref{eq:scale} remains smooth where there
are no real roots. In differentiating $m_H/s_H$ twice, the
terms containing $m_H$ or $m_H'$ are $o(1)$ since the
derivative bounds are fixed before the last increase of $P_*$.
Thus \eqref{eq:minimal} gives the curvature in \eqref{eq:observed}.
As $\widetilde m_H'(0)$ is flat, strict concavity gives a unique
interior maximum. On disjoint graphs the positive separation
has its minimum there.
\end{proof}

Figure~\ref{fig:scalar} uses one further change of amplitude.
If two zeros $t_-\le t_+$ of $\widetilde m_H$ are specified, counting a
double zero twice, then
\begin{equation}\label{eq:divided}
       \widetilde m_H(t)=-a_H(t)(t-t_-)(t-t_+),\qquad
              a_H(t)=\tfrac14\lambda'(0)^2+o(1).
\end{equation}
Indeed $-a_H$ is the second divided difference of $\widetilde m_H$ at the
three arguments. It is smooth through coincidences by two
applications of the fundamental theorem of calculus, and lies
between the extreme values of $\widetilde m_H''/2$. Thus the
change $X=Y/\sqrt{s_H a_H}$ in \eqref{eq:minimal} preserves $t$
and the sign of the amplitude. We will prescribe the zeros themselves in
Section~\ref{sec:control}.

\begin{figure}
\centering
\begin{tikzpicture}[x=1.09cm,y=1.09cm,font=\small,
  lower/.style={draw=rust,line width=1.15pt,dash pattern=on 3.4pt off 1.7pt},
  upper/.style={draw=sea,line width=1.15pt},
  axis/.style={draw=slate!65,line width=.45pt,-{Stealth[length=4pt]}}]
 \foreach \shift/\sign in {0/{-1/4},4.12/0,8.24/{1/4}} {
  \begin{scope}[shift={(\shift,0)}]
   \draw[axis] (-1.64,0)--(1.72,0) node[right,black] {$\tau$};
   \draw[axis] (0,-1.58)--(0,1.7) node[above,black] {$X/\delta_j$};
   \node at (0,-1.94) {$\eta_j=\sign$};
  \end{scope}
 }
 \draw[upper,domain=-1.4:1.4,samples=61] plot (\x,{sqrt(\x*\x+0.25)});
 \draw[lower,domain=-1.4:1.4,samples=61] plot (\x,{-sqrt(\x*\x+0.25)});
 \begin{scope}[shift={(4.12,0)}]
  \draw[upper] (-1.4,1.4)--(0,0)--(1.4,1.4);
  \draw[lower] (-1.4,-1.4)--(0,0)--(1.4,-1.4);
  \fill (0,0) circle[radius=2pt];
 \end{scope}
 \begin{scope}[shift={(8.24,0)}]
  \foreach \side in {-1,1} {
   \draw[upper,domain=0:1.31,samples=42] plot ({\side*sqrt(\x*\x+0.25)},\x);
   \draw[lower,domain=0:1.31,samples=42] plot ({\side*sqrt(\x*\x+0.25)},-\x);
   \fill ({\side*0.5},0) circle[radius=2pt];
  }
  \node[fill=white,inner sep=1.5pt] at (0,0.5) {gap};
 \end{scope}
\end{tikzpicture}
\caption{Exact curves in \eqref{eq:exact} for $\tau=t/\delta_j-c_j$.
Solid and dashed arcs have indices $n_j$ and $n_j+1$.
Dots have nullity one.}\label{fig:scalar}
\end{figure}



\section{Prescribing the zeros with one smooth mean}
\label{sec:control}
The minimum in \eqref{eq:minimal} has two small initial data,
its value and its first derivative. We control them separately
by changing the mean on one side of the interface. The first
perturbation uses the oscillations of the isolated mode itself.
The second varies slowly along the interface. It changes the
derivative through the solution of the complementary equation.
Neither requires a symmetry of the domain.

\subsection{A spectral criterion}
Fix the data $p^\circ,q$ in \eqref{eq:geometry} and a nonempty
choice $D$. Let $P^\circ$ be the corresponding reference operator.
For fixed $L,\gamma>0$ assume that along a sequence $H\downarrow0$
there is a simple level with a real unit eigenvector $\Psi_H$ such
that, at $h=H$,
\begin{equation}\label{eq:hyp}
 \lambda^\circ=\Fl,\qquad
 |\lambda_i(P^\circ)|\ge 2H^L\quad(\lambda_i\ne\lambda^\circ),
 \qquad \int_\Omega\Psi_H^3\dif x\ge 2H^\gamma .
\end{equation}
We have chosen its sign. By Proposition~\ref{prop:local} this
condition is independent of the extension of the jets of
$q,\Delta p^\circ$ from $D$, up to increasing the exponents.
Section~\ref{sec:shell} will verify it in every dimension $N\ge3$.

\begin{theorem}\label{th:control}
Under \eqref{eq:hyp}, in any $C^\infty$ neighborhood of $p^\circ$
there is a continuous injection of $\prod_{j\ge1}[-1,1]^2$
with the following properties. Each image $p$ differs from
$p^\circ$ only at $0<r<r_1$ over $D$, where $r_1>0$ may be
arbitrarily small. The difference is flat along $\Sigma$.
On a common subsequence $H_j$ there are disjoint windows
$|\log(h/H_j)|\le H_j^{P_*}$ and positive $\delta_j=O(H_j^K)$
for every $K>0$, all independent of the prescription.
For some fixed $B,M$ the solution set for $D$ in
$\Sclass_h(B,M,0)$ is exactly \eqref{eq:exact} in the sense
of Theorem~\ref{th:main}. The index and nullity at $X$ are
\[
       n_j+\one_{\{X<0\}},\qquad \one_{\{X=0\}},\qquad
       n_j=\#\{i:\la_i(P^\circ(H_j))<-H_j^L\}.
\]
For some $\mathfrak a\in[\min_D\alpha,\max_D\alpha]$ the
only level $\mu$ of $\mathcal L_u/h$ in
$(-H_j^L/3,H_j^L/3)$ satisfies
\begin{equation}\label{eq:physical}
               \mu=(2\mathfrak a+o(1))X
\end{equation}
uniformly throughout these solution sets. For fixed $t$, $X$
is affine in $\mu$ on the solutions. For $\eta_j<0$ the difference $\mu_+-\mu_-$ of these levels at the two roots
has its unique minimum at $t=c_j\delta_j$, of value
$4\mathfrak a\delta_j\sqrt{-\eta_j}$.
\end{theorem}

\subsection{Two perturbations in each annulus}
By Lemma~\ref{lem:speed} we can first pass to a subsequence with
$\tfrac12\ip{\Psi_H}{(\D P^\circ)\Psi_H}\to\mathfrak a$ in the
stated interval. Write $V=V_-$, $A=A_-$, and choose nonnegative
smooth $\chi_1,\chi_2$ with disjoint compact supports in $(0,\infty)$
such that
\begin{equation}\label{eq:controls}
 d_0=-2\int_\R V\chi_1\phi^2>0,\qquad
 J_2=\int_\R\phi^2 A^{-1}\chi_2''\ne0 .
\end{equation}
Indeed $(A^{-1}\phi^2)''$ cannot vanish identically on the
positive half-line, by evenness, decay and the equation.
Choose $\chi_2$ by integration by parts twice, and then $\chi_1$
closer to zero where $V<0$. Both tests will use the variable
$\kappa^{1/3}r/H$.

\begin{construction}\label{con:pulses}
Let $D_0=N+L+5$. Select centers $H_j$ successively from this
subsequence for integers $j$ starting sufficiently far out.
With $\zeta_j=\kappa(y)^{1/3}r/H_j$ over $D$, set
\begin{equation}\label{eq:pulses}
 \begin{aligned}
 e_j&=\kappa^{-2/3}\chi_1(\zeta_j)\Psi_{H_j},
   &f_j&=\chi_2(\zeta_j),\\
 S_j&=H_j^{j+N+D_0},&\nu_j&=S_jH_j^{-D_0},\\
 p_j&=H_j(S_j\sigma_j e_j+\nu_j\tau_j f_j),
   &p&=p^\circ+\sum_j p_j .
 \end{aligned}
\end{equation}
Extend $e_j,f_j$ by zero. Choose constants $0<a_1<a_2$ so that
these functions are supported in $A_j=\{a_1H_j\le r\le a_2H_j\}$
over $D$. Take $H_{j+1}<H_j^2$, $a_2H_{j+1}<a_1H_j$ and
$a_2H_j<r_1$. Further smallness conditions are given in
Lemma~\ref{lem:freeze}. The controls $(\sigma_j,\tau_j)$ range
independently over $[-1,1]^2$.
\end{construction}

By \eqref{eq:inverse} for the unit eigenfunction and interior
estimates on $H_j$-balls, the bounds for each fixed $l$ are
\begin{equation}\label{eq:pulsebounds}
   \|e_j\|_{C^l}\le C_l H_j^{-l-N/2},\qquad
   \|f_j\|_{C^l}\le C_l H_j^{-l}.
\end{equation}
The series converges in every $C^l$ uniformly on the control
cube. It depends continuously on the controls in the product
topology and changes no jets along $r=0$. Its tails lie in any
given neighborhood of zero in $C^\infty$, uniformly on the cube.
Figure~\ref{fig:annuli} shows the construction for a sphere.

\begin{figure}
\centering
\begin{tikzpicture}[font=\small, line cap=round, line join=round,
             dep/.style={line width=.65pt,-{Stealth[length=5pt]}}]
 \fill[even odd rule,slate!11] (0,0) circle (1.65) (0,0) circle (0.825);
 \fill[even odd rule,sea!70] (0,0) circle (2.14) (0,0) circle (1.99);
 \fill[even odd rule,sea!70] (0,0) circle (1.81) (0,0) circle (1.75);
 \draw[line width=.75pt] (0,0) circle (2.475) (0,0) circle (0.825);
 \draw[draw=rust,line width=1pt,densely dashed] (0,0) circle (1.65);
 \node at (0,1.21) {$p=p^\circ$};
 \node at (0,0) {$|x|<\frac12$};
 \draw[dep] (-2.55,1.82) node[left] {$\Sigma$} -- (147:1.65);
 \draw[dep] (-2.65,-1.44) node[left] {$A_{j+1}$} -- (210:1.78);
 \draw[dep] (2.53,1.83) node[right] {$A_j$} -- (32:2.065);
 \begin{scope}[shift={(6.45,0)}]
  \draw[dep] (-2.5,1.01)--(2.53,1.01) node[right] {$r/H_j$};
  \fill[sea!45] (-1.74,0.89) rectangle (1.68,1.13);
  \draw (-1.74,.84)--(-1.74,1.18) node[above] {$a_1$};
  \draw (1.68,.84)--(1.68,1.18) node[above] {$a_2$};
  \node at (0,1.88) {Changes to $p$ in $A_j$};
  \draw[dep] (-.9,.86)--(-1.19,.28);
  \draw[dep] (.9,.86)--(1.19,.28);
  \node[align=center] at (-1.38,-.15) {Oscillatory\\$e_j$};
  \node[align=center] at (1.38,-.15) {Radial\\$f_j$};
  \draw[dep] (-1.38,-.65)--(-1.38,-1.27);
  \draw[dep] (1.38,-.65)--(1.38,-1.27);
  \node at (-1.38,-1.61) {$m_{H_j}(0)$};
  \node at (1.38,-1.61) {$m_{H_j}'(0)$};
 \end{scope}
\end{tikzpicture}
\caption{A section through the shell and the leading effects of the
two perturbations in $A_j=\{a_1H_j\le r\le a_2 H_j\}$.
Widths and spacings are schematic.}\label{fig:annuli}
\end{figure}


We need estimates that persist when all the controls vary at
once. A subscript $\square$ on a bound includes the same bound
for one derivative in every control direction of sup norm at
most one, with one constant for all directions. We can use
the doubled cube to take derivatives at faces. These are ordinary
directional derivatives of smooth series and their compositions
with smooth maps. The series in \eqref{eq:pulses} defines an
affine continuous map from the sup norm to each $C^l$ by
\eqref{eq:pulsebounds}.

\subsection{A linear operator determined by the earlier perturbations}
At scale $H=H_j$ write $t=\log(h/H)$ and
$p_{<j}=p^\circ+\sum_{i<j}p_i$. We build the centered
approximation $v_j$ and its operator $P_j$ using $p_{<j}$ alone.
For the equation with mean $p$ we use the approximation
$p+v_j$, which depends on all controls. Its residual contains
the current perturbation explicitly. We must estimate the
remaining terms relative to $S_j$, itself smaller than every
power of $H_j$.

\begin{lemma}\label{lem:freeze}
The centers in Construction~\ref{con:pulses} can be chosen with
the following properties. On $H_j/2\le h\le2H_j$, with $H=H_j$,
there is a reference $p+v_j$ satisfying the estimates of
Proposition~\ref{prop:reference}, with
\begin{equation}\label{eq:vj}
   v_j=\app(p_{<j})-p_{<j},\qquad
       P_j=-h^2\Delta+Z_j,\quad Z_j=2v_j/h .
\end{equation}
Its divided residual is
\begin{equation}\label{eq:Rj}
 R_j=R_{<j}-h\Delta\sum_{i\ge j}p_i,\qquad
       R_{<j}=h^{-2}\F_h^{\,p_{<j}}(p_{<j}+v_j),
\end{equation}
where the superscript specifies the mean. With any fixed number
of logarithmic and spatial derivatives, for all large $j$,
\begin{equation}\label{eq:tails}
        R_{<j},\quad h\Delta\sum_{i>j}p_i
                           =O_\square(H^{3j}).
\end{equation}
At $t=0$, $P_j$ has one eigenvalue
$\lambda(0)=O_\square(H^{3j})$ and the others have modulus
at least $H^L$, with $n_j$ negative among them.
Its real unit eigenvector can be chosen so that
$\|\psi(0)-\Psi_H\|_2\le H^{3j}$ and
$M_{3,j}=M_3(0)=\int\psi(0)^3\ge H^\gamma$.
On $|t|\le H^{P_0}$, with $P_0$ sufficiently large as in
Lemma~\ref{lem:chart}, the level remains simple with gap at
least $H^L/2$. The control derivatives of $\psi,\lambda$
are flat in every fixed spatial norm. This holds also after fixed $t$ derivatives on
$|t|\le H^{P_0}/2$.
\end{lemma}

\begin{proof}
We distinguish estimates imposed at a finite stage from bounds
that are uniform on the final cube.

\sect{Inductive choices}
At stage $j$ the earlier scales have been fixed. The earlier
means range over a compact finite-dimensional family.
In \eqref{eq:vj} we use a summation from
Proposition~\ref{prop:reference} for this family, with cutoffs
independent of the controls but possibly depending on $j$.
Take $H$ small enough that on the whole indicated interval
$|R_{<j}|\le H^{3j}$ through $j$ ordinary spatial and logarithmic
derivatives, including a control derivative. Also impose
\begin{equation}\label{eq:finiteuniform}
        |\app(p_{<j})-u^{[I]}(p_{<j})|\le h^I
                        \qquad (1\le I\le j)
\end{equation}
through $I$ scaled derivatives as in \eqref{eq:truncation},
including logarithmic derivatives, with one control derivative.
These finitely many conditions follow from the summation proof
since $(3I+2)/2>I$.

By Proposition~\ref{prop:local} and \eqref{eq:hyp}, at $h=H$
the asserted spectral estimates, including the eigenvector and
moment estimates, hold for sufficiently small $H$ at this stage.
Indeed the two means have the same jets along the entire interface,
and one can apply flatness with $j$ fixed. Control derivatives
of $Z_j$ vanish on $|r|\le\sqrt h$ by \eqref{eq:finite}, since
only the common inner coefficients enter. Elsewhere they have
polynomial bounds. By the weighted test of
Proposition~\ref{prop:local} the derivative paired with the
unit eigenfunction is therefore flat, so we can also require
the bound $H^{3j}$ for the eigenvalue derivative.

Finally for every earlier $i<j$ require
$\|p_j\|_{C^{i+2}}\le 2^{-j}H_i^{3i}$, including a control
derivative. The powers available in \eqref{eq:pulsebounds} are
$j+N/2+D_0-1-i$ and $j+N-1-i$, both positive. This completes
the induction and proves \eqref{eq:tails}. Formula \eqref{eq:Rj}
is exact by \eqref{eq:mean} and the common boundary data.

\sect{Uniformity on the resulting cube}
All partial means and their variations now range over compact
smooth families by \eqref{eq:pulsebounds}. For every fixed $I$
and all large $j$,
\[
 u^{[I]}(p)-p=u^{[I]}(p_{<j})-p_{<j}
                   \qquad (H_j/2\le h\le2H_j).
\]
Indeed the new annuli lie in $|r|<\sqrt h$, and all inner
coefficients are unchanged. Thus \eqref{eq:finiteuniform} with
arbitrarily large fixed $I$ gives the estimates of
Proposition~\ref{prop:reference} for $p+v_j$ uniformly in $j$.
It also gives agreement to flat order with a summed reference
for the final cube, including fixed logarithmic and spatial
derivatives and a first variation. All fixed derivatives of $v_j$
have polynomial bounds with these variations.

We now restrict to $|t|\le H^{P_0}$. By the center estimates
and the resolvent argument of Lemma~\ref{lem:chart}, a common
$P_0$ suffices for all large $j$. Increasing $P_0$ if necessary,
we have $|\lambda(t)|\le H^L/4$ and all other levels have
modulus at least $3H^L/4$ on this window. Here the exponential
bound in Proposition~\ref{prop:local} gives
$(\dd_\square Z_j)\psi=\Fl$ in $L^2$ since $\dd_\square Z_j=0$
for $|r|\le\sqrt h$. The subscript on $\dd_\square$ denotes any
allowed control direction. Differentiating the eigenvalue
equation and the normalization, then using the gap on
$\psi^\perp$, gives flatness of $\dd_\square\lambda$ and
$\dd_\square\psi$ in $L^2$. Elliptic estimates on the tails
give the same conclusion for the differentiated forcing in fixed
spatial norms, and then for $\dd_\square\psi$ by the equation.

On $|t|\le H^{P_0}/2$ we may also take any fixed number $l$
of $t$ derivatives. Indeed the differentiated resolvent and
frame have polynomial bounds of all fixed orders by
Lemma~\ref{lem:chart}, including one control derivative.
The $l$th forward difference quotient with step $H^b$,
$b>P_0$, uses only points in $|t|\le H^{P_0}$ for small $H$.
Its size is at most $C_l H^{-bl}$ times a flat bound, and its
error as an approximation to the derivative is $O_l(H^{b-C_l})$.
Take $b$ sufficiently large for each desired accuracy.
\end{proof}

\subsection{Two independent responses}
Apply \eqref{eq:chart} and Theorem~\ref{th:scalar} to $p+v_j$.
By Lemma~\ref{lem:freeze} their constants and exponents can be
taken uniform for all large $j$. At $H=H_j$ the following
normalization separates the two controls.

\begin{proposition}\label{prop:response}
Uniformly on the control cube,
\begin{align}
    \frac{m_H(0)}{S_j M_{3,j}}&=d_0\sigma_j+o_\square(1),
                                     \label{eq:value}\\
    \frac{m_H'(0)}{\nu_j}&=-2\mathfrak a J_2\tau_j+o_\square(1).
                                     \label{eq:slope}
\end{align}
Moreover $m_H''(t)=-2\mathfrak a^2+o_\square(1)$ throughout
$|t|\le H^{P_*}$ for sufficiently large fixed $P_*>P_0$,
so this window lies in $|t|\le H^{P_0}/2$ for small $H$.
\end{proposition}

\begin{proof}
We compute the projections of the two forcings and then
differentiate the minimum, keeping the terms linear in the
small forcing.

\sect{Direct projection}
Let $T_1=-hH\Delta e_j$, $T_2=hH\Delta f_j$,
$Q=1-\psi\otimes\psi$ and $B_Q=(P_j|_{\Ran Q})^{-1}Q$.
By \eqref{eq:Rj}--\eqref{eq:tails},
\begin{equation}\label{eq:forcing}
  R_j=S_j T+O_\square(H^{3j}),\qquad
                T=\sigma_j T_1-H^{-D_0}\tau_j T_2 .
\end{equation}
At $t=0$ integration by parts gives
\begin{equation}\label{eq:fastresp}
  \ip{\psi}{T_1}=\ip{(\lambda-Z_j)\psi}{e_j}=d_0+o_\square(1).
\end{equation}
Indeed $\psi=\Psi_H+O_\square(H^\infty)$ in $L^2$. On the
support of $e_j$, $Z_j=2\kappa^{2/3}V(\zeta_j)+O(H)$
independently of the controls. For bounded $g$ of compact support,
the decomposition $\Psi_H=I f+O(H)$ in the proof of
Lemma~\ref{lem:speed} and \eqref{eq:dilate} give
\begin{equation}\label{eq:fiberaverage}
  \int_{\text{tube over }D}g(\zeta_j)\Psi_H^2\dif x
                     =\int_\R g(s)\phi(s)^2\dif s+O_g(H).
\end{equation}
The factor $\kappa^{-2/3}$ in $e_j$ cancels the slope factor,
giving \eqref{eq:fastresp}.

\sect{The slowly varying forcing}
At $t=0$ we have
\begin{equation}\label{eq:radresp}
 \ip{\psi}{T_2},\ \dd_t\ip{\psi}{T_2}=O_\square(H^\infty),
        \qquad \ip{\psi^2}{B_Q T_2}=J_2+o_\square(1).
\end{equation}
Fix an arbitrarily large $K$. On the isolated window
$|t|\le H^{P_0}$ of Lemma~\ref{lem:freeze} we construct $U$ supported in $|r|<\sqrt h$ over $D$ with
\begin{align*}
 (P_j-\lambda)U&=T_2+O_\square(H^K),\\
 U&=(A_y-\lambda)^{-1}
   \big[e^t\kappa^{2/3}\chi_2''(e^t\kappa^{1/3}s)\big]+O_\square(H)
\end{align*}
in sup norm, cutting off the leading term as well.
In fact the expression in brackets is $hH\dd_r^2 f_j$.
The terms from $H_r\dd_r$ and $\Delta_{g_r}$ are of orders $h$
and $h^2$ on this support. At fixed $s$ expand $P_j-\lambda$
by \eqref{eq:jets}, keeping $\lambda$ as a small parameter.
The leading operator is $A_y-\lambda$, and each correction
requires the same inverse on rapidly decreasing data.
Lemma~\ref{lem:normalinverse} gives bounds with fixed derivatives
and all polynomial weights. After sufficiently many terms,
cutting off between $\sqrt h/2$ and $\sqrt h$ costs $O_\square(H^K)$.
The same construction with the finite expansion of $U$ as
forcing gives $(P_j-\lambda)U_1=U+O_\square(H^K)$.
Only $\lambda$ depends on the controls in the central strip.

Pairing both equations with $\psi$ bounds $\ip{\psi}{T_2}$
and $\ip{\psi}{U}$ to the chosen accuracy. The derivative at
zero follows by the difference quotient argument in
Lemma~\ref{lem:freeze} for the first pairing, which is independent
of the order of truncation. At zero the eigenvalue is flat.
Applying \eqref{eq:inverse} to the equation for $U$ gives
$B_Q T_2=U+o_\square(1)$ uniformly. Indeed, increasing $K$
absorbs the polynomial costs of the inverse and its derivative
and of removing the projection of $U$. In \eqref{eq:dilate}
the leading term of $U$ at zero becomes
$(A^{-1}\chi_2'')(\zeta_j)$ up to a flat error from $\lambda$.
Thus \eqref{eq:fiberaverage}, extended to rapidly decreasing
$g$ by truncation, gives the second assertion of
\eqref{eq:radresp}.

\sect{Size of the terms from the oscillatory forcing}
We have $\|T_1\|_2=O(1)$ by the eigenfunction equation and
$H\|\nabla\Psi_H\|_2=O(1)$. Also
$\|T_1\|_\infty=O(H^{-N/2})$ by \eqref{eq:pulsebounds},
and $\dd_t T_1=T_1$. At $t=0$,
\begin{equation}\label{eq:cost}
 \|\psi'\|_2=O(H^{-L-1}),\qquad
 |M_3'|=O(H^{-N/2-L-1}),\qquad
 \|B_Q T_1\|_\infty=O(H^{-N-L}).
\end{equation}
For the first bound use $\|(\dd_tP_j)\psi\|_2=O(H^{-1})$
from \eqref{eq:weight} and the eigenvalue equation, then the
complementary gap. The next two follow by \eqref{eq:inverse}.
These bounds allow one control derivative. For the last bound
this requires care, since differentiation of a small denominator
can cost extra powers. The solution $Y=B_Q T_1$ has an
exponentially weighted $L^2$ bound with a polynomial prefactor,
by the weighted test in Proposition~\ref{prop:local} applied with
right side $T_1-\psi\ip{\psi}{T_1}$. Indeed on a fixed central
strip one uses the unweighted polynomial bound and beyond it
absorbs the weighted solution by the growing potential.
Consequently $(\dd_\square Z_j)Y$ is flat in $L^2$ and sup norm
by tail elliptic estimates. Differentiating $P_jY=QT_1$ and
$\ip{\psi}{Y}=0$ and applying the gap and \eqref{eq:inverse}
proves flatness of $\dd_\square Y$.

\sect{The minimum}
In the next calculation $\mathcal E$ denotes
$O_\square(H^{2j-C})$, with a fixed $C$ that may increase.
At $x=t=0$ we have
\begin{equation}\label{eq:expansion}
 \begin{aligned}
 z_\perp&=-S_j B_Q T+\mathcal E,&
 G&=S_j\ip{\psi}{T}+\mathcal E,\\
 G_x&=-2 S_j\ip{\psi^2}{B_Q T}+\mathcal E,&
 x_c(0)&=S_j\ip{\psi^2}{B_Q T}/M_{3,j}+\mathcal E .
 \end{aligned}
\end{equation}
Indeed at $x=0$, $z_\perp,\dd_x z_\perp=O_\square(H^{j-C})$ also with fixed
$t$ derivatives by \eqref{eq:chart}, \eqref{eq:forcing} and
differentiation of the contraction. For example the inverse
of the linearized contraction has norm at most two, and all
differentiated inhomogeneous terms have either a derivative
of $R_j$ or a factor already of this size. Thus products of
two small factors are in $\mathcal E$. The first line of
\eqref{eq:expansion} holds also with one $t$ derivative.
For $G_x$ use $\lambda(0)=O_\square(H^{3j})$.
For $x_c$ use $G_x(t,x_c)=0$,
$G_{xx}(0,0)=2M_{3,j}+O_\square(H^{j-C})$ and $M_{3,j}\ge H^\gamma$.
In detail, convexity gives $|x_c(0)|\le |G_x(0,0)|/M_{3,j}$.
Implicit differentiation gives $\dd_\square x_c(0)=O(H^{j-C})$
with a possibly larger $C$, so Taylor's quadratic remainder in $G_x$
is included in $\mathcal E$.

Substitution into \eqref{eq:curvature}, using
$G_{tx}(0,0)=\lambda'(0)+O_\square(H^{j-C})$, gives
\begin{equation}\label{eq:minimumresponse}
 \begin{aligned}
 m_H(0)&=S_j M_{3,j}\ip{\psi}{T}+\mathcal E,\\
 m_H'(0)&=S_j\left[
    \dd_t\big(M_3\ip{\psi}{T}\big)
             +\lambda'\ip{\psi^2}{B_Q T}\right]_{t=0}+\mathcal E .
 \end{aligned}
\end{equation}
In particular the second term in the bracket comes from evaluating
$F_t$ at the shifted minimizer, even though $F_x$ vanishes there.
The isometry $I$ in \eqref{eq:speed} is common to $P_j$ and
$P^\circ$ at $h=H$. By Lemma~\ref{lem:freeze},
\[
       I^*\psi(0)-I^*\Psi_H=O_\square(H^\infty)
                       \quad\text{in }L^2(D).
\]
Using these two functions as $f$ in \eqref{eq:speed} and the
choice of subsequence gives $\lambda'(0)=2\mathfrak a+o(1)$.
The mixed derivative $\dd_\square\lambda'(0)$ is flat by
Lemma~\ref{lem:freeze} itself, so the error is $o_\square(1)$.
The $T_1$ terms in the
bracket are $O_\square(H^{-N-L-1})$ by \eqref{eq:cost} and
$|M_3|\le\|\psi\|_\infty$.
Using $D_0=N+L+5$ and \eqref{eq:fastresp}--\eqref{eq:radresp}
proves \eqref{eq:value}--\eqref{eq:slope}. The errors
$\mathcal E$ stay negligible after both divisions and one
control derivative, since division costs at most $H^{-j-C'}$
for a fixed $C'$.

Finally, the argument of \eqref{eq:curvature} can be differentiated
in the controls. All derivatives in \eqref{eq:scalar} have
polynomial bounds, and the derivatives of the $\epsilon_i$ are flat by
\eqref{eq:forcing}. From $G_x(t,x_c)=0$,
$\dd_\square x_c=O(H^{-C}|\lambda|)+\Fl$ by the lower bound
on $G_{xx}$, \eqref{eq:rootsize} and flatness of
$\dd_\square\lambda$. Thus all error terms in \eqref{eq:curvature}
and their first variations tend to zero after increasing $P_*$.
This proves the assertion about $m_H''$.
\end{proof}

\subsection{Interpolation at two possibly coincident parameters}
We can now specify gaps of arbitrarily small width in the allowed
range. Controlling two values with separate absolute errors would
lose precision as the points approach. We use their average and
their first divided difference. When there are two disjoint
graphs we prescribe the location and value of the minimum
separation of the two true levels by \eqref{eq:observed}.

\begin{proof}[Proof of Theorem~\ref{th:control}]
Choose $\theta=0$, then $M,B$ and a window exponent $P_*$
as in Theorem~\ref{th:scalar}, Lemma~\ref{lem:separation}
and Proposition~\ref{prop:response}.
Set
\begin{equation}\label{eq:deltaj}
          \delta_j=\epsilon_* \nu_j,\qquad
          0<\epsilon_*<|J_2|/(4\mathfrak a).
\end{equation}
For the $j$th prescription put $t_0=c_j\delta_j$ and
$\omega=\delta_j\sqrt{\max(\eta_j,0)}$. Both $t_0\pm\omega$
are in the interior of the window for large $j$.
For $H=H_j$ let $s_H$ be given by Lemma~\ref{lem:separation}
and set $L_j=\mathfrak a^2\delta_j^2\min(\eta_j,0)$. Define
two continuous functions of the controls and prescriptions by
\begin{equation}\label{eq:targets}
 \begin{aligned}
 \mathcal U_j&=\frac{(m_H(t_0+\omega)+m_H(t_0-\omega))/2
                   -L_j s_H(t_0)}{S_j M_{3,j}},\\
 \mathcal V_j&=\frac1{\nu_j}\left[
    \tfrac12\int_{-1}^1 m_H'(t_0+s\omega)\dif s-L_j s_H'(t_0)\right].
 \end{aligned}
\end{equation}
For $\omega>0$, $\mathcal V_j$ is the first divided difference
divided by $\nu_j$. For $\omega=0$ the two equations
$\mathcal U_j=\mathcal V_j=0$ are equivalent to
$\widetilde m_H(t_0)=L_j$ and $\widetilde m_H'(t_0)=0$,
where $\widetilde m_H=m_H/s_H$.

\sect{Solving simultaneously}
Uniformly for all prescriptions, Proposition~\ref{prop:response}
gives
\begin{equation}\label{eq:twoeq}
  \mathcal U_j=d_0\sigma_j+o_\square(1),\qquad
  \mathcal V_j=-2\mathfrak a J_2\tau_j
                 -2\mathfrak a^2\epsilon_* c_j+o_\square(1).
\end{equation}
Indeed $s_H,s_H'$ and their first variations have polynomial
bounds by Lemmas~\ref{lem:freeze} and~\ref{lem:separation}.
Since $|t_0|+\omega=O(\nu_j)$ and $m_H'(0)=O_\square(\nu_j)$,
the numerator of $\mathcal U_j$ differs from $m_H(0)$ by
$O_\square(H^{-C}\nu_j^2)$. After division this error still tends
to zero, even with one control derivative, since
\[
       \frac{\nu_j^2}{S_j M_{3,j}}
               \le H_j^{j+N-D_0-\gamma}
\]
and differentiating $1/M_{3,j}$ costs at most a fixed power.
For $\mathcal V_j$ integrate $m_H''=-2\mathfrak a^2+o_\square(1)$
from zero, using the mean of $t_0+s\omega$, which is $t_0$.
The extra term $L_j s_H'(t_0)/\nu_j$ is
$O_\square(H^{-C}\nu_j)=o_\square(1)$. Thus we never divide
by the distance between two prescribed points to estimate an error.

Discard a finite initial segment, fix its controls at zero and
allow all prescriptions on the remaining sequence. We reindex
this sequence at the end so that powers involving $j$ still use
the original integer. On the remaining cube take the map
\begin{equation}\label{eq:contraction}
   (\sigma_j,\tau_j)_j\longmapsto
       \left(\sigma_j-\mathcal U_j/d_0,\
                 \tau_j+\mathcal V_j/(2\mathfrak a J_2)\right)_j .
\end{equation}
By \eqref{eq:deltaj}--\eqref{eq:twoeq}, after discarding enough
terms its values have sup norm below $1/2$ and it has Lipschitz
constant below $1/2$ in that norm. For the latter assertion,
integrate each directional derivative along the segment between
two controls and use the uniform bounds of \eqref{eq:twoeq}.
The cube is complete in the sup metric, so there is a unique
fixed point. It solves all the exact equations
$\mathcal U_j=\mathcal V_j=0$ simultaneously.

The fixed point depends continuously on the prescription in
the product topology. Indeed, along converging prescriptions every
sequence of fixed points has a coordinatewise convergent subsequence
by compactness. For fixed $j$ the earlier controls enter through
finitely many smooth operations with an isolated spectral
projection, and the later controls through a series continuous
in every smooth norm by \eqref{eq:pulsebounds}. Thus each equation
passes to the limit, also at $\omega=0$. Uniqueness identifies every
subsequential limit. This proves continuity for $p$.
The discarded segment may be chosen to place the whole family
in the given neighborhood by \eqref{eq:pulsebounds}.

\sect{The exact curves and the small eigenvalue}
When $\eta_j\ge0$ the prescribed zeros are $t_0\pm\omega$, with
a double zero at $t_0$ if $\omega=0$. Formula \eqref{eq:divided}
gives
\begin{equation}\label{eq:factor}
 -\widetilde m_H(t)=a_H(t)((t-t_0)^2-\eta_j\delta_j^2),\qquad
          a_H(t)=\mathfrak a^2+o(1)>0 .
\end{equation}
For $\eta_j<0$, \eqref{eq:targets} gives $\widetilde m_H'(t_0)=0$ and
$\widetilde m_H(t_0)=\mathfrak a^2\eta_j\delta_j^2$.
The quotient defining $a_H$ is smooth and positive by strict
concavity. Its difference from $\mathfrak a^2$ is bounded by
\[
 \frac{(t-t_0)^2}{(t-t_0)^2+|\eta_j|\delta_j^2}
            \sup_{|t|\le H^{P_*}}|\widetilde m_H''(t)/2+\mathfrak a^2|,
\]
by Taylor's formula. Thus \eqref{eq:factor} holds uniformly in
all cases by \eqref{eq:observed}. Taking $X=Y/\sqrt{s_H(t)a_H(t)}$ gives \eqref{eq:exact}
without changing $t$. Theorem~\ref{th:scalar} and
Lemma~\ref{lem:freeze} give the count and exact indices, and
\eqref{eq:truelevel} proves \eqref{eq:physical}.

For the spectral coordinate use \eqref{eq:parts} on
$|Y^2|<H^{2b_1}$. There
\[
           \mu(t,Y)=Y^2 E_H(t,Y^2)+2Y D_H(t,Y^2).
\]
The argument $-m_H(t)$ lies in the disk $|Y^2|\le H^{2b_1}/2$,
even inside a gap. Put $\bar\mu_H(t)=-m_H(t)E_H(t,-m_H(t))$.
On the roots $Y^2=-m_H(t)$ and
$D_H(t,-m_H(t))=1/\sqrt{s_H(t)}$ by \eqref{eq:scale} and
positivity near $(0,0)$. Thus
\begin{equation}\label{eq:eigencoordinate}
        \mu=\bar\mu_H(t)+2\sqrt{a_H(t)}\,X,\qquad
        (\mu-\bar\mu_H(t))^2
          =4a_H(t)\big((t-t_0)^2-\eta_j\delta_j^2\big).
\end{equation}
Conversely each real root in $\mu$ gives exactly one $X$.
The shift $\bar\mu_H$ is smooth through the ends of a gap.
For $\eta_j<0$, \eqref{eq:observed} gives the unique minimum
of the level separation, with the stated value at $t_0$.
Thus the prescription can be recovered entirely from the
solutions and their spectra. Two folds give their midpoint and
squared half-distance in $t$, and a crossing gives $t_0$ and
$\eta_j=0$. On two disjoint graphs the minimizing parameter and
minimum separation give $c_j$ and $\eta_j$. This proves injectivity.
\end{proof}

At a crossing $m_H$ has a double zero, so
$\bar\mu_H'(t_0)=0$. The two slopes in \eqref{eq:eigencoordinate}
are therefore $\pm2\sqrt{a_H(t_0)}$. At either fold
$t_\pm=t_0\pm\omega$, $\omega=\delta_j\sqrt{\eta_j}>0$, one has
$\mu=\bar\mu_H=0$. The derivative in $t$ of the right side of
the second equation in \eqref{eq:eigencoordinate} is
$\pm8a_H(t_\pm)\omega\ne0$ there. Thus $t$ is smooth in $\mu$,
with $dt/d\mu=0$ and
\[
             \omega\frac{d^2 t}{d\mu^2}
                         =\pm\frac{1}{4a_H(t_\pm)} .
\]
By \eqref{eq:factor} these formulas give the assertions in the
introduction when $\mathfrak a=a_*$. The estimates are uniform
as $\omega$ decreases to zero.

We next distinguish the range of exclusion from the range of
exact counting when the class constants vary.

\begin{corollary}\label{cor:inner}
For the family of Theorem~\ref{th:control}, fix $M,\theta$ with
$(1-\theta)M$ sufficiently large. For every fixed $B$ the
prescribed gaps exclude the label $D$ for all sufficiently large
$j$. On $|t|\le C\delta_j$, for each fixed $C>0$ and sufficiently
large $B$, the counts and indices for $D$ in
Theorem~\ref{th:control} hold in $\Sclass_h(B,M,\theta)$ for
all sufficiently large $j$. There, for each mean $p$, every such
solution satisfies $u-\app_D(p)=\fl$ in each fixed spatial norm.
At the same $h$, the low spectra of $\mathcal L_u/h$ at any two
of these solutions, even for different means in the family,
satisfy \eqref{eq:local}.
\end{corollary}

\begin{proof}
The amplitude interval and the threshold for containment in
the graph in Theorem~\ref{th:scalar} were chosen before $m_0$.
By Proposition~\ref{prop:auto} any member for these new constants
still lies in that rectangle for large $j$. This proves exclusion.
On $|t|\le C\delta_j$ the level $\lambda(t)$ is flat by bounded speed
and Lemma~\ref{lem:freeze}. Thus \eqref{eq:rootsize} and the
polynomial bounds of Lemma~\ref{lem:chart} give $w=\Fl$ in every
fixed spatial norm for every root. By Lemma~\ref{lem:freeze},
$p+v_j$ and $\app_D(p)$ agree to flat order in these norms.
Proposition~\ref{prop:auto} gives the converse inclusion for
large $B$, and
Proposition~\ref{prop:local} gives the spectral comparison.
\end{proof}


\section{Isolating one spherical harmonic}\label{sec:shell}
We verify \eqref{eq:hyp} and deduce Theorem~\ref{th:main}.
For the radial reference operator a whole space of spherical
harmonics passes through zero at once. By choosing one Taylor
coefficient of the mean we separate its lowest member. We then
estimate the cubic integral of this mode using a Gaussian moment.

Use \eqref{eq:shell}, $N=d+1\ge3$, $R=|x|=1+r$,
$\xi=x_N/R$ and $P_2(\xi)=((d+1)\xi^2-1)/d$.
In this section $V=V_-$, $A=A_-$ and $\phi$ is the ground state
in Section~\ref{sec:profiles}. Fix an even integer $k\ge6N+10$
such that
\begin{equation}\label{eq:moment}
                  I_k=2\int_\R\phi^2 A^{-1}(s^k)\dif s\ne0 .
\end{equation}
Such integers are unbounded. Indeed let $Y=A^{-1}\phi^2$.
It is even, and comparison with each exponential on the tails
gives decay faster than every exponential. By integration by
parts $I_k=2\int_\R Y s^k$. If all sufficiently high even
moments vanished, the entire bilateral Laplace transform of $Y$
would be a polynomial. It tends to zero on the imaginary axis
at infinity, contradicting $AY=\phi^2$ by Fourier uniqueness.
With $\chi_0=1$ near zero, smoothly supported in $|r|<1/4$, take
\begin{equation}\label{eq:p0}
       p_0=-\frac{\chi_0(r)r^{k+2}P_2(\xi)}
                       {I_k(k+1)(k+2)} .
\end{equation}
The sign will specify the index in \eqref{eq:nj}.

\subsection{Splitting the multiple level}
Use the lower choice with radial cutoffs in
Proposition~\ref{prop:reference}. Let $\Hil_\ell$ be the space of
spherical harmonics of degree $\ell$ on $\mathbb S^d$ and let
$Y_\ell$ be its real unit zonal harmonic about the north pole,
positive there. We use $\Lambda_\ell=\ell(\ell+d-1)$.

\begin{lemma}\label{lem:split}
For all sufficiently large $\ell$ the reference operator for $p_0$
has a simple eigenvalue zero at
$H_\ell=\sqrt{a_*}/\sqrt{\Lambda_\ell}+O(\ell^{-3})$,
with other levels at distance at least
$cH_\ell^{k+3}$. The negative count there is
$\sum_{i<\ell}\dim\Hil_i$. Its unit eigenfunction can be oriented
to agree in $L^2$ up to $O(H_\ell^k)$ with the lowest radial state
in degree $\ell$ for $p=0$, multiplied by $Y_\ell$.
\end{lemma}

\begin{proof}
We first localize the multiple level, then compute its splitting
as a compression of the multiplier $P_2$.

\sect{The radial operator}
Let $P_{\rm rad}$ correspond to $p=0$. On each copy of degree $\ell$
the comparison \eqref{eq:compare} applies separately by the same
form proof. The surface space has dimension one there, and
$\beta=0$ by \eqref{eq:first}. Thus near zero the first level
is
\begin{equation}\label{eq:radial}
        \lambda_{\ell}^{\rm rad}=-a_*+h^2\Lambda_\ell+O(h^2)
\end{equation}
and all higher radial levels are bounded away from zero on the
positive side. When $|\lambda_{\ell}^{\rm rad}|\le c_1 h$ with $c_1$ small,
the remaining degrees have distance at least $c h$ from zero
by \eqref{eq:radial} and the adjacent angular spacings.
The unit vectors in this space are
\begin{equation}\label{eq:radvec}
   h^{-1/2}R^{-d/2}\phi_{\ell,h}(r/h)\,Y(\cdot),
       \qquad Y\in\Hil_\ell,\quad \|Y\|_2=1 .
\end{equation}
Here $\phi_{\ell,h}>0$ has norm one in $ds$ on its interval.
It converges to $\phi$ in $L^2$ after zero extension, and smoothly
on compact subsets, when $h^2\Lambda_\ell\to a_*$ and
$\lambda_{\ell}^{\rm rad}\to0$. Indeed testing before the density change
with the eigenfunction times $e^{2b\br{s}}$ for fixed $b>0$
costs at most $b^2$ in the potential after completing the
gradient square. By \eqref{eq:weight} this gives uniform
exponentially weighted $L^2$ and first derivative estimates.
The ordinary differential equation gives local compactness,
and the limit solves $(A+a_*)\phi=0$ with the stated sign
and normalization. The same weighted test applies to every
bounded-energy eigenfunction of the perturbed operator.

\sect{Reduction to degree $\ell$}
Write $P=P_{\rm rad}+K$. Globally $\|K\|_\infty=O(h^2)$.
Indeed $\Delta p_0$ vanishes to order $k$ at zero. In
\eqref{eq:jets} the first difference occurs at $W_{k+1}$.
This gives the bound for $|r|\le\sqrt h$ from the remainder
after $W_k$. For $|r|\ge\sqrt h$ the first outer difference
after division by $h$ is $O(h^2|r|^{k-1})$ near zero.
For $i\ge2$ the individual outer terms there are bounded by
$C_i(h/|r|)^{3i-1}\le C_i h^{5/2}$.
In the overlap the same inner estimate holds through
$2\sqrt h$ for the inner sum of \eqref{eq:finite}.
Away from the interface the bound follows from \eqref{eq:outer}
and equality of the boundary data in the collar.

In the central strip $|r|\le\sqrt h$ we have more precisely
\begin{equation}\label{eq:splitjet}
 K=\sum_{i=k+1}^{2k+1}h^i K_i(s)P_2(\xi)
           +O(h^{2k+2}\br{s}^{2k+3}),\qquad
 K_{k+1}=-2A^{-1}s^k/I_k .
\end{equation}
The Laplacian of \eqref{eq:p0} starts with $-r^kP_2/I_k$,
and linear operations in the recursion preserve degree two.
Two changed coefficients first multiply at order $2k+2$.
Let $\Pi_\ell$ project onto \eqref{eq:radvec}. By the weighted
bounds and \eqref{eq:splitjet},
\begin{equation}\label{eq:compressed}
 \begin{aligned}
 \|K\Pi_\ell\|_{2\to2}&=O(h^{k+1}),\\
 \Pi_\ell K\Pi_\ell&=\zeta_{\ell,h}\Pi_\ell P_2\Pi_\ell
                                 +O(h^{2k+2}),\qquad
 \zeta_{\ell,h}=-h^{k+1}(1+o(1)).
 \end{aligned}
\end{equation}
For levels within $o(h)$ of $\lambda_{\ell}^{\rm rad}$ the complementary
inverse has norm $O(h^{-1})$. Its contribution after elimination
has norm $O(h^{2k+1})$ by the two off-diagonal factors in
\eqref{eq:compressed}. As in \eqref{eq:inertia}, comparison of
the negative counts at each test level, subtracting the fixed
complementary count, bounds every ordered shift by the
corresponding eigenvalue of the compression up to $O(h^{2k+1})$.

\sect{The angular calculation}
With $\omega=x'/|x'|$, separation in the first $d$ variables gives
a basis proportional to
\[
   (1-\xi^2)^{j/2} p_{\ell-j}(\xi)Y_j'(\omega),
        \qquad 0\le j\le\ell ,
\]
where $Y_j'$ ranges through degree $j$ harmonics on
$\mathbb S^{d-1}$. For fixed $j$ the monic polynomial of degree
$n=\ell-j$ satisfies
\[
 (1-\xi^2)p_n''-(2j+d)\xi p_n'+n(n+2j+d-1)p_n=0 .
\]
Descending coefficients determine it with parity $n$. The dimension
identity
$\dim\Hil_\ell=\binom{\ell+d}{d}-\binom{\ell+d-2}{d}$
follows by subtracting the polynomials divisible by $|x|^2$
in the harmonic decomposition. Summing the corresponding dimensions
on $\mathbb S^{d-1}$ verifies completeness. Orthogonality with
weight $(1-\xi^2)^{j+(d-2)/2}$ gives
$\xi p_n=p_{n+1}+a_{\ell,j}^2 p_{n-1}$. Comparing the coefficients
one step below the leading parity, using
$[\xi^{n-2}]p_n=-n(n-1)/(2(2\ell+d-3))$ for $n\ge2$, gives
\begin{equation}\label{eq:recurrence}
 a_{\ell,j}^2=
 \frac{(\ell-j)(\ell+j+d-2)}{(2\ell+d-1)(2\ell+d-3)}
\end{equation}
for large $\ell$, with the last term in the recurrence absent
for $n=0$. Applying the recurrence twice gives the eigenvalues
of the compression of $P_2$,
\[
             \frac{(d+1)(a_{\ell+1,j}^2+a_{\ell,j}^2)-1}{d}.
\]
The largest, at $j=0$, is simple. Each numerator in
\eqref{eq:recurrence} decreases from its value at zero by
$j(j+d-2)$, so the separation is at least $c\ell^{-2}$.
Since $\zeta_{\ell,h}<0$, the lowest perturbed member is simple
with gap at least $c h^{k+3}$, larger than the error $O(h^{2k+1})$.

This member changes sign between the two ends
$\lambda_{\ell}^{\rm rad}=\pm c_1h$ by \eqref{eq:compressed} and is strictly
increasing there by Lemma~\ref{lem:speed}. Such endpoints
exist by \eqref{eq:radial} and continuity. At the zero $H_\ell$,
\eqref{eq:radial} and \eqref{eq:compressed} give
$H_\ell^2\Lambda_\ell=a_*+O(H_\ell^2)$, proving the stated
estimate and eventual strict decrease in $\ell$. The count below
zero is the sum over smaller degrees, which telescopes to
\eqref{eq:nj} for $\ell=\ell_j$. To determine the eigenvector, let $Z_\ell$ be \eqref{eq:radvec}
with $Y=Y_\ell$ at $h=H_\ell$, and let $\psi$ be a real unit
vector at the simple zero. Its projection $\Pi_\ell\psi$ is
nonzero since the complementary block is invertible.
Project the compressed eigenvalue equation onto
$\Ran\Pi_\ell\cap Z_\ell^\perp$. The diagonal block there has
gap at least $c h^{k+3}$ from the lowest member, while the
error has norm $O(h^{2k+1})$. Hence
\[
 \|\Pi_\ell\psi-Z_\ell\ip{Z_\ell}{\psi}\|_2
         \le C h^{k-2}\|\Pi_\ell\psi\|_2 ,
              \qquad \ip{Z_\ell}{\psi}\ne0 .
\]
For $g\in O(d)$ acting on the first $d$ coordinates, invariance
of $P$ and simplicity give $g\psi=\pm\psi$. Since $gZ_\ell=Z_\ell$,
we have $\ip{Z_\ell}{g\psi}=\ip{Z_\ell}{\psi}\ne0$, so the sign
is positive even for reflections. Thus $\Pi_\ell\psi$ is zonal.
The complementary equation and \eqref{eq:compressed} give
$\|(1-\Pi_\ell)\psi\|_2=O(h^{-1}h^{k+1})$. After orientation
and normalization we obtain $\|\psi-Z_\ell\|_2=O(h^k)$.
\end{proof}

\subsection{A lower bound on the cubic integral}
The quadratic term of the reduced equation depends on a signed
integral of a highly oscillatory function. Even degrees suffice.
A quantitative lower bound is needed in every dimension $d\ge2$.

\begin{lemma}\label{lem:gaunt}
For large even $\ell$,
$\int_{\mathbb S^d}Y_\ell^3\dif\sigma\ge
 c\ell^{-d-3(d-1)/2}$. At $h=H_\ell$ the orientation of
Lemma~\ref{lem:split} then gives
$\int_\Omega\psi^3\dif x\ge 2 H_\ell^{3d}$.
\end{lemma}

\begin{proof}
For a real orthonormal basis $(Y_i)$ of $\Hil_\ell$ let
$K(x,y)=\sum_i Y_i(x)Y_i(y)$. By rotational invariance
$K(x,x)=c_\ell=\dim\Hil_\ell/|\mathbb S^d|$, and
$K(x,\cdot)/\sqrt{c_\ell}$ is the unit zonal harmonic centered
at $x$. Consequently
\begin{equation}\label{eq:gaunt}
 |\mathbb S^d|c_\ell^{3/2}\int_{\mathbb S^d}Y_\ell^3
   =\iint K(x,y)^3\dif\sigma(x)\dif\sigma(y)
   =\sum_{i,j,l}\left(\int_{\mathbb S^d}Y_iY_jY_l\right)^2 .
\end{equation}
Take unit vectors $v_1,v_2,v_3\in\R^d$ with pairwise inner
products $-1/2$ and let $L_i(x)=x_N+\mathrm i\,v_i\cdot x'$.
The functions $L_i^\ell$ belong to the complexified $\Hil_\ell$,
since each complex gradient has bilinear square zero, and
$|L_i|\le1$ on the sphere.
For a standard Gaussian vector $g\in\R^{d+1}$,
\[
  \mathbb E\exp\left(\sum_i z_i L_i(g)\right)
           =\exp\left(\tfrac32\sum_{i<j} z_i z_j\right).
\]
Write $\ell=2l$. To extract $\prod_i z_i^{2l}$ each pair must
occur $l$ times. Dividing the resulting moment by
$\mathbb E|g|^{6l}$, since the direction is independent of the
radius, gives
\begin{equation}\label{eq:gaussian}
 \frac1{|\mathbb S^d|}\int_{\mathbb S^d}\prod_{i=1}^3 L_i^{2l}
   =\frac{((2l)!)^3}{(l!)^3}\left(\frac34\right)^{3l}
        \frac{\Gamma((d+1)/2)}{\Gamma(3l+(d+1)/2)}
   \asymp l^{-d/2}
\end{equation}
by Stirling's formula. Cauchy--Schwarz applied to the tensor in
\eqref{eq:gaunt} and the three bounded $L^2$ norms gives a lower
bound $c\ell^{-d}$ for the sum of squares.
Since $c_\ell\asymp\ell^{d-1}$ this proves the angular estimate.

For \eqref{eq:radvec} with $Y=Y_\ell$, the radial factor in
the cubic integral is asymptotic to $h^{-1/2}\int\phi^3$
by the weighted bounds and convergence of $\phi_{\ell,h}$.
Both unit vectors compared in Lemma~\ref{lem:split} have sup norm
$O(h^{-N/2})$ by \eqref{eq:inverse}. The error in their cubic
integrals is at most $C h^{k-N/2}$ by Cauchy--Schwarz. Since
$h\asymp\ell^{-1}$ and $k\ge6N+10$, the claimed bound follows.
\end{proof}

\subsection{Realization with no orthogonal symmetry}
The perturbation that removes the remaining orthogonal symmetries
can be fixed in advance in a region disjoint from the annuli.

\begin{proof}[Proof of Theorem~\ref{th:main}]
Given a neighborhood of zero in $C^\infty$, we may assume it
contains a ball about zero for some fixed $C^l$ norm.
Choose the integer $k$ of \eqref{eq:moment} also larger than $l$.
By shrinking the support of $\chi_0$ by dilation we can make
$\|p_0\|_{C^l}$ as small as desired, since the power in
\eqref{eq:p0} is $k+2$.

Fix a smooth nonnegative $p_{\rm ext}$ supported in $1.3<R<1.4$,
with one disjoint round bump on each positive coordinate ray.
Take the bumps strictly decreasing from their respective centers
to the edges of their supports, with distinct maxima, and scale
their sum by a small positive factor. Thus
$p^\circ=p_0+p_{\rm ext}$ still belongs to the given neighborhood.
By Lemmas~\ref{lem:split} and~\ref{lem:gaunt} and
Proposition~\ref{prop:local}, condition \eqref{eq:hyp} holds at
the same $H_\ell$ for all large even $\ell$, with $L=k+4$ and
$\gamma=3d+1$. The fixed negative count off the simple level
is \eqref{eq:nj} and $\mathfrak a=a_*$.

Apply Theorem~\ref{th:control} with $r_1<1/5$ and the given
neighborhood, and denote the retained degrees by $\ell_j$.
It gives \eqref{eq:exact} with the required index, nullity
and small eigenvalue. The upper solution is strictly stable
and unique among upper members by Theorem~\ref{th:away} and
Proposition~\ref{prop:auto}. All estimates are uniform on
the compact family, so one common finite omission in the
construction suffices for these conclusions.

In $1.3<R<1.4$ every counted solution satisfies $u-p>0$ by
\eqref{eq:class}. An orthogonal symmetry of $u$ preserves $(u-p)^2$
by \eqref{eq:pde}, hence preserves $p_{\rm ext}$ there.
The distinct maxima fix the coordinate rays individually.
This proves triviality of the stabilizer for the solutions and
the data. A solution radial about another center would require
$q^2$ to be radial about that center in the outer collar where
$p=0$, contrary to the direction of its gradient.
\end{proof}

The sphere also gives examples without a spherical boundary,
even when the data outside its tube have been fixed in advance.

\begin{corollary}\label{cor:extensions}
Let $D$ be a unit sphere among the components in \eqref{eq:geometry}
with center taken as origin. Suppose $q-(|x|-1)$ and
$\Delta(p^\circ-p_0)$ are flat along $D$, with $p_0$ as in
\eqref{eq:p0} near $D$. The conclusions of
Theorem~\ref{th:control} hold with $\mathfrak a=a_*$ and the
index offset \eqref{eq:nj}, for this $D$ alone as lower choice.
They require no further conditions on the other components or
on the domain.
\end{corollary}

\begin{proof}
Lemmas~\ref{lem:split} and~\ref{lem:gaunt} verify \eqref{eq:hyp} in
the shell. Proposition~\ref{prop:local} transfers the gap, the
count and the cubic bound, since the eigenfunctions agree up to
sign and flat errors near $D$ and are flat elsewhere.
Lemma~\ref{lem:speed} gives $\mathfrak a=a_*$.
\end{proof}


\section{Gaps and separated branches for generic means}
\label{sec:generic}
A crossing can be placed exactly at a chosen center by
Theorem~\ref{th:main}. We now ask which diagrams occur without
that tuning, keeping the entire Taylor series fixed. We use the
general hypothesis \eqref{eq:hyp} so that the result applies also
to Corollary~\ref{cor:extensions}.

Fix $0<r_1<r_0$ and take the affine space
\begin{equation}\label{eq:affine}
 \mathcal A=p^\circ+
 \{a\in C^\infty(\overline\Omega):
        \operatorname{supp}a\subset\{0\le r\le r_1\text{ over }D\}\}
\end{equation}
with the smooth topology. This is a Baire space, as the translating
space is closed. Here and below \emph{generic} means on a set
containing a countable intersection of open dense sets. In
\eqref{eq:affine} only $p$ varies, and all its jets on $\Sigma$
are fixed.

\begin{theorem}\label{th:typical}
Suppose \eqref{eq:hyp} holds along a given sequence $H_i\downarrow0$.
There are fixed $M,B,P_*$ such that for generic $p\in\mathcal A$
the following assertions hold for the label $D$ in
$\Sclass_h(B,M,0)$. On every sufficiently late window
$|\log(h/H_i)|\le H_i^{P_*}$ there are either two disjoint
regular graphs or two ordinary folds enclosing a gap, with the
counts of Theorem~\ref{th:scalar}. There is no singular solution
of this label in the class at any sufficiently late $H_i$.
Infinitely many windows have two disjoint regular graphs, and
infinitely many have $H_i$ strictly inside a gap.
In particular we can take the full sequence of large even
degrees from Lemma~\ref{lem:split} for the shell of
Theorem~\ref{th:main}.
\end{theorem}

We record two tools for this proof and the later count of fold
parameters. The first explains why one can restrict variations
to any open ball on which the coefficient of a data variation
is nonzero.

\begin{lemma}\label{lem:continue}
If $-\Delta w+Vw=0$ in a connected domain with smooth coefficients
and $w$ vanishes on an open set, then $w$ vanishes everywhere.
\end{lemma}

\begin{proof}
About any chosen center let $r$ be radial distance and $s=\log r$.
For $f$ smooth supported in a compact annulus and $\tau$ a large
positive half-integer,
\begin{equation}\label{eq:continue}
  \tfrac{\tau}{2}\|r^{-\tau}f\|_{L^2(ds\,d\sigma)}
                 \le\|r^{-\tau}r^2\Delta f\|_{L^2(ds\,d\sigma)} .
\end{equation}
Indeed conjugating $r^2\Delta$ by this weight and taking the
Fourier transform in $s$ gives on harmonics of degree $l$ the
multiplier
$(\mathrm i\xi+\tau-l)(\mathrm i\xi+\tau+l+N-2)$.
Its modulus is at least $\tau/2$. Take a center with $w=0$
near it, and multiply $w$ by a cutoff equal to one on $r<R_1$
and supported in $r<R_2$ inside the domain. The term $r^2 V$
is absorbed for large $\tau$. The remaining right side is
bounded by $C R_1^{-\tau}$. Letting $\tau$ tend to infinity
proves vanishing in every smaller concentric ball. Propagating
through overlapping balls proves the claim.
\end{proof}

The second tool reduces the genericity assertion to Sard's theorem
in finite dimensions, including when the restrictions on solutions
are given by closed inequalities.

\begin{lemma}\label{lem:sard}
Let $F(x,a)$ take values in a Banach space, with $x$ in an open
subset of a separable Banach space and $a$ in an open subset
of a Fr\'echet space. Assume that $F,F_x$ are continuous
and that the restriction of $F$ to every finite-dimensional
affine slice in $a$ is smooth jointly with $x$.
For each $a$ let $K_a$ consist of selected zeros in $x$.
Suppose that whenever $a_i\to a$ and $x_i\in K_{a_i}$, some
subsequence converges to a point of $K_a$.
At each selected zero let $F_x$ be Fredholm and suppose its
range and all parameter derivatives together span the target.
Then the parameters for which $F_x$ is onto at all selected
zeros form an open dense set.
\end{lemma}

\begin{proof}
Openness follows by the compactness assumption and stability
of split surjectivity. At a fixed parameter finitely many
directions span the cokernel at each selected zero. By compactness
of $K_a$, a finite union of such directions gives a space $E$
so that the derivative in $(x,e)$ of $F(x,a+e)$ is onto on a
neighborhood of $K_a\times\{0\}$. Every selected zero for small
$e$ lies there by the same compactness assumption. On this open
neighborhood the unrestricted zero set is a finite-dimensional
smooth manifold locally, since the kernel is finite dimensional.
Sard's theorem in countably many charts gives a dense set of
regular values for projection to $E$. At these values
$F_x$ is onto, since the range of $F_x$ then contains the image
of the derivative in $E$. This proves density, including the
case of an empty $K_a$ by compactness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:typical}]
We first fix the powers, then exclude crossings and singularities
at the centers, and finally prove recurrence of each diagram.

\sect{Common powers}
By Proposition~\ref{prop:local}, every $p\in\mathcal A$ eventually
satisfies \eqref{eq:hyp} on the original sequence with exponents
$L+1,\gamma+1$. The starting index can depend on $p$.
The powers lost in Lemma~\ref{lem:chart} depend only on the dimension,
derivative order and gap exponent, by the resolvent estimates,
Neumann regularity and Proposition~\ref{prop:reference}.
In \eqref{eq:scalar}--\eqref{eq:curvature},
Lemma~\ref{lem:separation} and Proposition~\ref{prop:response}
the additional powers come from $1/M_3\le 2H^{-\gamma-1}$,
the same gap and the fixed $D_0$. We may impose all inequalities
on powers strictly, so the constants in the estimates affect
only the starting index.

We therefore take $\theta=0$ and a common sufficiently large $M$
in Theorems~\ref{th:scalar} and~\ref{th:control}.
In the tube the leading term of $(\app-m)/h$ in
\eqref{eq:composite} and its first $M$ tangential derivatives
are independent of $p$. The remainder is $O_p(h)$ there.
Choose $B$ strictly above all the leading bounds, then $P_*$
sufficiently large. By \eqref{eq:rootsize} and the converse
in Proposition~\ref{prop:auto} all lifted roots eventually
satisfy \eqref{eq:class} strictly, including at the tube edges.

\sect{Regularity}
On a fixed closed window allow the signs for $D$ in
Definition~\ref{def:class} to be weak. These selected solutions
satisfy the compactness hypothesis of Lemma~\ref{lem:sard} in
the Neumann space $W^{2,s}$ for $s>N$, with $h$ included as
a variable. Indeed the class gives a sup bound along every
converging data sequence. Since $h$ is bounded away from zero
on this window, elliptic estimates and bootstrap give subsequential
convergence in every smooth norm. The inequalities pass to the
limit. For each fixed $p$ the signs in sufficiently late windows
are automatically strict by Proposition~\ref{prop:auto}.

Take a ball compactly contained in $0<r<r_1$ over $D$.
On it $u-p\ge |q|-Bh>0$ on every sufficiently late window,
uniformly in the mean. Apply Lemma~\ref{lem:sard} to
$\F_h(u)$ with target $L^s$, first with unknowns $(h,u)$
and again at $h=H_i$ with unknown $u$. The corresponding
Fredholm indices are one and zero. Any annihilator of the
derivative including data directions solves $\mathcal L_u v=0$
with Neumann condition by duality and regularity. Testing
$-2(u-p)a$ for variations of the mean supported inside the ball
gives $v=0$ there, hence everywhere by Lemma~\ref{lem:continue}.
Intersection over the late windows gives both surjectivities
generically. The first excludes a crossing, since two distinct
tangents would lie in a kernel of dimension one. The second
excludes a singular solution at $H_i$. Theorem~\ref{th:scalar}
now gives the alternatives stated.

\sect{Recurrence}
Let $\mathcal O_i^-$ consist of means with no selected solution
at $H_i$. Let $\mathcal O_i^+$ consist of means for which there
are exactly two selected solutions at $H_i$ and every selected
solution on the window is regular and satisfies all inequalities
strictly, up to both edges of the tube. Both sets are open.
For $\mathcal O_i^-$ this follows by compactness. For
$\mathcal O_i^+$ loss of strictness or regularity at a limit is
excluded by the same compactness. The two solutions at $H_i$ persist by the implicit function theorem and elliptic
bootstrap, and local uniqueness precludes additional ones
converging to them. The same continuation in $h$ gives exactly
two disjoint graphs on the whole window for these means.

For every $j$ the two open sets
\[
                 \bigcup_{i\ge j}\mathcal O_i^- ,
           \qquad \bigcup_{i\ge j}\mathcal O_i^+
\]
are dense in $\mathcal A$. Indeed, at any mean in this space
apply Theorem~\ref{th:control} in a given neighborhood on a
subsequence of the centers. Use $c_i=0$ throughout and take
$\eta_i=1$ for the first union or $\eta_i=-1$ for the second.
Each resulting mean belongs to \eqref{eq:affine}.
For that mean the weak signs are strict on all sufficiently
late windows by Proposition~\ref{prop:auto}, and the lifted roots
satisfy \eqref{eq:class} strictly by the choice of $B$ and $P_*$.
We may therefore take $i\ge j$ arbitrarily late in the
chosen subsequence for either union. Intersecting over $j$ with
the residual set of regularity proves recurrence. The shell assertion follows
since \eqref{eq:hyp} holds at every sufficiently large even degree
before the subsequence selection.
\end{proof}


\section{Paired modes on a curve and on a torus}\label{sec:waves}
The shell construction used a nonzero cubic integral of one
eigenfunction. In the two geometries of Theorem~\ref{th:persist}
high frequencies occur in pairs, and all triple products within
the relevant space are flat after integration. We will need the
next interaction. We treat both geometries in coordinates in
which the same line operator occurs at every foot point.

\subsection{One operator for the two geometries}
On a lower component of a plane curve let $y$ be arclength and
$a=\kappa^{-1/3}$. On a torus let $y$ be arclength on the generating
curve $(a(y),Z_0(y))$, with $a$ the distance to the axis.
Again $a=\kappa^{-1/3}$ by \eqref{eq:tordata}. In both cases set
\begin{equation}\label{eq:curvex}
          \rho=\frac{2\pi}{\oint a^{-1}\dif y},\qquad
          x=\rho\int_0^y\frac{dv}{a(v)}\pmod {2\pi}.
\end{equation}
For a unit circle with $a=R+\cos y$ the integral is
$2\pi/\sqrt{R^2-1}$ by the tangent half-angle substitution.

In either plane, write $\Gamma(y)$ for the curve in question
and $\mathbf n(y)$ for its chosen unit normal. Let
$c=|\Gamma'(y)+r\mathbf n'(y)|=1+O(r)$ be the arclength
factor of its parallel curve. On a torus use azimuth $\varphi$
and the outward normal $\mathbf n=(n_1,n_2)$ of the generating
curve. Up to a rigid motion the tube is parametrized by
\begin{equation}\label{eq:torus}
   (b\,e^{\mathrm i\varphi},Z_0+r n_2),
          \qquad b=a+r n_1 .
\end{equation}
On a plane component take $b=a$. We use $a$ as a function of $x$.
The metric is
\[
         dr^2+(ac/\rho)^2dx^2+b^2d\varphi^2 ,
\]
with the last term omitted on a plane curve. Extend $b$ smoothly and
positively to the domain, taking the prescribed values near
each lower component. We use \eqref{eq:chart} with
$T^\Omega=b^2P$, $c_h=1/((2\pi)^d h)$.

Write $z=r/(ha)$ and $d\bar x=dx/(2\pi)$, with the same convention
for $\varphi$. In the new variables multiplication by
\begin{equation}\label{eq:U}
    U=(a^2 c b^{d-3}/\rho)^{1/2}
\end{equation}
is unitary from the physical measure $c_h b^{-2}dx_{\rm phys}$
to $dz\,d\bar x$ times $d\bar\varphi$ when present.
The transformed square has multiplier $N_h=b^2/U$, with
$N_0=\sqrt{\rho}\,a^{(5-d)/2}$ at $r=0$. Put
$D_x=\dd_x-z(a'/a)\dd_z$, the derivative at fixed $r$.
The transformed form has integrand
\begin{equation}\label{eq:formtor}
 \begin{split}
 &\frac{b^2}{a^2}\left|\dd_z v-(\dd_z\log U)v\right|^2
 +\frac{\rho^2 b^2}{a^2 c^2}
         \left|h D_x v-h(D_x\log U)v\right|^2\\
 &\hspace{20mm}{}+h^2|\dd_\varphi v|^2+b^2 Z|v|^2 .
 \end{split}
\end{equation}
In particular the coefficient of the azimuthal energy is constant.
For a torus the jets in Theorem~\ref{th:persist} imply that the
full inner expansion of $Z$ is independent of $\varphi$, by
\eqref{eq:inner}, even if the underlying $p$ depends on both angles.

\sect{An operator determined by the jets}
Let $R_h=\log^2(1/h)$. On $|z|\le2R_h$ replace $Z$ by a real
smooth summation of its inner expansion
$2\sum_{j\ge0}h^j W_j(y,az)$ from \eqref{eq:jets}.
For a torus fix a compact shape interval in \eqref{eq:modulus}.
With a smoothly chosen origin of arclength, \eqref{eq:curvex}
identifies the meridians with a fixed circle. The geometry and
the prescribed jets are smooth there. We take parameter derivatives
at fixed $(z,x,\varphi)$ and fixed integer frequencies.

More precisely, multiply the $j$th term, $j\ge1$, by
$\vartheta(h/\epsilon_j)$ as in Proposition~\ref{prop:reference}.
Use products of at most $j$ of the derivatives
\[
       \dd_z,\quad \dd_x,\quad h\dd_h,\qquad
       \dd_\varphi,\quad \rho\dd_\rho
                    \quad\text{(the last two only on tori)} .
\]
The differentiated coefficient grows at most polynomially in
$1+R_h$ by the normal recursion. Each logarithmic derivative of
the cutoff is bounded independently of $\epsilon_j$.
We can therefore choose $\epsilon_j\downarrow0$ so that the
term including $h^j$ is bounded by $2^{-j}h^{j/2}$ through these
derivatives, uniformly on the compact interval.
Comparing with arbitrarily long fixed sums as in the proof of
Proposition~\ref{prop:reference} gives flat agreement with the actual $Z$ for $|z|\le2R_h$ by
\eqref{eq:jets}. This comparison holds for each realization,
including fixed spatial and logarithmic $h$ derivatives. Only
the model requires differentiation in $\rho$.

In \eqref{eq:formtor} take the difference from the form of
\begin{equation}\label{eq:product}
            A-h^2\rho^2\dd_x^2-h^2\dd_\varphi^2,\qquad
                 A=-\dd_z^2+2V_-(z).
\end{equation}
Multiply this difference by a smooth even cutoff of $z/R_h$
equal to one for $|z|\le R_h$ and zero for $|z|\ge2R_h$.
All fixed logarithmic $h$ derivatives of this cutoff are
bounded since $h\dd_h\log R_h=-2/\log(1/h)$.
Adding the cutoff difference back to \eqref{eq:product} defines
an operator $T$
on the whole normal line times the circle or torus.
Extend $N_h$ in the same way from $N_0$.
In degree $m\in\Z$ of the azimuth,
\begin{equation}\label{eq:Tm}
                       T_m=T_0+h^2m^2 .
\end{equation}
On plane curves only $m=0$ occurs. In this and the next section
$m$ is an integer frequency. We transfer these computations to
$T^\Omega$ in Section~\ref{sec:persistence}.

\subsection{Low levels and traveling waves}
For a fixed $|m|$ index the meridian levels of $T_m$ from below by
$n=0,1,1,2,2,\ldots$. Write $\lambda_{nm}$ for either
ordered copy when a statement applies to both. For $n>0$ denote
them in order by $\lambda_{nm}^{(1)},\lambda_{nm}^{(2)}$ and put
\[
     \bar\lambda_{nm}(h,\rho)=
     \tfrac12\big(\lambda_{nm}^{(1)}(h,\rho)
                   +\lambda_{nm}^{(2)}(h,\rho)\big).
\]
This average is over meridian levels at a fixed azimuthal degree.
Set
\[
 k=h\rho n,\qquad l=h|m|,\qquad
 \beta_0(x)=2a^2\int_\R W_1(y,az)\phi(z)^2\dif z,\qquad
 \bar\beta_0=\int_\T\beta_0\dif\bar x .
\]
On a torus $\beta_0=0$ by \eqref{eq:first} and the imposed jets.
The index $n$ may diverge even if $k\to0$. All torus
estimates are uniform on compact intervals of positive shapes
before any exceptional set is removed. For each ordered copy,
\eqref{eq:logder} holds almost everywhere.

\begin{lemma}\label{lem:waves}
For levels in a fixed small neighborhood of zero,
\begin{equation}\label{eq:levels}
         \lambda_{nm}=-a_*+k^2+l^2+h\bar\beta_0+O(h^2).
\end{equation}
The estimate also holds when the comparison value is in that
neighborhood. Their derivatives in $\log h$ are
$2(k^2+l^2)+O(h)$ almost everywhere. On tori one has more precisely
\begin{equation}\label{eq:logder}
 \dd_{\log h}\lambda_{nm}=2(k^2+l^2)+O(h^2),\qquad
 \dd_{\log\rho}\lambda_{nm}=2k^2+O(h^2).
\end{equation}
For a fixed $|m|$ at most two meridian levels lie in $[-h^3,h^3]$.
For $n\ge h^{-1/3}$ near zero, the two levels of index $n$ have
flat splitting and an orthonormal conjugate frame
$\psi,\bar\psi$ in the meridian variables, with
\begin{equation}\label{eq:wave}
 \psi=e^{\mathrm i n x}
       \left(e^{\mathrm i\vartheta(x)}\phi(z)+O(h/k)\right),
 \qquad
     \vartheta'=(\bar\beta_0-\beta_0)/(2\rho k).
\end{equation}
The amplitude admits expansions to arbitrary power accuracy
with fixed smooth derivatives and polynomial weights in $z$.
On tori $\vartheta=0$ and the amplitude estimates allow fixed
logarithmic derivatives in $h,\rho$ at fixed integers.
\end{lemma}

\begin{proof}
We give the form comparison, justify the multiplicity bound at
small $n$, and construct the two waves at large $n$.

\sect{Form comparison}
In the $(z,x)$ variables use
\[
 \|v\|_{\mathcal X}^2
      =\|\dd_zv\|^2+\|h\dd_xv\|^2+\|\br z^{1/2}v\|^2,\qquad
       I f=\phi f,\qquad Q=1-II^* .
\]
Here and below the norm without a subscript is the relevant
$L^2$ norm. For $E=T_0-(A-h^2\rho^2\dd_x^2)$ we have the form estimates
\begin{equation}\label{eq:formbounds}
 \begin{aligned}
 \|E\|_{\mathcal X\to\mathcal X^*}
                 &\le Ch(1+R_h)^C,\\
 \|EI f\|_{\mathcal X^*}&\le Ch\|f\|_{H_h^1},\\
 |\ip{If}{EI f}-h\ip{f}{\beta_0 f}|
                 &\le Ch^2\|f\|_{H_h^1}^2,\qquad
      \|f\|_{H_h^1}^2=\|f\|^2+h^2\|f'\|^2 .
 \end{aligned}
\end{equation}
These bounds also hold with $\dd_{\log h} E$ in place of $E$,
or $\dd_{\log\rho} E$ on tori, differentiating $h\beta_0$ as
well. All form arguments are held fixed.
Indeed both kinetic coefficients in \eqref{eq:formtor} differ from
their central values by $O(h|z|)$ and their first variations
are odd. In the normal square integration by parts gives
a potential of order $h^2$ since $\dd_z\log U=O(h)$ and
$\dd_z^2\log U=O(h^2)$, up to terms supported in the cutoff
region. Terms with a derivative of that cutoff are flat on $I f$.
In the meridian square the correction
$-(a'/a)z\dd_z-D_x\log U$ has real expectation on $\phi$.
On compression its mixed term with $f'$ therefore integrates
to an $O(h^2)$ multiple of $\|f\|^2$. Finally
$b^2 Z=2V_-(z)+O(h(1+|z|)^C)$, and the only even first-order
contribution to its compression is $h\beta_0$.
These calculations give \eqref{eq:formbounds} by the decay of
$\phi$ and coefficient differentiation. Any fixed number of
$x$ derivatives of the form coefficients of $E$ satisfy the
first bound with adjusted constants.

The unperturbed form shifted by a constant controls $\mathcal X$,
and the first bound tends to zero. Thus the forms are closed
and the resolvents compact, by the weight in $z$ and local
compactness. On $\Ran Q$ the gap of $A$ gives a uniform
positive lower bound in $\mathcal X$ at small test levels.
The minimization in Proposition~\ref{prop:spectrum} now
compares the ordered levels near zero to those of
\begin{equation}\label{eq:circle}
          -h^2\rho^2\dd_x^2-a_*+l^2+h\beta_0(x)
\end{equation}
with error $O(h^2)$. Only bounded $k,l$ occur there by the
shifted form bounds or comparison in \eqref{eq:circle}.
For a torus this proves \eqref{eq:levels} directly.

For a curve at a test level $\lambda$ put
$W=a_*+\lambda-h\beta_0>0$. The change of coordinate
$d\xi=\sqrt W\,dx$ and the map $f\mapsto g=W^{1/4}f$ take
$L^2(W\,dx)$ unitarily to $L^2(d\xi)$. In the form of
\eqref{eq:circle} minus $\lambda$, using $dx$ on the original
circle, we obtain
\[
      h^2\rho^2\int |g_\xi-\tfrac14(\log W)_\xi g|^2\dif \xi
                      -\int |g|^2\dif \xi .
\]
After integration by parts the extra potential is $O(h^2)$.
Thus the sign count is bounded above
and below by that for the numbers
$(2\pi h\rho n/\oint\sqrt W\,dx)^2-1$ at thresholds
$\pm Ch^2$. Expansion of the length gives \eqref{eq:levels}
including multiplicities, since these numbers have negative
$\lambda$ derivative bounded away from zero near their zeros.

For a unit eigenfunction $I f+v$, $I^*v=0$,
\eqref{eq:formbounds} gives $\|v\|_{\mathcal X}=O(h)$ by
testing against $v$. Hence
$h^2\rho^2\|f'\|^2=k^2+O(h)$, with error $O(h^2)$ on tori.
In the differentiated forms the cross term for $E$ costs $O(h^2)$
and that for the unperturbed operator vanishes. This proves
the derivative formulas including \eqref{eq:logder}, by the
difference quotient argument of Lemma~\ref{lem:speed}.
The estimates hold on every unit vector of a coincident level,
with either index there.

\sect{Small meridian frequencies}
For unbounded $n$ the spacing between distinct indices is at
least $c h^2 n$ by \eqref{eq:levels}. The remaining case is a
torus with bounded $n$. If three levels for the same $|m|$
lie in $[-h^3,h^3]$ along a sequence, take a subsequence with
$\rho$ convergent in the compact interval. The quantities
$(\lambda_{nm}+a_*-l^2)/h^2$ converge to the same finite number.
The three projected functions $f$ have bounded $H^1$ norms and
orthonormal $L^2$ limits along a subsequence, since the
complementary parts are $O(h)$.

On $|z|\le R_h$ write the local coefficient expansion from
\eqref{eq:formtor} as $T_0\sim A+hB_1+h^2B_2+\cdots$.
Here $B_1$ acts only in $z$, $I^*B_1I=0$, and the only
second derivative in $x$ in $B_2$ is $-\rho^2\dd_x^2$.
For smooth periodic $g$ put
\[
               W_g=(A+a_*)^{-1}_{\phi^\perp}B_1 Ig .
\]
Both $Ig$ and $W_g$, with all fixed derivatives, are bounded by
$C_{g,b}e^{-b|z|}$ for every fixed $b>0$, uniformly in the
compact shape interval. Indeed $\phi$ has this property by
Section~\ref{sec:profiles}. The coefficients of $B_1$ grow
at most polynomially, so $B_1Ig$ has the same decay. On either
tail $(A+a_*)e^{-b|z|}\ge e^{-b|z|}$ sufficiently far out.
Comparison for both signs gives the bound for $W_g$, using its
decay and uniform local bounds from Lemma~\ref{lem:normalinverse}.
Apply the same argument after differentiation in $x$ or the
shape. The equation gives the normal derivatives, using a
larger rate to absorb polynomial factors. This argument also
applies to shifts of $A$ in compact sets of invertibility.

Thus the transition and exterior regions $|z|\ge R_h$
contribute $\fl$ in $L^2$ on these tests, since
$e^{-bR_h}=h^{b\log(1/h)}$. In the interior, truncation after
$B_2$ costs $O(h^3)$ times polynomial weights on the test and its
first two derivatives, by Taylor expansion and the summation
bounds. The order $h$ terms cancel, giving on the full cylinder
\[
      (T_0+a_*)(Ig-hW_g)
              =h^2(B_2 Ig-B_1 W_g)+O_{L^2}(h^3).
\]
Test each eigenvalue equation against $Ig-hW_g$ and divide by
$h^2$. The three limits solve the same scalar equation with
the common limiting eigenvalue and operator
\[
       I^*(B_2-B_1(A+a_*)^{-1}_{\phi^\perp} B_1)I
\]
at the limiting shape. Its principal part is
$-\rho^2\dd_x^2$, so its solution space has dimension at most
two by ordinary differential equation uniqueness. This proves
the multiplicity bound.

\sect{Traveling waves}
For $n\ge h^{-1/3}$ conjugate $T_0$ by $e^{\mathrm i n x}$,
subtract $k^2-a_*$ and expand on amplitudes as
$A+a_*+\sum_{i\ge1} h^i P_i(k)$. By \eqref{eq:formtor},
\[
              I^*P_1 I=-2\mathrm i\rho k\,\dd_x+\beta_0 .
\]
Indeed, in the meridian square the two cross terms of
$\mathrm i k$ with the real expectation of
$-\rho z(a'/a)\dd_z-\rho D_x\log U$ cancel.
Take leading amplitude $I f_0$, $f_0=e^{\mathrm i\vartheta}$
as in \eqref{eq:wave}, and corrections $If_i+w_i$ at order
$h^i$, $I^*w_i=0$. Let the energy correction be
$\sum_{i\ge1}h^i e_i$. The order one projection gives
$e_1=\bar\beta_0$ and the perpendicular equation determines
$w_1$ by the inverse of $A+a_*$ on $\phi^\perp$.
Write $v_i=If_i+w_i$, $w_0=0$. At order $j\ge2$ put
$f_{j-1}=f_0 g_{j-1}$. Projecting
$(A+a_*)v_j+\sum_{i=1}^j(P_i-e_i)v_{j-i}=0$ gives
\[
 -2\mathrm i\rho k\,g_{j-1}'-e_j
    =\frac{1}{f_0}\left(-I^*P_1 w_{j-1}
     -\sum_{i=2}^j I^*P_i v_{j-i}
     +\sum_{i=2}^{j-1}e_i f_{j-i}\right).
\]
Thus $e_j$ is minus the mean of the right side. The remaining
equation determines $g_{j-1}$ by periodic integration with
zero mean. Normal inversion now gives $w_j$.
We normalize the resulting vectors after summation. The energy coefficients are real, by pairing
the formal equation with the amplitude and using formal
self-adjointness order by order. This holds for fixed $k$ by
the skew adjoint shift $\dd_x\mapsto\dd_x+\mathrm i n$,
also with $\mathrm i k/(h\rho)$ in place of $\mathrm i n$.

For curves $k$ stays away from zero. For tori $f_0=1$ and
$e_1=0$. Uniformly for $0<k\le C$,
\begin{equation}\label{eq:transportcost}
       f_i=O(k^{-i}),\qquad w_i=O(k^{1-i}),\qquad
                  e_j=O(k^{2-j})\quad(j\ge2).
\end{equation}
These bounds hold in fixed smooth norms with all polynomial
weights on the normal amplitudes. Indeed in the projected equation
at order $j$, $P_1 w_{j-1}$ and the terms from $P_i$, $i\ge2$,
are $O(k^{2-j})$ by induction. The energy products have the same
bound, and integration costs $1/k$. The perpendicular equation
additionally contains $P_1 I f_{j-1}=O(k^{1-j})$.
This proves \eqref{eq:transportcost} by Lemma~\ref{lem:normalinverse}.
The same induction applies after fixed logarithmic derivatives
and with each fixed exponential weight on the normal amplitudes,
by the comparison just used for $W_g$. The coefficients of each
$P_i(k)$ and their fixed derivatives grow at most polynomially
in $z$ for bounded $k$. Thus the cutoff at $R_h$ costs a flat
error at each fixed order. Truncating through order $j$ leaves
residual $O_j(h^{j+1}(1+k^{-1})^j)$ in $L^2$ by
\eqref{eq:transportcost}, sufficient for arbitrary power accuracy
since $h/k=O(h^{1/3})$.

The wave and its complex conjugate are orthogonal up to flat
errors by repeated integration in $x$, since $n\ge h^{-1/3}$.
Projection onto the two levels of \eqref{eq:levels} costs only
a power by their gap to other meridian indices. More explicitly,
the approximate energy is within $O(h^2)$ of the comparison
value, and adjacent distinct indices are at distance at least
$c h^2 n$. Thus for residual $O(h^J)$ the loss in $L^2$
projection is at most $C h^{J-2}$. Normalization by the inverse
square root of the two-vector Gram matrix preserves conjugation.
For a smooth frame with all the estimates, sum the amplitudes with
shrinking cutoffs in $h/k=1/(\rho n)$ and then project.
Indeed \eqref{eq:transportcost} bounds the terms of order $i$
by $C_i(h/k)^i$ in any fixed finite set of the indicated
seminorms. Cut off the $i$th term to bound it by
$2^{-i}(h/k)^{i/2}$ in the first $i$ seminorms, including
exponential weights of integer rates. Logarithmic derivatives
of these cutoffs are bounded at each fixed order. Comparison
with arbitrarily long finite sums gives a flat residual,
including fixed logarithmic derivatives. Spectral contour differentiation
costs only powers of $h^{-1}$ by the form bounds and the gap.
The projected errors are flat in fixed smooth norms with polynomial
weights. To see this, the equation for the projection error has
flat right side up to a bounded level times that error. Testing
successively with polynomial weights increases the weight using
the confining potential, and local elliptic estimates in $z,x/h$
cost at most polynomial factors in $|z|,h^{-1}$. Differentiation
of the same equations gives the corresponding parameter estimates.
The two normalized waves span the pair and have the same approximate
energy, so the splitting is flat. This proves \eqref{eq:wave}.
\end{proof}

\subsection{A sign from the normal problem}
For $m=0$ the real combination of a wave and its conjugate
has square
\[
 (u\psi+\bar u\bar\psi)^2=
 2|u|^2|\psi|^2+u^2\psi^2+\bar u^2\bar\psi^2,\qquad u\in\C .
\]
By \eqref{eq:wave} the first term has no rapid phase and the
last two have factors $e^{\pm 2\mathrm i n x}$. The respective
leading normal operators at resonance are $A$ and $A+4a_*$.
The first inverse has a negative direction. We quantify its
contribution before combining the two terms.

\begin{lemma}\label{lem:sign}
Put $q_0=\int_\R\phi^3$ and
$J(t)=\ip{\phi^2}{(A+t a_*)^{-1}\phi^2}$ for $t\ge0$, $t\ne1$.
Then
\begin{equation}\label{eq:sign}
       2J(0)+J(4)\le-\frac{29 q_0^2}{24a_*}.
\end{equation}
\end{lemma}

\begin{proof}
We need a spectral gap on even functions and an estimate on
the mass of $\phi^2$ orthogonal to $\phi$.

\sect{The next even level}
Write $V=V_-$ and $b_0=-V(0)/2>0$. On $s>0$ write $s(v)$
for the inverse of $V$. Since $V''=V^2-s^2$,
\[
        \tfrac12 V'(s(v))^2=\int_{-2b_0}^{v}(x^2-s(x)^2)\dif x .
\]
At $v=b_0$ this integral is positive and the average of $x^2$
on $[-2b_0,b_0]$ is $b_0^2$. Thus the average of $s(x)^2$
is strictly below $b_0^2$ there and on every shorter initial
interval by monotonicity. Compare with
\[
 W=b_0-3b_0\operatorname{sech}^2 z,\qquad
 z=\sqrt{b_0/2}\,s,\qquad W''=W^2-b_0^2 ,
\]
where primes are in $s$. This solution also starts from $-2b_0$
at rest. At each common height below $b_0$ its positive derivative
is smaller than that of $V$. Integrating reciprocal derivatives
up to that height gives $V>W$ on $(0,\infty)$.

The comparison operator $-\dd_s^2+2W$ in units of $b_0/2$ is
$-\dd_z^2+4-12\operatorname{sech}^2 z$. Its even eigenfunctions
\[
       \operatorname{sech}^3 z,\qquad
       \operatorname{sech} z\,(5\tanh^2 z-1)
\]
have levels $-5$ and $3$ by direct differentiation. They have
zero and one interior zero, respectively, on the positive
half-line with Neumann condition at zero. These are the first
two even levels by Sturm oscillation (the potential tends to $4$).
Min--max on the corresponding subspaces for $A$ therefore gives
\begin{equation}\label{eq:evengap}
     a_*<5b_0/2,\qquad A|_{\phi^\perp\cap L^2_{\rm even}}
                                       \ge3b_0/2>3a_*/5 .
\end{equation}

\sect{The moments}
For $w=\phi'/\phi$, $w'=2V+a_*-w^2$ and $w'(0)<0$,
since the first level is strictly above the minimum of the
potential. Every zero of $w'$ on $s>0$ would have $w''=2V'>0$.
Thereafter $w$ would increase. It cannot become positive by decay
of $\phi$, and it cannot stay bounded and nonpositive since
$V\to\infty$. Thus $\log\phi$ is concave.

Let $f_p(s)=\phi(s/p)^p$ and $I_p=\int f_p$ for $p=2,3,4$.
Concavity gives $f_3((s+t)/2)\ge\sqrt{f_2(s)f_4(t)}$.
Let $T$ be the increasing map equating the cumulative integrals
of $f_2/I_2$ and $f_4/I_4$. Then $f_4(T)T'=I_4 f_2/I_2$.
Integrating at $t=T(s)$ with Jacobian
$(1+T')/2\ge\sqrt{T'}$ gives $I_3^2\ge I_2 I_4$.
Since $I_p=p\int\phi^p$, we obtain
\[
        \|\phi^2\|^2\le\tfrac98 q_0^2,\qquad
        \|\phi^2-q_0\phi\|^2\le\tfrac18 q_0^2 .
\]
By \eqref{eq:evengap} and $A+4a_*\ge3a_*$,
\[
 \frac{a_*}{q_0^2}\big(2J(0)+J(4)\big)
       \le -2+\frac{2}{8}\frac53+\frac{9}{8}\frac13
       =-\frac{29}{24}.\qedhere
\]
\end{proof}

\subsection{The cubic field for one pair}
Let $w_0$ be a real linear combination of the modes of a
selected cluster. In the model set the residual equal to zero
and use the nonlinearity $N_h w^2$. Assume a complementary spectral gap
of at least $h^L$ for some fixed $L$, within the invariant
space used for the inverse.
The complementary equation is analytic near zero for each
fixed $h$. Indeed the inverse maps $L^2$ into $H^2$ by local
elliptic estimates on the compact strip and the product
operator outside it. For the latter estimate one may separate
the circle variables and use the normal graph norm, which
controls two normal derivatives by integration by parts since
$V_-''$ is bounded. The embedding $H^2\subset L^\infty$ holds
in these dimensions. Thus the implicit function theorem applies.
If the cluster projection of $N_h w_0^2$ has flat coefficients,
so does the cubic energy. The degree-four term is
\begin{equation}\label{eq:quartic}
      \tfrac12\mathcal Q(w_0),\qquad
      \mathcal Q(w_0)=-\ip{N_h w_0^2}{B_Q N_h w_0^2}.
\end{equation}
Here $B_Q$ in the model means the inverse on the complement of
the cluster and zero on the cluster. Indeed the second order
complementary correction is $-B_Q N_h w_0^2$. Substitution in
\eqref{eq:energy} gives \eqref{eq:quartic} from its quadratic
and cubic terms. This computation concerns the Taylor coefficients
of the reduced equation. Section~\ref{sec:persistence} justifies
it in the physical domain.

For one pair with $m=0$ near zero, let $w_0=u\psi+\bar u\bar\psi$
and use the inverse in the same angular degree. If both levels
are $o(h)$ then
\begin{equation}\label{eq:onewave}
 \mathcal Q(w_0)=(B_*+o(1))|u|^4,\qquad
 B_*=-L_0(4J(0)+2J(4))>0,\qquad L_0=\int_\T N_0^2\dif\bar x .
\end{equation}
In this formula the error is a real quartic bounded by
$o(1)|u|^4$. In fact $k^2=a_*+o(1)$ and the gap to the other
meridian indices is at least $ch$ for the inverse at zero. Triple products are flat by
\eqref{eq:wave} and integration by parts in $x$.
The zero and positive double phases of $N_h w_0^2$ have respective
amplitudes $2|u|^2 N_0\phi^2$ and
$u^2 e^{2\mathrm i\vartheta}N_0\phi^2$ to leading order.
The negative double phase gives the conjugate amplitude.
For $p=0,\pm2$, conjugation by $e^{\mathrm i p n x}$ gives
the invertible leading normal operator $A+p^2 k^2$.
We invert first on these amplitudes and then successively on
the residual coefficients of higher orders in $h$. Each correction has every fixed
exponential decay rate by the comparison for $W_g$ in the proof
of Lemma~\ref{lem:waves}. The cutoff therefore costs a flat
error. Taking enough orders absorbs the polynomial inverse loss
since the projections onto the original waves are flat by phase
integration.
Pairing matching phases gives \eqref{eq:onewave} and
Lemma~\ref{lem:sign} gives its sign. In the complex coordinate
$u$ with real metric $2|du|^2$ the leading gradient of
$\mathcal Q/2$ is $B_* |u|^2 u$.


\section{Interaction of two frequencies on the torus}\label{sec:torus}
When both angular frequencies are nonzero, two waves traveling
in opposite meridian directions can interact through the constant
or the doubled azimuthal frequency. A gap for the original waves
alone gives no sign for this interaction. We first separate the
azimuthal degrees. We then estimate the interaction as the
shape varies along a zero of $\bar\lambda_{nm}$.

\subsection{Separation of different azimuthal degrees}
Fix a compact subinterval of the parameter interval
in \eqref{eq:modulus}. Use the
torus model of Section~\ref{sec:waves} and $m\ge0$, keeping both
signs of the azimuthal frequency for $m>0$.
For $n+m$ large each ordered copy in Lemma~\ref{lem:waves}
has a unique small zero in $h$, at
\begin{equation}\label{eq:center}
                H\sim \frac{\sqrt{a_*}}{\sqrt{\rho^2n^2+m^2}} .
\end{equation}
Indeed \eqref{eq:levels} brackets the zero and
\eqref{eq:logder} gives strictly positive speed throughout the
small-energy strip. For $n\ge h^{-1/3}$ at this scale define
the center $H_{nm}=H_{nm}(\rho)$ by
\[
                     \bar\lambda_{nm}(H_{nm},\rho)=0 .
\]
The same bounds give existence, uniqueness and \eqref{eq:center}
for this zero. The two individual levels there are opposite
and flat by Lemma~\ref{lem:waves}. They need not be assumed
to vanish together. The sum of the two levels is smooth, even
at a coincidence, as the trace on a spectrally isolated
two-dimensional meridian space. The wave estimates allow any
fixed positive factor in the threshold $h^{-1/3}$.

\begin{lemma}\label{lem:separate}
For almost every $\rho$ and all sufficiently small $h$, at most
one $m\ge0$ contributes a level in $[-h^8,h^8]$.
\end{lemma}

\begin{proof}
For $J\le n+m\le2J$ we have $H\asymp J^{-1}$ uniformly.
Let $H=H(\rho)$ be one of the zeros just described. On this
graph write $s=k^2/a_*$ and use a dot for differentiation in
$\log\rho$. The graph is Lipschitz in logarithmic variables
by the form comparison and strict speed. Formula \eqref{eq:logder}
gives $\dot{\log H}=-s+O(H^2)$. For $m'\ne m$ and a competing
level with $|\lambda_{n'm'}(H,\rho)|\le C_1 J^{-8}$ we obtain
\begin{equation}\label{eq:compete}
        \dot\lambda_{n'm'}(H,\rho)
                     =2H^2(m^2-m'^2)+O(H^2).
\end{equation}
Both derivative estimates hold almost everywhere on the graph
by the difference quotient argument on a path, using
$k^2+l^2=a_*+O(H^2)$ for both indices.

If either azimuthal index exceeds $c_0/H$, the main term in
\eqref{eq:compete} has modulus at least $cH$. Otherwise, for
$c_0$ small both meridian indices are comparable to $H^{-1}$.
Distinct meridian indices require $|m^2-m'^2|\ge c/H$ by
\eqref{eq:levels}. For equal indices the exact shift
\eqref{eq:Tm} and flat splitting preclude this proximity.
Thus the derivative has a fixed sign and modulus at least $cH$
in the comparison strip. A Lipschitz function with this property
can traverse the strip only once. The interval has length
$O(J^{-7})$ for each choice of the two levels.
There are $O(J^2)$ choices for each, since competing indices
are $O(J)$ by \eqref{eq:levels}. The sum of these lengths over
dyadic $J$ is finite. If two degrees were simultaneously within
$h^8$ of zero, the speed bounds in $\log h$ would give one of
these passages for a sufficiently large fixed $C_1$. The result
follows by summability.
\end{proof}

\subsection{The two coefficients and their possible poles}
Consider the center $h=H_{nm}$, $n\ge h^{-1/3}$ and $m>0$.
In the four-dimensional real space use
\begin{equation}\label{eq:twowaves}
    w_0=\psi(u e^{\mathrm i m\varphi}+v e^{-\mathrm i m\varphi})
                          +\text{complex conjugate},\qquad u,v\in\C .
\end{equation}
Here $\psi$ is the meridian wave of \eqref{eq:wave}.
At this center put $s=k^2/a_*$, as in the proof of
Lemma~\ref{lem:separate}.
The angular square has only degrees $0,\pm2m$. Define
\begin{equation}\label{eq:coeff}
 \begin{aligned}
 K&=N_h|\psi|^2,\qquad W=N_h\psi^2,\qquad
       P_j(F)=\ip{F}{T_{jm}^{-1}F}\quad(j=0,2),\\
 B&=-4P_0(K)-2P_2(W),\\
 C&=-4\big(P_0(K)+P_0(W)+P_2(K)\big).
 \end{aligned}
\end{equation}
By Lemma~\ref{lem:separate}, both inverses on $L^2(dz\,d\bar x)$
eventually have norm $\le h^{-8}$ for almost every fixed shape.
The $\log\rho$ derivative of either inverse along the center contains
two inverse factors. If both gaps are at least $ch^8$, the form bounds
give $O(h^{-16})$ from $\mathcal X^*$ to $\mathcal X$.
Here $B$ is a quartic coefficient, distinct from the class bound.
For $|u|=|v|$, $B+C$ controls the size of the cubic field.
Both $B+C$ and $B-C$ enter the normal Hessian at noncentral zeros
on the endpoint slices in Lemma~\ref{lem:ends}, even for an indefinite quartic.

\begin{lemma}\label{lem:interaction}
For almost every $\rho$ and all sufficiently small such centers,
\begin{equation}\label{eq:quartictorus}
 \mathcal Q(w_0)=B(|u|^4+|v|^4)+2C|uv|^2
                                  +\fl\,(|u|+|v|)^4,
\end{equation}
where $B=B_*+o(1)$ with $B_*>0$ from \eqref{eq:onewave}, and
\begin{equation}\label{eq:noncancel}
                    |B+C|,\ |B-C|\ \ge c h^8 .
\end{equation}
On compact subintervals of $0<s<1$ away from $1/4,3/4$,
$B+C$ is positive for $s<1/4$ or $s>3/4$ and negative
for $1/4<s<3/4$.
\end{lemma}

\begin{proof}
We compute the quartic, establish the signs at a fixed distance
from the two poles, and bound the exceptional sets near them.

\sect{Inverting on the two products}
For the source $F=K$ or $W$ in degree $jm$ put
\begin{equation}\label{eq:tprime}
      a_* t'=
       \begin{cases}
           j^2 l^2 & (K),\\
           4k^2+j^2 l^2 & (W).
       \end{cases}
\end{equation}
When $|t'-1|\ge c>0$,
\begin{equation}\label{eq:Jresponse}
                      P_j(F)=L_0 J(t')+o(1).
\end{equation}
Indeed after removal of the phase $1$ or $e^{2\mathrm i n x}$
the leading equation has operator $A+a_*t'$, invertible with
uniform bounds. The leading inverse amplitude is
$N_0(A+a_*t')^{-1}\phi^2$.
At each higher order we invert on the residual amplitude.
All its fixed derivatives with polynomial weights are bounded
by the powers in \eqref{eq:transportcost},
with a loss at most $k^{-i}$ at order $i$ for $k\le1$.
The same bounds hold at each fixed exponential rate by the
tail comparison for $W_g$ in Lemma~\ref{lem:waves}, since
$|t'-1|\ge c$. Thus cutoff errors are flat.
The full inverse loss $h^{-8}$ is absorbed by truncating
sufficiently late since $h/k=O(h^{1/3})$. This argument works
wherever both inverse gaps exceed a fixed multiple of $h^8$,
also with one derivative along the center. Indeed, writing
$D=T_{jm}$, the shifted form of $D+C_0$ is equivalent to the
squared $\mathcal X$ norm for $C_0$ large. Hence
\[
   \|D^{-1}\|_{\mathcal X^*\to\mathcal X}
        \le C\sup_{\lambda\in\spec D}
                         |(\lambda+C_0)/\lambda|\le C' h^{-8}
\]
by the spectral theorem. The derivative of $D$ is bounded from
$\mathcal X$ to $\mathcal X^*$ by \eqref{eq:formbounds}.
Thus differentiating the residual equation costs at most a
further power of $h^{-1}$. In particular the nonresonant
pairings have bounded derivatives near either pole, where
$k,l$ stay away from zero.

Cross pairings between $K$ and $W$ are flat by integration in
$x$ using the expansion on the nonresonant side. In each fixed
degree at least one side is nonresonant since for $j=0$ the
$K$ value has $t'=0$, and for $j=2$ the $W$ value has
$t'=4+O(h^2)$. The pairing of $W$ with $\bar W$ after
inversion is also flat by phase integration except possibly
for $j=0$, $4k^2$ close to $a_*$.

In the exceptional pairing $n\asymp h^{-1}$. Let
$Y=T_0^{-1}W$ and let $F_c$ be Fourier projection in $x$ onto
$|hp|\le c$. For $0<c<c'$ sufficiently small,
\begin{equation}\label{eq:band}
          \|F_cY\|_{\mathcal X}\le
        C h(1+R_h)^C\|F_{c'}Y\|_{\mathcal X}+\fl .
\end{equation}
The product operator $A-h^2\rho^2\dd_x^2$ has uniformly bounded
inverse between the indicated spaces on this band since the
ground energy remains negative there and the next energy positive.
Also $F_cW$ is flat. For the perturbation use
\eqref{eq:formbounds} on $F_{c'}Y$. A coupling from
$(1-F_{c'})Y$ requires a Fourier shift of at least $(c'-c)/h$.
The Fourier coefficients of each smooth form coefficient
at shift $p$ are bounded by
$C_b(1+R_h)^{C_b}\br p^{-b}$ for every $b$, by integration by
parts. The derivatives on the arguments are those controlled in
$\mathcal X$, with factors of $z$ in the correction bounded by
$2R_h$. Summing over the shifts thus gives a flat operator bound
on the separated bands. This proves \eqref{eq:band}.
Iteration over arbitrarily many intermediate bands proves flatness
on a fixed small band. The commutator of projection onto $p\le0$
with $T_0$ applied to $Y$ is now flat in $\mathcal X^*$, since
outside this band a change of sign again costs a shift of order
$h^{-1}$. Projecting $T_0Y=W$ and applying the inverse gives
flatness of the nonpositive frequencies of $Y$. This proves the
remaining pairing estimate.

The coefficients of $N_h w_0^2$ at $0,2m$ are, respectively,
\[
  2\big((|u|^2+|v|^2)K+uvW+\bar u\bar v\bar W\big),
       \qquad u^2W+\bar v^2\bar W+2u\bar v K .
\]
Together with the conjugate coefficient at $-2m$, these identities
give \eqref{eq:quartictorus} and \eqref{eq:coeff}.
Formula \eqref{eq:Jresponse} gives $B=B_*+o(1)$.

\sect{Away from the poles}
Since $l^2/a_*=1-s+O(h^2)$, the leading expression for
$(B+C)/L_0$ is
\begin{equation}\label{eq:crosscoeff}
             -8J(0)-2J(4)-4\big(J(4s)+J(4-4s)\big)
\end{equation}
with uniform error $o(1)$ away from $s=1/4,3/4$. In this
expression we replace $s$ by $\min(s,1)$ if necessary,
an $O(h^2)$ change in the arguments from \eqref{eq:tprime}.
Write $J(t)=q_0^2/(a_*(t-1))+J_+(t)$. The spectral expansion
on $\phi^\perp$ gives $J_+\ge0$ decreasing and convex for $t\ge0$.
On $[0,1/4)\cup(3/4,1]$ the sum of the two pole terms is
at most its value at $s=0$, by adding the fractions. The same
inequality holds for the regular parts by convexity.
Thus \eqref{eq:crosscoeff} is at least $3 B_*/L_0$.
On $(1/4,3/4)$ one has
$J(4s)+J(4-4s)\ge2J(2)\ge2q_0^2/a_*$ by convexity on $(1,\infty)$.
Since $J(0)\ge-q_0^2/a_*$ and $J(4)\ge q_0^2/(3a_*)$,
\eqref{eq:crosscoeff} is at most $-2q_0^2/(3a_*)$.
This also bounds $B-C=2B-(B+C)$ away from zero in both ranges.

\sect{Passages near a pole}
A dot now denotes $d/d\log\rho$ along $h=H_{nm}(\rho)$
with $n,m$ fixed. Thus $\dot{\log h}=-s+O(h^2)$ by
\eqref{eq:logder} for $\bar\lambda_{nm}$. Near $s=1/4$ take
$(D,F)=(T_0,W)$, and near $s=3/4$ take $(D,F)=(T_{2m},K)$.
Write $D=T_{jm}$. For unit vectors $y$ in the spectral subspace
of $D$ on $[-\eta,\eta]$, with $\eta>0$ fixed small, we have
\begin{equation}\label{eq:poleform}
 \begin{split}
 \ip{y}{\dot D y}
  &=2(1-s)h^2\rho^2\|\dd_x y\|^2-2s j^2l^2+o(1)\\
  &=2(1-s)a_*-2j^2l^2+O(\eta)+o(1).
 \end{split}
\end{equation}
In fact $\|y\|_{\mathcal X}$ is bounded and
$\|Qy\|_{\mathcal X}=O(h+\eta)$ for $Q=1-II^*$ by testing
against $Qy$ and using $\|Dy\|\le\eta$ in \eqref{eq:formbounds}.
Hence $h^2\rho^2\|\dd_x y\|^2=a_*-j^2l^2+O(h+\eta)$.
By \eqref{eq:formbounds} the differentiated errors are $o(1)$ as
forms. Since $l^2=(1-s)a_*+O(h^2)$, the leading term in
\eqref{eq:poleform} equals $3a_*/2$ at $(s,j)=(1/4,0)$ and
$-3a_*/2$ at $(3/4,2)$.

Where both inverse gaps are at least $c h^8$, put $Y=D^{-1}F$
and $Y_\eta=\one_{[-\eta,\eta]}(D)Y$. For $v=e^{2\mathrm i n x}\phi$
or $\phi$, respectively, \eqref{eq:formtor} gives
$\|Dv\|\le C(|t'-1|+h)$. Since
$|\ip{v}{F}|=q_0\int_\T N_0\dif\bar x+o(1)\ge c$,
we have $\|Y\|\ge c/(|t'-1|+h)$ by testing $DY=F$ against $v$. In
\begin{equation}\label{eq:poleder}
    \dot P_j(F)=2\operatorname{Re}\ip{\dot F}{Y}
                                      -\ip{Y}{\dot D Y}
\end{equation}
the first term is $O(\|Y\|)$ by \eqref{eq:wave}. The spectral theorem
gives $\|Y-Y_\eta\|_{\mathcal X}\le C_\eta$ and
$\|Y_\eta\|_{\mathcal X}\le C\|Y_\eta\|$. Thus all terms involving
$Y-Y_\eta$ in the second pairing are $O_\eta(1+\|Y\|)$.
Fix $\eta$ small. By \eqref{eq:poleform}, near the first and second
poles respectively,
\[
  \pm\ip{Y_\eta}{\dot D Y_\eta}
       \ge c\|Y_\eta\|^2\ge c\|Y\|^2-C_\eta .
\]
By \eqref{eq:tprime}, $t'-1$ equals $4s-1$ or $3-4s+O(h^2)$,
respectively. With $\eta$ fixed, we shrink the neighborhoods and
then take $h$ small. Thus $\|Y\|$ is large enough for the quadratic
term to dominate the errors and the bounded derivatives of the
other pairings in \eqref{eq:coeff}. Near each pole both $B+C$ and
$B-C$ have derivatives of fixed sign and modulus bounded below
wherever both gap bounds hold.

To count passages note that $\dot s=2s(1-s)+O(h^2)>0$ in
either neighborhood. For each $J\le n+m\le2J$ discard from the
graph the intervals where either inverse gap is at most
$c'J^{-8}$. Their lengths summed over pairs and dyadic $J$ are
finite by \eqref{eq:compete} applied along $\bar\lambda_{nm}=0$.
There are at most $O(J^2)$ remaining intervals per graph since
each competing level removes at most one interval.
On each, the part where either modulus in \eqref{eq:noncancel}
is below $J^{-8}$ has length $O(J^{-8})$ by \eqref{eq:poleder}.
Multiplying by $O(J^2)$ graphs yields a summable bound over
dyadic $J$. This proves the lemma.
\end{proof}

\subsection{Low meridian frequencies}
When $n$ is small, distinct meridian functions need not form a
traveling pair. Positivity of the quartic on their whole resonant
space suffices. The azimuthal frequency then carries almost all
of the tangential energy.

\begin{lemma}\label{lem:low}
Fix a shape as in Lemma~\ref{lem:separate}. Suppose
$|\lambda_{nm}|\le h^9$ for some $n\le h^{-1/3}$.
Then $m>0$ and $\mathcal Q(w_0)\ge c>0$ for every real unit
vector in the spectral space for $[-h^9,h^9]$ with azimuthal
frequencies $\pm m$.
\end{lemma}

\begin{proof}
By \eqref{eq:levels}, $l^2=a_*+O(h^{4/3})$. Write
$w_0=d_1 e^{\mathrm i m\varphi}+\bar d_1 e^{-\mathrm i m\varphi}$
and $d_1=If+w_1$, $w_1\perp\Ran I$.
We have $\|w_1\|_{\mathcal X}=O(h)$ by \eqref{eq:formbounds}
and the bounded rank. We first prove for every fixed $p\ge0$
that
\begin{equation}\label{eq:slowwaves}
                 \|(\sqrt h\,\dd_x)^p d_1\|_{\mathcal X}\le C_p .
\end{equation}
It suffices to work with a single normalized meridian eigenvector
because there are at most two. For $Q=1-II^*$, the form bounds
and $\beta_0=0$ imply
\[
 \ip{v}{(T_0+a_*)v}\ge c\big(h^2\|\dd_x v\|^2+
                    \|Qv\|_{\mathcal X}^2\big)-Ch^2\|v\|^2 .
\]
Indeed the mixed term in \eqref{eq:formbounds} is absorbed into
half the complementary bound and an $O(h^2)$ error on $If$ in
$H_h^1$. The base case of \eqref{eq:slowwaves} follows from the
eigenvalue equation. If the bound holds through $p$, the commutator
after $p$ scaled derivatives has $\mathcal X^*$ norm at most
$C_p h^{3/2}(1+R_h)^{C_p}$ by \eqref{eq:formbounds}, since
a coefficient derivative gains $\sqrt h$. Testing the resulting
equation with $v=(\sqrt h\,\dd_x)^p d_1$ gives
\[
       h^2\|\dd_x v\|^2+\|Qv\|_{\mathcal X}^2
                    \le C_p(h^{4/3}+h^{3/2}(1+R_h)^{C_p}).
\]
This bounds the next scaled derivative in $L^2$.
Its equation now gives the $\mathcal X$ bound by testing once
more and absorbing the commutator term. This proves
\eqref{eq:slowwaves} by induction.

By one-dimensional Sobolev bounds in $z$ and in $x$ on intervals
of length $\sqrt h$, each of these scaled derivatives is bounded
by $C_p h^{-1/4}$ in sup norm. Thus the sources in degrees $0,2m$
of $N_h w_0^2$ have $L^2$ bounds $C_p h^{-1/4}$ through $p$
scaled $x$ derivatives. Put $D_j=(A+j^2 l^2)^{-1}$ for $j=0,2$.
It is uniformly bounded from $L^2$ to the normal graph norm,
also after scaled $x$ derivatives. This norm controls
$\dd_z^2$ and multiplication by $\br z$: expanding
$\|(-\dd_z^2+2V_-+C)v\|^2$ for a large shift and integrating
the cross term gives the estimate since $V_-''$ is bounded.
From \eqref{eq:formtor}, $T_{jm}D_j=1+E_j$ where
\[
  \|E_j g\|_{p,h}\le C_p h(1+R_h)^{C_p}\|g\|_{p+2,h},
  \qquad
  \|g\|_{p,h}=\sum_{i=0}^p\|(\sqrt h\,\dd_x)^i g\| .
\]
The meridian second derivative costs $h$ on this scale.
All other differences from the normal operator have a factor
$h$ with at most polynomial losses in $R_h$ from the cutoff tube.
Consequently the geometric sum
$D_j\sum_{i=0}^{10}(-E_j)^i$ applied to either source has residual
$O(h^{11-1/4}(1+R_h)^C)$ in $L^2$. This absorbs the $h^{-8}$
loss of the full inverse in these degrees. The terms after the
leading one are $O(h^{3/4}(1+R_h)^C)$ in $L^2$.

Thus the inverse in the pairing may be replaced by $D_j$ with
error $o(1)$. Replacing $N_h,d_1$ in the sources by $N_0,If$
costs $O(h^{3/4}(1+R_h)^C)$ in $L^2$ by the sup bounds and
$\|w_1\|=O(h)$. Replacing $l^2$ by $a_*$ costs $O(h^{4/3-1/2})$
in the pairing. The result is
\[
 \mathcal Q(w_0)=-(4J(0)+2J(4))
                 \int_\T N_0^2 |f|^4\dif\bar x+o(1).
\]
Since $\|f\|^2=1/2+o(1)$ and $\min N_0>0$,
Lemma~\ref{lem:sign} proves the claim.
\end{proof}


\section{Persistence and actual singular solutions}\label{sec:persistence}
We return to the domain, where the coefficients need not have
any rotational symmetry. First we prove that the resonant spaces
and the cubic coefficients computed on the normal line remain
valid up to flat errors. Topological degree then gives a solution
at every small $h$. A change in the indices of the solutions
on the two sides of a window will locate a singularity in it.

\subsection{From the local models to the full equation}
For plane curves take the direct sum of the models $T$ on the
lower components of $D$. For tori let $\mathcal I$ be the open
shape interval in \eqref{eq:modulus}. Choose compact intervals
$\mathcal I_i\Subset\mathcal I$ whose interiors exhaust
$\mathcal I$. On each $\mathcal I_i$ fix a single model summation
for the given geometry and jets. Let $\mathcal G_i\subset\mathcal I_i$
be the full measure set where both Lemmas~\ref{lem:separate}
and~\ref{lem:interaction} hold eventually for this model. Then
\[
       \mathcal G=\mathcal I\setminus
                 \bigcup_{i\ge1}(\mathcal I_i\setminus \mathcal G_i)
\]
has full measure in $\mathcal I$. For $\rho\in \mathcal G$ choose $i$
with $\rho\in\operatorname{int}\mathcal I_i$ and use its model
throughout the proof. Thus $\mathcal G$ is fixed before the domain and
the smooth extensions realizing the jets are chosen. The
smallness threshold for $h$ may depend on these choices.

\begin{lemma}\label{lem:transfer}
Take the model cluster in an interval near zero whose endpoints
have distance at least a fixed power of $h$ from the model
spectrum. If the rank is bounded, the cluster of $T^\Omega$
in the same interval has the same rank. With the cutoff and unitary maps
of Section~\ref{sec:waves}, the orthonormal frames can be chosen
to agree up to flat errors, and so do the linear matrices.
If the cluster contains every model level in $[-h^L,h^L]$
for some fixed $L>0$, the physical reduced energy and the
model reduced energy with zero residual agree through degree
four up to flat errors in each Taylor coefficient in these
frames. In particular their homogeneous quartic terms satisfy
\[
   E_4^{\rm model}=\tfrac12\mathcal Q,\qquad
   E_4^{\rm phys}=\tfrac12\mathcal Q+\fl
                     \quad\text{coefficientwise},
\]
where $\mathcal Q$ is defined in \eqref{eq:quartic}.
On disjoint components the model contributions add.
\end{lemma}

\begin{proof}
We first prove localization in both directions. Let $d_1$ be a
nonnegative Lipschitz distance to the lower components, equal to
$|r|$ nearby and bounded below by a positive constant away from
their tubes. For $T^\Omega$ the potential $b^2 Z$ is bounded
below by a positive constant outside $|r|\le C h$ about these
components, by \eqref{eq:composite} and strict positivity of $V_+$.
For eigenvalues in a sufficiently small fixed interval around
zero this leaves a positive margin there. Testing the equation
against the eigenfunction times $e^{2\gamma d_1/h}$ costs
$\gamma^2 b^2|\nabla d_1|^2$ in the potential. For small fixed
$\gamma$ this is absorbed outside the indicated central strips,
and the weight is bounded on them. We obtain a uniform weighted
$L^2$ and scaled gradient bound. For the models the same test
uses $e^{\gamma\br z}$, first truncated at an arbitrary height,
with the form \eqref{eq:formtor} and its extension. The coefficients
of the gradient of the weight are uniformly bounded, since
$h|z|=O(hR_h)$ on the support of the correction.
Both proofs also give bounds with polynomial prefactors for a
solution of polynomial norm with exponentially localized forcing
of polynomial size. Apply Cauchy--Schwarz to the weighted source
term and absorb outside the central strips. Elliptic estimates
give flat tails with fixed derivatives where $|z|\ge R_h/2$,
and also off the corresponding physical tubes.

Cutting off inside $|z|<R_h$ and using \eqref{eq:U} therefore
intertwines the operators on these eigenfunctions with flat
errors by \eqref{eq:jets}. The maps preserve inner products up to
flat errors. There are at most polynomially many low levels
on either side, by \eqref{eq:formbounds} on the models and
comparison with $-ch^2\Delta-C$ in the physical form, with
equivalent densities. By the spectral theorem a unit approximate
eigenfunction gives a level within its residual norm. Applied in
both directions, this first protects half the given endpoint gaps.
Projection of the cutoff eigenvectors onto the cluster on the
other side then changes them by flat errors. Their Gram matrices
remain invertible, even starting on the physical side with the
polynomial rank bound. Thus the ranks agree and orthonormalization
gives the asserted frames. The equations and elliptic estimates
give flat errors also in every fixed spatial norm.

For the energy comparison suppose now that the cluster contains
all model levels in $[-h^L,h^L]$. The model inverse on the
complement applied to a projected product has polynomial norm,
and the weighted test just proved applies to its source. Cut it off, transfer it
and project off the physical cluster. Its complementary equation
then has the corresponding right side up to a flat error, which
remains flat after the physical inverse by Lemma~\ref{lem:chart}.
For the physical graph in \eqref{eq:chart} write $X$ for
the real cluster coordinates and $z_\perp(X)=Qw(X)$ at fixed
$h$. Denote its degree $i$ Taylor term at $X=0$ by
$[z_\perp]_i$. The residual $R_b$ is flat, as are
$[z_\perp]_0,[z_\perp]_1$ by Lemma~\ref{lem:chart}.
The quadratic part of the complementary equation gives
\[
       [z_\perp]_2=-B_Q\big(N_b(EX)^2\big)+\fl
                      \quad\text{coefficientwise}.
\]
Indeed all other terms contain $[z_\perp]_0$ or $[z_\perp]_1$
times factors of polynomial size. In \eqref{eq:energy} the
pairing of $T^\Omega EX$ with each complementary term is zero.
Consequently the quartic is, up to flat errors,
\[
    \tfrac12\ip{[z_\perp]_2}{T^\Omega[z_\perp]_2}
                +\ip{N_b(EX)^2}{[z_\perp]_2}.
\]
Transfer of the inverse and the two products gives
\eqref{eq:quartic}, with a flat error on the physical side.
The lower coefficients use only the linear matrix and products
of cluster vectors up to flat errors. The cutoffs on disjoint
components have disjoint supports.
\end{proof}

By Lemmas~\ref{lem:waves} and~\ref{lem:separate}, the model
in $[-h^9,h^9]$ has at most $K=2\#\pi_0(D)$ real coordinates
on plane curves and at most $K=4$ on one torus. Hence we can
choose $r_h\in[h^{10},2h^{10}]$ at distance at least $c h^{10}$
from all absolute model eigenvalues, by dividing the interval
at the at most $K$ such values. The corresponding physical
projection $\Pi_h=\one_{[-r_h,r_h]}(T^\Omega)$ has the same
rank as the model projection by Lemma~\ref{lem:transfer}.
The exact analytic equation \eqref{eq:chart} has real dimension
$k_h=\operatorname{rank}\Pi_h\le K$. For $k_h=0$ only the
complementary equation remains. In all cases the index rule
\eqref{eq:inertia} uses the actual negative count on the
complement. For sufficiently large $m_0$, Proposition~\ref{prop:auto}
puts every member for $D$ in this graph. Conversely, retain
precisely its roots satisfying \eqref{eq:class} after lifting.
The multiplier $b^2$ acts on the equation for $w$ and leaves
the approximation $\app_D$ unchanged.

\subsection{Existence on arbitrarily small amplitude balls}
Let $\Pi$ project onto a model cluster in $[-h^9,h^9]$.
For every real unit vector $w_0\in\Ran\Pi$ we have
$\Pi(N_h w_0^2)=\fl$ in $L^2$. For $m=0$ this follows by
integration against the two phases of \eqref{eq:wave}.
For $m>0$ the angular square has degrees $0,\pm2m$.
When the endpoints of the cluster interval have power gaps,
the physical projection has the same property by
Lemma~\ref{lem:transfer}. The quartic can change
sign, so we use the degree of its gradient. We must choose
the amplitude radius so that the cubic term dominates both
the small linear part and the higher order terms.

\begin{proof}[Proof of Theorem~\ref{th:persist}]
For $D=\varnothing$ use Theorem~\ref{th:away}. Suppose henceforth
that $D\ne\varnothing$.

\sect{Degree of the cubic}
Use a model subspace of levels of modulus at most $h^{a_1}$
for some sufficiently large fixed $a_1>10$. Suppose the
complementary spectrum has distance at least $h^L$ from zero
and from the selected levels for some fixed $L$. Include a
whole pair whenever $n\ge h^{-1/3}$. In the low meridian case we may keep any
subspace selected by absolute eigenvalue in this range.
Indeed the square has degrees $0,\pm2m$ and its inverse there
is unchanged when discarding modes of degree $\pm m$.
For a plane component
the field of \eqref{eq:onewave} points strictly outwards on
the unit circle for small $h$. For the direct sum over the
selected curves the quartic is bounded below on the unit sphere
since there are finitely many curves. The same positivity holds
for a low meridian cluster by Lemma~\ref{lem:low}, and for
$m=0$ on a torus by \eqref{eq:onewave}. Hence the gradient of
$\mathcal Q/2$ has degree one in these cases.

For the high pair on a torus with $m>0$, in the coordinates of
\eqref{eq:twowaves} with metric $2(|du|^2+|dv|^2)$ the cubic at
$H_{nm}$ is, up to flat coefficients,
\begin{equation}\label{eq:field}
  \mathcal C(u,v)=
   \big(u(B|u|^2+C|v|^2),\ v(B|v|^2+C|u|^2)\big).
\end{equation}
On $|u|^2+|v|^2=1$, with $p_1=|uv|^2$, its squared norm
in the ordinary coordinate norm is
\[
             B^2(1-4p_1)+(B+C)^2 p_1\ge c h^{16}
\]
by \eqref{eq:noncancel}. Its degree is one. Indeed vary $C$
to zero along a path in $\C$ avoiding $-B$, viewing the maps
as real fields in four dimensions. A nonzero zero would have
both coordinates nonzero since $B>0$, and adding the equations
after division by those coordinates would require $C=-B$.
At $C=0$ the field points outwards.

The same degree and a lower bound $c h^8$ in norm hold at our
parameter $h$. Indeed $|\bar\lambda_{nm}(h,\rho)|\le h^{a_1}$
and $\dd_{\log h}\bar\lambda_{nm}=2a_*+o(1)$ near the center
by \eqref{eq:logder}. Hence $|\log(h/H_{nm})|=O(h^{a_1})$.
Along this short segment the
other azimuthal degrees stay at distance at least $c h^8$
from zero by Lemma~\ref{lem:separate} and the speed bound,
and other meridian indices have gap at least $ch^2n$.
The derivatives of the cubic coefficients have a polynomial
bound depending only on these gaps and the model estimates.
Choose $a_1$ large enough that their changes are $o(h^8)$.
Lemma~\ref{lem:transfer} preserves the bound and degree.
This argument allows $n$ within a fixed factor of $h^{-1/3}$
by the uniform version of Lemma~\ref{lem:waves}.

\sect{Choice of radii}
Fix a desired accuracy $h^J$ for $\|w\|_\infty$.
Let $K$ be the bound on the number of real coordinates given
after Lemma~\ref{lem:transfer}. Choose $K+1$ successive open
bands of absolute model eigenvalues
$(h^{a_{i+1}},h^{a_i})$, starting with this $a_1$.
We describe the recursive choice of the exponents.
At least one band will be empty. In that case take all levels
of modulus at most $h^{a_{i+1}}$, projecting on the physical side
at $h^{a_i}/2$. A flat splitting cannot straddle this empty band.
The complementary gap is at least $h^{a_i}/2$ for small $h$,
while the physical linear matrix has norm at most
$h^{a_{i+1}}+\fl$. If there is no selected level, the
complementary contraction alone gives a flat correction.

For a nonempty selection Taylor expansion of \eqref{eq:chart}
in real coordinates $X$ gives a remainder bounded by
$C_i h^{-D_i}|X|^4$ after the cubic term, for
$|X|\le h^{T_i}$ with $T_i$ sufficiently large.
The constant and quadratic terms are flat and the linear
coefficient is the physical linear matrix up to a flat error.
The exponents for the graph, its lift and the remainder
can be fixed using $a_i$ alone,
by Lemmas~\ref{lem:chart} and~\ref{lem:transfer}. Thus, given
$a_i$, choose $b_i$ large enough that $|X|\le h^{b_i}$ is in
the graph with $\|w\|_\infty\le h^J$ and
$h^{4b_i-D_i}=o(h^{8+3b_i})$. Next take $a_{i+1}>2b_i+9$,
increasing it if necessary to exceed $a_i$.
These choices can be made before deciding which band is empty.
On the sphere $|X|=h^{b_i}$ of the selected band all errors
and all lower terms are $o(h^{8+3b_i})$. The cubic therefore
has the same degree as the exact field there. Nonzero Brouwer
degree yields a zero in the ball.

For each integer $J$ this works at every sufficiently small
$h$, with a threshold depending on $J$. Choose decreasing
thresholds tending to zero and use the $J$th construction
between consecutive thresholds. This gives a single selection
with $\|w\|_\infty=\fl$. Elliptic estimates in \eqref{eq:error}
give flatness in each fixed spatial norm. Propositions~\ref{prop:auto}
and~\ref{prop:spectrum} now give class membership and
\eqref{eq:mainindex}. On the torus $d\sigma=a^2\,dx\,d\varphi/\rho$
and $\alpha=a_*/a^2$, so $\int_\Sigma\alpha\dif\sigma=4\pi^2a_*/\rho$.
\end{proof}

The bound on each resonant space is local to one component.
Consequently the components can also resonate at the same parameter.

\begin{corollary}\label{cor:union}
In dimension three the persistence and index assertions of
Theorem~\ref{th:persist} hold when the components of $\Sigma$
are finitely many disjoint tori satisfying its hypotheses
individually. For each torus one takes a shape in the full
measure set for its own family. No separation between spectra
of different components is required.
\end{corollary}

\begin{proof}
Take the direct sum of their models with $K$ four times the
number of lower tori. The cubic field on a selected space is
the direct sum of the component fields by Lemma~\ref{lem:transfer}.
It has degree one by the product rule and norm at least $c h^8$
on the unit sphere, since some component has norm bounded below.
The same band and radius choices in the proof of
Theorem~\ref{th:persist} therefore apply.
\end{proof}

\subsection{Invariant solutions in higher dimensions}
The mechanism of Theorem~\ref{th:persist} also gives examples in
every dimension of Theorem~\ref{th:main}. Rotating a lower-dimensional
domain adds many directions to the full linearization. Only
the invariant directions are needed for this existence argument.

\begin{corollary}\label{cor:lift}
Let $k=2$ or $3$, $j\ge1$, $N=k+j$, and let
$\omega\Subset\R^{k-1}\times(0,\infty)$ be a smooth bounded
connected domain. Set
\[
  \pi(x',\xi)=(x',|\xi|),\quad \xi\in\R^{j+1},\qquad
  \Omega=\pi^{-1}\omega,\qquad (p,q)=(\bar p,\bar q)\circ\pi .
\]
Write $\tau$ for the last coordinate of the quotient. Assume
\eqref{eq:geometry} on $\omega$ with $\bar q$.
For $k=2$ there is no further restriction. For $k=3$ take the
tori of Theorem~\ref{th:persist} in the half-space $\tau>0$
with the $\tau$-axis as axis of revolution, replacing $\Delta p$
in the jet hypotheses by
\[
            \Delta_j\bar p=\Delta\bar p+(j/\tau)\dd_\tau\bar p .
\]
For each fixed $j$, family and prescribed jets, the assertion
in this case holds for almost every shape parameter and all
such extensions. Every choice of $D$ then occurs at every
sufficiently small $h$ with an $O(j+1)$-invariant solution
satisfying $u-\app_D=\fl$ in each fixed spatial norm.
For $D\ne\varnothing$ its full Morse index satisfies
\eqref{eq:mainindex} on the lifted surface, with $d=N-1$.
\end{corollary}

\begin{proof}
The orbits are connected spheres, so components of the zero
set correspond bijectively. Distance in a tube of the lifted
surface equals the quotient distance, by minimizing first
over the direction of $\xi$. Invariant functions satisfy the
Neumann condition precisely when their quotient functions do.
The Laplacian on them is $\Delta_j$, symmetric for the measure
$\tau^j\,dx'\,d\tau$. Use the invariant approximation of
Proposition~\ref{prop:reference}, obtained with invariant cutoffs.
Its inner recursion is \eqref{eq:inner} on the quotient with
density $\tau^j$. The coefficient $H_r$ acquires
$\dd_r\log\tau^j$, the tangential Laplacian uses the induced
density, and $\Delta_j\bar p$ replaces $\Delta p$. In particular
the additional curvature term in \eqref{eq:first} is odd in $s$.

Here are the changes in the paired-mode proof. Use dimension
$k$ in the quotient, and replace $U$ in
\eqref{eq:U}--\eqref{eq:formtor} by $\tau^{j/2}U$.
This follows by the same change of measure, and replaces $N_h$
by $\tau^{-j/2}N_h$ before extension. The extra derivatives
of $\log U$ are $O(h)$ in $z$ and bounded at fixed $r$ in $x$.
The normal square still contributes only $O(h^2)$ after
integration by parts on $I f$, and the extra tangential
expectation is real. Thus \eqref{eq:formbounds} and the projected
transport equation are unchanged with the new $\beta_0$, still
zero on tori. The weight is independent of azimuth, so
\eqref{eq:Tm} holds exactly for the model. All bounds with shape
derivatives hold on compact parameter intervals since $\tau$
is then bounded away from zero on the family. We form the
full measure set by removing the countable union of the
exceptional sets on compact intervals for these weighted
models, with $j$ and the jets fixed. In the interaction
estimates the leading multiplier $N_0$ acquires the positive
factor $\tau(y,0)^{-j/2}$. Both $\int N_0^2\,d\bar x$ and
$q_0\int N_0\,d\bar x$ in Lemma~\ref{lem:interaction} remain
strictly positive. Hence the signs and the degree estimates persist.
The weighted tests and elliptic estimates in
Lemmas~\ref{lem:chart} and~\ref{lem:transfer} apply on the quotient
since the density is smooth and bounded above and below there.
The proof of Theorem~\ref{th:persist} gives a flat correction
in the invariant space. Its lift solves the original equation,
so Propositions~\ref{prop:auto} and~\ref{prop:spectrum} apply
in dimension $N$ without any restriction on the eigenfunctions.
\end{proof}

\subsection{Counting parameters with a singular lower solution}
For Theorem~\ref{th:many}, Lemma~\ref{lem:ends} and their
proofs take a single plane curve or one torus as in
Theorem~\ref{th:persist} and $D=\Sigma$. By comparing the ends
of a window we will locate a singular lower solution, possibly
at a parameter different from the zero of the model average.

Fix a closed ball $K\Subset\Omega\setminus\Sigma$ of positive radius.
By generic perturbations we mean a residual set of $g$ in
\begin{equation}\label{eq:generic}
 \{g\in C^\infty(\overline\Omega):\operatorname{supp}g\subset K,\
                         \|g\|_\infty<\tfrac12\min_K|q|\}
\end{equation}
in the smooth topology, replacing $q$ by $q+g$. This open subset
of a closed Fr\'echet subspace is a Baire space.
For an individual choice of data, thresholds for the class bound
and for smallness of $h$ may depend on those data.

\begin{theorem}\label{th:many}
For sufficiently large fixed $(1-\theta)M$, then $B$ sufficiently
large, let $S(H)$ be the number of distinct $h\in[H,2H]$ at which
some lower member of \eqref{eq:class} has a nonzero Neumann kernel.
Set $S(H)=+\infty$ if this set is infinite. Then
\begin{equation}\label{eq:many}
 \begin{aligned}
 \liminf_{H\downarrow0} H S(H)
    &\ge \frac{1}{4\pi}\int_\Sigma\sqrt{\alpha}\dif\sigma
                                            &&\text{on a curve},\\
 \liminf_{H\downarrow0} H^2 S(H)
    &\ge \frac{3\pi a_*}{16\rho}            &&\text{on a torus}.
 \end{aligned}
\end{equation}
For generic perturbations \eqref{eq:generic} these singularities
are ordinary folds at distinct parameters, and on a torus the
right side improves to $5\pi a_*/(8\rho)$.
\end{theorem}

We detect singular solutions by comparing the indices at the
ends of a window. For a curve take the unique small zero
$H_n$ of $\bar\lambda_{n0}(h,\rho)$ for $n$ large.
Lemma~\ref{lem:waves} gives existence, uniqueness and
$H_n\sim\sqrt{a_*}/(\rho n)$. On a torus take the center
$H_{nm}$ defined by $\bar\lambda_{nm}(H_{nm},\rho)=0$ with
$n\ge H_{nm}^{-1/3}$ and $m>0$. Write $H_0$ for the respective
center and $t=\log(h/H_0)$. The index correction is the index
minus the constant negative count off the two- or four-dimensional
cluster.

\begin{lemma}\label{lem:ends}
Take $m_0$ sufficiently large, then the class bound sufficiently
large and then $P_*$ sufficiently large. In every sufficiently
small window $|t|\le H_0^{P_*}$ the entire lower class lies in
one reduced graph, with no roots on the boundary of its amplitude
ball and every root satisfying the class bounds strictly.
For $H_0^{P_*}/2\le |t|\le H_0^{P_*}$ there is a regular central
root. Its index correction is the full cluster dimension for
$t<0$, and zero for $t>0$.

On these endpoint slices the other roots on a curve occur
only for $t<0$ and are the critical points of a smooth function on a circle. On the torus
the other roots are the critical points of smooth functions
on the following disjoint sets. Use the coefficients $B,C$ of
\eqref{eq:coeff} at $H_0$.
\begin{itemize}
\item Two circles occur for $t<0$. On either, add
$2\one_{\{C<B\}}$ to the critical point index to obtain
the index correction.
\item One two-dimensional torus occurs for $t(B+C)<0$.
Add the number of negative entries of $(B+C,B-C)$ to the
critical point index.
\end{itemize}
In each case the nullity is that of the critical point.
On the curve the index correction for a noncentral root is
just the critical point index.
\end{lemma}

\begin{proof}
On $|t|\le H_0^{10}$ the cluster is separated from the
remaining spectrum by at least $c H_0^8$ by
Lemmas~\ref{lem:waves} and~\ref{lem:separate}. Use a smooth
physical frame obtained by projecting the transferred model
waves and normalizing. With $m=0$ on a curve put
$\bar\lambda(t)=\bar\lambda_{nm}(H_0e^t,\rho)$.
By definition $\bar\lambda(0)=0$, and by Lemma~\ref{lem:waves}
we have $\bar\lambda'(t)=2a_*+o(1)$ on this window. The
physical linear matrix is $\bar\lambda(t)$ times the identity
up to a flat error by the flat splitting and Lemma~\ref{lem:transfer}.
The gap gives polynomial bounds on all fixed derivatives
of the frame and the reduced energy.
Write $\mathbf u=u\in\C$ on the curve and $\mathbf u=(u,v)\in\C^2$
on the torus, as in \eqref{eq:twowaves} for the latter.
In these coordinates the reduced field is
\begin{equation}\label{eq:endfield}
      \bar\lambda(t) \mathbf u+\mathcal C(\mathbf u)+
 O(H_0^{-D_*})(|\mathbf u|^4+|t||\mathbf u|^3)+O(H_0^\infty)
\end{equation}
for a fixed $D_*>0$, with the corresponding differentiated estimates
in $\mathbf u$ through order two. On the torus use \eqref{eq:field}
at $H_0$. On a curve use $\mathcal C(u)=B_0 |u|^2u$ with
$B_0=B_*+o(1)>0$ the actual coefficient of $|u|^4$ in
$\mathcal Q$ at the center. All other quartic coefficients
are flat by the phase integrations in \eqref{eq:onewave}.
It is important here to keep the actual coefficient, since its
$o(1)$ error need not be flat.

The cubic has modulus at least $c H_0^8 |\mathbf u|^3$. Fix $T$ large
enough for the graph on $|\mathbf u|\le H_0^T$ and to absorb the order
four remainder. Take $m_0$ sufficiently large that all class
members are inside by \eqref{eq:auto} and the polynomial frame
bounds. For $P_*$ sufficiently large every zero in the ball has
\begin{equation}\label{eq:rootscubic}
            |\mathbf u|\le C H_0^{P_*/2-4}+O(H_0^\infty)
\end{equation}
by \eqref{eq:endfield}, separating off the case when the flat
term dominates the cubic. This bound puts the lifts inside
the class with slack by Proposition~\ref{prop:auto}, for a
sufficiently large class bound. There are no zeros on the
amplitude boundary.

At the specified endpoint slices substitute
$\mathbf u=|\bar\lambda|^{1/2}\xi$ and divide by $|\bar\lambda|^{3/2}$.
On $|\xi|\le C_0H_0^{-4}$, with $C_0$ sufficiently large to
contain the scaled roots, we obtain a gradient differing from
\begin{equation}\label{eq:limitfield}
                        \sigma \xi+\mathcal C(\xi),
                   \qquad \sigma=\sgn t ,
\end{equation}
in $C^2$ by $O(H_0^K)$ for any needed fixed $K$ by increasing
$P_*$. This follows from \eqref{eq:endfield} since
$|\bar\lambda|\asymp H_0^{P_*}$. The nondegenerate zero at the origin
continues with the central index stated in the lemma.
For the curve the other zeros of \eqref{eq:limitfield} form
the circle $|\xi|^2=1/B_0$ for $\sigma=-1$, with radial eigenvalue
two. On the torus the nonzero zeros are
\[
 \begin{array}{ll}
 |\xi_1|^2=1/B,\ \xi_2=0\quad\text{or the reverse}
                         &(\sigma=-1),\\
 |\xi_1|^2=|\xi_2|^2=-\sigma/(B+C)
                         &(\sigma(B+C)<0).
 \end{array}
\]
Indeed division by the nonzero coordinates gives a linear
system in the squared moduli, invertible by \eqref{eq:noncancel}.
The three normal eigenvalues on either circle are
$2,C/B-1,C/B-1$. On the torus the radial eigenvalues are
$2|\xi_1|^2(B+C)$ and $2|\xi_1|^2(B-C)$.

We justify uniformity of this description under the perturbation
in \eqref{eq:endfield}. The radii, nonzero eigenvalues and their
reciprocals have polynomial bounds by \eqref{eq:noncancel} and
the inverse gaps in \eqref{eq:coeff}. The submanifolds are
products of circles and points. On disjoint normal neighborhoods
of radius $H_0^a$, $a$ sufficiently large, the variation of the
normal derivative is below half its least singular value by
the polynomial bounds. Taking $K$ large, the implicit equations
in normal directions give unique graphs over these submanifolds
by contraction with the inverse normal derivative at their centers.
All zeros are in these neighborhoods. In fact, mark as nonzero
the coordinates of modulus at least $H_0^b$ for $b$ large after
$a$. On division by those coordinates the linear system for the
marked squared moduli has errors bounded by
$O(H_0^{K-b}+H_0^{-C_1+2b})$ with $C_1$ a fixed bound for the
coefficient growth. Its inverse costs a fixed power, and every
nonzero squared modulus of its unperturbed solution is separated
from zero by a power. Thus inadmissible signs are excluded and
the magnitudes are within $o(H_0^a)$ of those listed, for $b$
and then $K$ large. If no coordinate is marked the zero is in
the central neighborhood.

Restrict the rescaled energy to each graph. Its critical points
are precisely the remaining zeros since the normal derivatives
vanish and the tangent projections are invertible. The normal
Hessian keeps its signs. At a critical point completion of the
square in these coordinates gives the asserted index corrections
and nullities.
\end{proof}

In particular the phase circles in the lemma need not consist
entirely of solutions. With a nonsymmetric extension, a nonconstant
restricted energy can select only some phases. Every listed
compact phase space contributes at least two critical points
by its extrema, counting infinitely many if the function is
constant. On the two-torus a Morse function has at least four,
since the alternating sum of the critical counts equals zero.

\subsection{Generic folds under perturbations away from the layer}
To turn a change in the number of solutions into a lower bound
on the number of fold parameters, one has to control both
degeneracy and coincidence of the parameter values.
Agostiniani, Rossi and Savar\'e
\cite[Theorem~3.2 and Example~3.8]{ARR} study generic
transversality of Fredholm equations, using additive and
multiplicative perturbations in their elliptic example.
For the next lemma we return to \eqref{eq:pde}--\eqref{eq:geometry}
in arbitrary dimension $N\ge2$. We allow all solutions, with no
class or sign restriction. Fix any closed ball $K$ of positive
radius in $\Omega\setminus\Sigma$. Varying $q$ by \eqref{eq:generic}
in this ball suffices for both conclusions.

\begin{lemma}\label{lem:generic}
Under \eqref{eq:geometry} in any dimension $N\ge2$,
for generic perturbations \eqref{eq:generic} each singular solution of \eqref{eq:pde} at $h>0$ has a simple
kernel and is an ordinary fold in $h$. No two such solutions
occur at the same parameter. There are finitely many folds
on each compact positive parameter interval in each bounded
sup range.
\end{lemma}

\begin{proof}
We verify surjectivity for an augmented system, determine
the local curve at each singularity and separate its parameter
from those of other folds.

\sect{The augmented system}
Write $\lambda=h^3$, suppress the perturbation in $q$, and
append $\mathcal L_u\psi=0$, $\|\psi\|_2^2=1$ to
\eqref{eq:pde}. Use Neumann $W^{2,r}$ for $u,\psi$ and $L^r$
for the equation spaces, $r>N$. The derivative in
$(\lambda,u,\psi)$ is Fredholm of index zero by the two diagonal
elliptic operators, the scalar variable and scalar constraint.
With an additional direction $a$ of data supported inside $K$,
the full derivative on $(t,v,w,a)$ is
\[
   \left(\mathcal L_u v-t\Delta u-2qa,\
         \mathcal L_u w+2\psi v-t\Delta\psi,\
                            2\int_\Omega\psi w\right).
\]
An annihilator $(f,g,b)$ is smooth by the adjoint Neumann
equations and bootstrap. Testing the data directions and the
two function variables gives
\[
    f|_{\mathring K}=0,\qquad
     \mathcal L_u f+2\psi g=0,\qquad \mathcal L_u g+2b\psi=0 .
\]
The nonzero set of $\psi$ is dense by Lemma~\ref{lem:continue}.
Thus $g=0$ in $\mathring K$, and $b=0$ by the last equation.
Interior continuation gives $g=0$ and then $f=0$ throughout.
The finite-dimensional cokernel can therefore be spanned by
finitely many smooth data directions at each root, proving
surjectivity with those directions.

\sect{Smooth generic data}
Restrict to $1/j\le\lambda\le j$, $\|u\|_\infty\le j$.
The normalized roots are compact in the indicated spaces for
fixed smooth data and along converging smooth data sequences.
Indeed Neumann estimates first bound $u$ from its sup norm,
then $\psi$ starting with its $L^2$ normalization, and bootstrap
gives higher bounds. By Lemma~\ref{lem:sard} an open dense set of
perturbations therefore gives surjectivity in the original
three unknowns at all restricted roots. Since the index is
zero this derivative is invertible.

Invertibility implies a one-dimensional kernel of $\mathcal L_u$,
since a second nullvector orthogonal to $\psi$ would give a
kernel in the $w$ slot. Also $\int\psi(-\Delta u)\ne0$ by
surjectivity in the first equation. If $\int\psi^3=0$ one could
take $t=0$, $v=\psi$ and solve $\mathcal L_u w=-2\psi^2$ with
$w\perp\psi$, again contradicting invertibility. The solution
curve of the original equation can be parametrized with
$u'(0)=\psi$, $\lambda'(0)=0$. Differentiating twice gives
\begin{equation}\label{eq:foldspeed}
    \lambda''(0)=-2\frac{\int\psi^3}{\int\psi(-\Delta u)},\qquad
           \lambda_{\rm small}'(0)=2\int\psi^3 ,
\end{equation}
where $\lambda_{\rm small}$ is the simple eigenvalue of
$\mathcal L_u$ through zero on this curve. This is an ordinary
fold, also in $h$. The two roots on its regular side have
adjacent indices.

The restricted augmented roots are isolated and hence finite.
Their continuations under data changes have parameter differential
\[
                 d\lambda_i[a]=
        2\int q\psi_i a\Big/\int\psi_i(-\Delta u_i).
\]
Coincident folds with distinct solutions have distinct differentials.
Otherwise their nullvectors are proportional in $\mathring K$,
so subtraction in the eigenvalue equations gives equality of the
solutions there. Their difference solves a homogeneous linear
equation with smooth potential, so Lemma~\ref{lem:continue} gives
equality everywhere. A direction outside finitely many hyperplanes
therefore separates all coincidences, ignoring the two signs of
a single nullvector. Local uniqueness and compactness exclude
new restricted coincidences and give openness. Intersect these
open dense conditions over $j$ to prove the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:many}]
Return to the single curve or torus with $D=\Sigma$.
Consider one window of Lemma~\ref{lem:ends}. On its negative
end the central root has index correction two or four. On the
positive end no root has this correction. In fact for a torus
with a phase torus at the positive end, $B+C<0$ and $B-C>0$,
so the maximum correction is three. If all roots were regular,
each would continue across the window with constant index.
This follows from the implicit function theorem and compactness
in the closed coordinate ball, with no boundary roots.
The contradiction gives a singular lower solution.

Under \eqref{eq:generic} with the conclusion of
Lemma~\ref{lem:generic}, take regular slices in the two endpoint
ranges. The class solutions are in a bounded sup range.
Only finitely many folds occur between these slices, and each
changes the count by two in adjacent indices by \eqref{eq:foldspeed}.
On a torus with $B+C>0$, at the negative slice there are at
least nine roots, from the central root, two circles and the
phase torus, since regularity implies Morse critical points.
The positive slice has just one. This requires at least four
folds. If $B+C<0$, on the negative slice there is a correction
four and no correction zero, since $C<B$. On the positive slice
there is a correction zero and no correction four. These two
counts cannot change at the same ordinary fold, since zero
and four are not adjacent. Thus at least two folds are needed. On the curve there is
at least one fold.

In Figure~\ref{fig:sectors} let $\omega$ be the polar angle
of $(H\rho n,Hm)$ from the horizontal axis. At a center,
\[
       s=\frac{H_{nm}^2\rho^2n^2}{a_*}
           =\cos^2\omega+O(H_{nm}^2)
\]
by \eqref{eq:levels}. The tuples give componentwise lower
bounds on regular endpoint slices, in increasing order of index
correction. In the outer sectors, $C>B$ eventually on compact
subsectors by \eqref{eq:crosscoeff} and the bound $3B_*/L_0$.
At the negative slice each circle contributes a minimum of
correction zero and a maximum of correction one. The phase
torus contributes at least one, two and one critical points
of corrections one, two and three, respectively.

For the lower row, $C<-B$. Let $\mathbf e_i$ be the unit
count vector for correction $i$, $0\le i\le4$. At the negative slice the center and two circles
give at least $\mathbf e_4+2(\mathbf e_2+\mathbf e_3)$. At the positive slice the center
and the phase torus give at least $\mathbf e_0+\mathbf e_1+2\mathbf e_2+\mathbf e_3$.
The exclusions used to count folds follow from the normal
indices in Lemma~\ref{lem:ends}. A zero lower bound by itself
would allow additional roots.

\begin{figure}
\centering
\begin{tikzpicture}[x=4cm,y=4cm,font=\small,line cap=round,line join=round,
     ray/.style={densely dashed,black!74, line width=.63pt},
     axis/.style={line width=.62pt,-{Stealth[length=5pt]}}]
 \foreach \lo/\hi/\col in {0/30/sea!18,30/60/rust!52,60/90/sea!18}{
  \fill[\col] (\lo:1) arc (\lo:\hi:1) -- (\hi:.5)
                       arc (\hi:\lo:.5) -- cycle;
 }
 \draw[line width=.72pt] (0:1) arc (0:90:1) (0:.5) arc (0:90:.5);
 \draw[axis] (0,0)--(1.25,0) node[right] {$\frac{H\rho n}{\sqrt{a_*}}$};
 \draw[axis] (0,0)--(0,1.19) node[above] {$\frac{Hm}{\sqrt{a_*}}$};
 \foreach \r/\lab in {0.5/{\tfrac12},1/1}{
  \draw (\r,.021)--(\r,-.021) node[below] {$\lab$};
  \draw (.021,\r)--(-.021,\r) node[left] {$\lab$};
 }
 \draw[ray] (0,0)--(30:1.04) node[above right] {$\pi/6$};
 \draw[ray] (0,0)--(60:1.04) node[above right] {$\pi/3$};
 \foreach \ang/\num in {15/4,45/2,75/4}
    \node[font=\normalsize\bfseries] at (\ang:.75) {\num};
 \begin{scope}[shift={(2.28,.55)},x=1cm,y=1cm]
  \node at (0,1.55) {Lower bounds by index correction};
  \node at (0,1.07) {$0,1,2,3,4$};
  \node at (.1,.42) {$t<0$};
  \node at (2.18,.42) {$t>0$};
  \draw[line width=.55pt] (-3.23,.08)--(3.23,.08);
  \node at (-2.12,-.34) {$C>B$};
  \node at (-2.12,-1.01) {$C<-B$};
  \node at (.1,-.34) {$(2,3,2,1,1)$};
  \node at (2.18,-.34) {$(1,0,0,0,0)$};
  \node at (.1,-1.01) {$(0,0,2,2,1)$};
  \node at (2.18,-1.01) {$(1,1,2,1,0)$};
  \draw[line width=.55pt] (-3.23,-1.4)--(3.23,-1.4);
 \end{scope}
\end{tikzpicture}
\caption{For generic perturbations, fold bounds on compact
subsectors away from the two rays, and solution counts from
below on regular endpoint slices.}\label{fig:sectors}
\end{figure}


It remains to count disjoint windows. The distinct meridian
indices have gaps of order at least $h^2 n$ near these centers.
For the tori different azimuthal indices cannot overlap by
Lemma~\ref{lem:separate} and the bounded speed, taking $P_*>10$.
On the curve, $H_n\sim\sqrt{a_*}/(\rho n)$ gives at least
$(\sqrt{a_*}/(2\rho)-o(1))H^{-1}$ windows contained in
$[H,2H]$. This is the first bound by \eqref{eq:curvex}.

On the torus, in variables $(H\rho n,Hm)$ the limiting region
is the positive quadrant of the annulus with squared radii
$a_*/4,a_*$. Every compact subset of its interior contributes
all its lattice points eventually by \eqref{eq:center}, with
$n\ge H_{nm}^{-1/3}$. For each closed rectangle in this interior the number of such
points times the cell area $\rho H^2$ tends to the rectangle's
area. Approximation from within by finite unions of disjoint
rectangles gives the quadrant area $3\pi a_*/16$, proving the
second bound.
For generic data the subsectors with $\omega$ outside
$[\pi/6,\pi/3]$ have $B+C>0$ on compact subsets eventually,
and the open intermediate sector has $B+C<0$ in the same
sense by Lemma~\ref{lem:interaction}. Their limiting area
fractions are $2/3$ and $1/3$. Approximating from within and
multiplying the area bound by $4(2/3)+2(1/3)$ proves the
generic estimate.
\end{proof}


\section*{Declaration of AI use and author responsibility}
OpenAI Codex (GPT-6.3 Astra) was used extensively to assist in developing and checking mathematical arguments, searching the literature, preparing and revising the manuscript, and preparing and running reproducible computational materials. The mathematical conclusions are based on the arguments presented in the paper. The author takes responsibility for the manuscript.


\end{document}